\documentclass[11pt,reqno]{amsart}

\usepackage[text={160mm,240mm},centering]{geometry}            
\usepackage{amssymb,amsmath,setspace,geometry,indentfirst,changepage,inputenc,amsthm}
\usepackage{mathrsfs,amsfonts,savesym,graphicx,bm,color}

\usepackage{graphicx}
\usepackage{amssymb}
\IfFileExists{dsfont.sty}{\usepackage{dsfont}}{}

\usepackage{lscape}

\usepackage{tikz}
\usetikzlibrary{positioning}

\usepackage{float}

\usepackage[all,2cell]{xy}
\UseAllTwocells

\usepackage{amsmath,amsthm}

\usepackage[mathscr]{eucal}
\usepackage[all]{xy}
\usepackage{mathrsfs}
\usepackage{hyperref}
\usepackage{color}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{thmletter}{Theorem}

\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem{definition-lemma}[theorem]{Definition-Lemma}
\newtheorem{definition-theorem}[theorem]{Definition-Theorem}

\theoremstyle{definition}

\newtheorem{definition}[theorem]{Definition}

\newtheorem{remark}[theorem]{Remark}

\usepackage{fancyhdr}
\allowdisplaybreaks

\title{Strong Monodromy Conjecture for Cones with Isolated Quasihomogeneous Projective Singularities}

\author{Yifan Chen}
\address{
	Department of Mathematical Sciences,
	Tsinghua University,
	Beijing, 100084, P. R. China.}
\email{c-yf20@tsinghua.org.cn}

\author{Huaiqing Zuo}
\address{Department of Mathematical Sciences,
	Tsinghua University,
	Beijing, 100084, P. R. China.}
\email{hqzuo@mail.tsinghua.edu.cn}

\hypersetup{
	pdftitle={Strong Monodromy for Cones with Isolated Quasihomogeneous Projective Singularities},
	pdfauthor={Yifan Chen and Huaiqing Zuo},
	pdfsubject={Motivic zeta functions and Bernstein--Sato polynomials},
	pdfkeywords={monodromy conjecture, homogeneous polynomials, intersection pairing},
	hidelinks
}

\begin{document}

	\begin{abstract}
		We prove the strong monodromy conjecture with multiplicities for
		homogeneous polynomials whose reduced projective hypersurfaces
		have only isolated quasihomogeneous singularities. The result holds
		locally and globally for both the naive and the monodromic motivic
		zeta functions, with arbitrary component multiplicities. We express
		the topological zeta function as a specialization of twisted de Rham
		intersection numbers whose denominators divide the Bernstein--Sato
		polynomial term by term.


	\end{abstract}

	\maketitle

	\setcounter{tocdepth}{1}
	\tableofcontents

	\section{Introduction}\label{sec:intro}

	The monodromy conjecture relates poles of zeta functions to
	eigenvalues of local monodromy. In its arithmetic form, let
	$f\in\mathbb{Z}[x_1,\ldots,x_b]$ be nonconstant and give
	$\mathbb{Z}_p^b$ Haar measure one. For almost all primes $p$, a
	pole $s_0$ of the meromorphic continuation of
	\begin{flalign*}
		Z_{p,f}(s)=\int_{\mathbb{Z}_p^b}|f(x)|_p^s\,\mathrm{d}x,
		\qquad \operatorname{Re}(s)>0,
	\end{flalign*}
	is conjectured to give the eigenvalue
	$\exp(2\pi\mathrm{i}\operatorname{Re}(s_0))$ on the cohomology of
	a Milnor fiber of $f$ at some complex point of $V(f)$.
	The strong form predicts that $\operatorname{Re}(s_0)$ is a root
	of the Bernstein--Sato polynomial $b_f(s)$. The implication from
	roots to eigenvalues follows from the results of Kashiwara and
	Malgrange \cite{Ka83,Ma83}.

	Denef and Loeser introduced topological and motivic zeta functions
	\cite{DL92,DL98,DL99,PlaneDL}. Their resolution formulas associate
	to a divisor of multiplicity $N$ and log discrepancy $\nu$ the
	factors $\nu+Ns$ and $1-\mathbb{L}^{-\nu}T^N$, respectively, where $\mathbb{L}$ is the class of the
	affine line. We use
	positive slopes $\alpha=\nu/N$, so that the corresponding candidate
	pole is $-\alpha$. The multiplicity assertion for the local
	topological function at $x$ is
	\begin{flalign*}
		\operatorname{ord}^{\mathrm{pole}}_{-\alpha}Z^{\mathrm{top}}_{f,x}
		\le\operatorname{ord}_{-\alpha}b_{f,x}
		\quad(\alpha>0),\qquad\text{or equivalently}\qquad
		b_{f,x}(s)Z^{\mathrm{top}}_{f,x}(s)\in\mathbb{C}[s].
	\end{flalign*}
	For motivic functions we formulate the assertion by a simultaneous
	bound on a denominator in the Grothendieck ring
	(Definition~\ref{main:def}).

	For homogeneous polynomials the blowup of the origin introduces
	the ratio $n/d$, where $n$ is the number of variables and $d$ is
	the degree. There are two distinct multiplicity questions. A symmetry
	can make the corresponding denominator dispensable. Conversely, a
	projective singularity can contribute a second factor of the same
	slope. In the latter case divisibility by the local Bernstein
	polynomial along a singular line gives only the larger of the two
	separate lower bounds at the vertex.

	The starting point for homogeneous polynomials is the work of
	Bath and Veys. Their Proposition~B and Lemma~2.12
	\cite{LinBV} separate the radial candidate from the local
	contributions of the projective divisor. For a projective divisor
	which is not a cone, their Theorem~C characterizes the root $-n/d$
	by the projective Bernstein polynomial and the trace of a
	semisimple annihilating derivation. For ternary forms they prove
	the global and local motivic root assertion, with arbitrary
	component multiplicities, when the reduced projective curve has
	only weighted homogeneous singularities
	\cite[Theorem A]{LinBV}. Their Theorem~E expresses the root
	criterion for projective curves that are neither cones nor normal
	crossing divisors in the coordinates of their Definition~D.
	Their Theorem~F also gives the multiplicity bound for
	non-arrangement forms in that standard form satisfying the
	non-traceless condition when no component has multiplicity $d/3$. Throughout, the numbering in \cite{LinBV}
	refers to the first arXiv version.

	M.~Saito \cite[Theorem 4]{SaiCone} proves the topological
	multiplicity assertion for equimultiple projective plane curves
	with weighted homogeneous singularities and, for $n\ge4$, for
	projective hypersurfaces with isolated homogeneous singularities.
	His results on repeated roots and on the pole order spectral
	sequence provide further criteria for the Bernstein--Sato
	polynomial \cite{SaiArr,TrSai}. For the isolated singularities
	that occur in the projective charts, Blanco, Budur and van der
	Veer \cite{BBV23} establish the motivic root assertion even in
	the semi-quasihomogeneous case. A recent preprint posted by Budur
	\cite{Bu26} states the root assertion for motivic poles of order at
	least $n-2$ in ambient dimension $n\ge3$, in particular for
	surfaces in threefolds.

	The distinction between a root and its multiplicity is essential
	here. If $b_{\mathrm{pr}}$ denotes the projective Bernstein polynomial
	of \cite[Definition 2.3]{LinBV}, the estimate of
	\cite[Proposition 3.23]{LinBV} gives
	\begin{flalign*}
		0\le\operatorname{ord}_{-n/d}b_F-\operatorname{ord}_{-n/d}b_{\mathrm{pr}}\le1
		\qquad(n\ge2).
	\end{flalign*}
	For a reduced equation the issue at a projective slope equal to
	$n/d$ is to attain the upper endpoint. We do so by constructing
	a quotient supported on the corresponding singular lines.
	For a plane curve with arbitrary multiplicities we also need to
	control the contribution of a strict transform of multiplicity
	$d/3$. This case is included in Sections~\ref{sec:planegysin}--\ref{sec:nonredtrace}.

	We treat both motivic series, including the finite group actions
	in the monodromic case. The hypotheses concern only the reduced
	projective hypersurface. In particular the local weights in
	dimension $n\ge4$ may be unequal. Our approach uses the idea of
	testing the Bernstein equation on intersection pairings developed
	by Chen, Shi and Zuo \cite{CSZ} for arrangements and Newton
	nondegenerate polynomials. Here the classes are constructed on
	products of strata with normal tori. The change of logarithmic
	representatives records multiplicities before evaluating the
	intersection. For localization formulas for cohomology intersection
	numbers we refer to Matsubara-Heo \cite{MH}.

	\subsection{Homogeneous polynomials and zeta functions}
	All varieties are complex. We write $\mathbf{1}_{\mathcal{P}}$ for
	one if the condition $\mathcal{P}$ holds and zero otherwise. Let $F\in\mathbb{C}[x_1,\ldots,x_n]$ be nonzero
	and homogeneous of degree $d>0$, and set
	\begin{flalign*}
		H=V_{\mathbb{P}^{n-1}}(F)_{\mathrm{red}},\qquad
		U=\mathbb{P}^{n-1}\setminus H,\qquad
		\Sigma=\operatorname{Sing}H,\qquad r=n/d.
	\end{flalign*}
	We distinguish $H$ from the projective divisor
	$D_F=\operatorname{div}_{\mathbb{P}^{n-1}}(F)$ with its multiplicities.
	The empty set is allowed for $H$ and for $\Sigma$. We assume that
	$\Sigma$ is finite. We say that $P\in\Sigma$ is
	\emph{quasihomogeneous} or \emph{weighted homogeneous}, as in
	\cite[Definition 3.20]{LinBV}, if in analytic coordinates centered
	at $P$ a reduced local equation is a unit times a polynomial
	$h_P$ with an isolated critical point and
	\begin{flalign*}
		h_P(\lambda^{w_1}y_1,\ldots,\lambda^{w_{n-1}}y_{n-1})
		=\lambda^{D_P}h_P(y),\qquad w_j,D_P\in\mathbb{Z}_{>0}.
	\end{flalign*}
	For a reduced $F$ define the \emph{angular slope}
	$\beta_P=W_P/D_P$ with $W_P=\sum_j w_j$. This number is independent of the
	chosen presentation, as proved in Section~\ref{sec:linecollision}.
	The \emph{radial slope} is $r$. By \cite[Lemma 3.17, Lemma 3.21 and Remark 3.22(d)]{LinBV},
	weighted homogeneity passes from the reduced germ to the divisor
	with its multiplicities and to the affine cone locally.

	\begin{definition}\label{in:bernstein}
		For a nonconstant polynomial $f$ in $b$ variables and $x\in V(f)$,
		write $\mathcal{D}_x$ for the ring of analytic differential operators at
		$x$. The local Bernstein--Sato polynomial $b_{f,x}$ is the monic
		generator of the ideal
		\begin{flalign*}
			\{p\in\mathbb{C}[s]\mid p(s)f^s\in\mathcal{D}_x[s]f^{s+1}\}.
		\end{flalign*}
		The symbol is taken in $\mathcal{O}_x[1/f,s]f^s$ with
		$\partial_i(af^s)=(\partial_i a+sa\partial_i f/f)f^s$.
		Write $b_f$ for the global polynomial using polynomial
		differential operators. For homogeneous $F$ it equals $b_{F,0}$
		by \cite[Remark 2.2(g)]{LinBV}. We write $\operatorname{ord}_{-\alpha} b$
		for the exponent of $s+\alpha$ in $b$. Put
		$\widetilde b_{f,x}=b_{f,x}/(s+1)$ and
		$\widetilde b_f=b_f/(s+1)$. Existence of the polynomial and rationality of
		its roots follow from Bernstein's theorem and Kashiwara's rationality
		theorem \cite{Be72,Ka77}.
	\end{definition}

	\begin{definition}\label{in:zeta}
		Choose an embedded log resolution, i.e.\ a proper birational
		morphism $\pi:Y\to\mathbb{C}^b$ which is an isomorphism off $V(f)$,
		with $Y$ smooth and
		$(\pi^{-1}V(f))_{\mathrm{red}}=\bigcup_i E_i$
		a simple normal crossings divisor with irreducible components $E_i$. Let
		$N_i=\operatorname{ord}_{E_i}(f\circ\pi)$ and
		$\nu_i=1+\operatorname{ord}_{E_i}(\pi^*\Omega)$, where $\Omega$ is the coordinate
		volume form. For a base $B=\{x\}$ or $B=V(f)$ put
		\begin{flalign*}
			S_I(B)=\pi^{-1}(B)\cap
			\left(\bigcap_{i\in I}E_i\ \setminus\bigcup_{j\notin I}E_j\right).
		\end{flalign*}
		For $e\in\mathbb{Z}_{>0}$ the twisted topological zeta function is
		\begin{flalign*}
			Z^{[e]}_{f,B}(s)=
			\sum_{\substack{\varnothing\ne I\\ e\mid N_i\ (i\in I)}}
			\chi_c(S_I(B))\prod_{i\in I}(\nu_i+sN_i)^{-1}.
		\end{flalign*}
		Here $\chi_c$ denotes Euler characteristic
		with compact supports. Write $Z^{\mathrm{top}}=Z^{[1]}$, use $x$ for $\{x\}$
		and omit $B$ in the global case. The associated Bernstein
		polynomial is $b_{f,B}=b_{f,x}$ or $b_f$, respectively.
	\end{definition}

	\begin{definition}\label{in:mot}
		Let $\mathcal{M}=K_0(\operatorname{Var}_{\mathbb{C}})[\mathbb{L}^{-1}]$
		be the Grothendieck ring of varieties with
		$\mathbb{L}=[\mathbb{A}^1]$ inverted. We also use $\mathcal{M}^{\widehat{\mu}}$
		for $\widehat{\mu}=\varprojlim_j\mu_j$, where $\mu_j$ is the group of
		$j$-th roots of unity. We use good actions factoring through a finite
		$\mu_j$, identified under inflation via
		$\mu_{aj}\to\mu_j$, $\zeta\mapsto\zeta^a$. Besides additivity for invariant decompositions we impose
		$[V]=\mathbb{L}^c[X]$ for every equivariant affine bundle $V\to X$ of
		rank $c$ with affine action on its fibers. A good action has every orbit in an
		affine open. Products use the diagonal action. In both rings
		$[X]=[X\setminus Z]+[Z]$ for a closed (invariant) subvariety $Z$.
		Put $q=\mathbb{L}^{-1}$.
		On the space of $j$-jets $x(t)$ modulo $t^{j+1}$ based in $B$, let
		$\mathcal{X}_j$ be the locus $\operatorname{ord}_t f(x(t))=j$, and $\mathcal{X}_{j,1}$
		its sublocus with leading coefficient one. Use the action
		$x(t)\mapsto x(\zeta t)$ on the latter. Our two motivic series are
		\begin{flalign*}
			Z^{\mathrm{mot}}_{f,B}(T)=\sum_{j\ge1}[\mathcal{X}_j]q^{bj}T^j,\qquad
			Z^{\widehat{\mu}}_{f,B}(T)=\sum_{j\ge1}[\mathcal{X}_{j,1},\mu_j]q^{bj}T^j .
		\end{flalign*}
		They have the normal crossings formulas of Denef and Loeser
		\cite[Theorem~3.3.1 and Corollary~3.3.2]{PlaneDL}.
	\end{definition}

	\begin{definition}\label{main:def}
		A denominator list $\mathfrak{D}$ is a finite multiset of pairs
		$(\nu,N)\in\mathbb{Z}_{>0}^2$. Put
		\begin{flalign*}
			D_{\mathfrak{D}}(T)=\prod_{(\nu,N)\in\mathfrak{D}}(1-q^\nu T^N),
			\qquad
			p_{\mathfrak{D}}(s)=\prod_{(\nu,N)\in\mathfrak{D}}(s+\nu/N).
		\end{flalign*}
		It presents a series $Z$ if $D_{\mathfrak{D}}Z$ is polynomial in $T$
		over the coefficient ring of $Z$. The order of $Z$ at slope
		$\alpha$ is the minimum count of entries with $\nu/N=\alpha$
		over all such lists. For the ordinary pole convention see \cite[Remark 2.7 and the
		discussion after Conjecture 2.11]{LinBV}. We ask for a single list for both series
		satisfying $p_{\mathfrak{D}}\mid b_{f,B}$.
	\end{definition}
	This formulation uses equality in power series rings even in the
	presence of zero divisors. Lemma~\ref{pre:common} explains how to take common denominators
	without increasing these bounds.

	\subsection{Intersections and their specialization}

	\begin{definition}\label{in:pair}
		For smooth $X$ of dimension $a$ and a flat regular singular line
		bundle $L$, use the twisted de Rham hypercohomology
		$H^j(X,L)=\mathbb{H}^j(X,\Omega_X^\bullet\otimes L,\nabla)$ and
		its compactly supported version. For the spaces and twists below the map
		$H_c^a\to H^a$ is invertible at generic parameters. If $p_c$ is the lift of $p$
		and $q'$ is a middle class for the dual connection, define
		\begin{flalign*}
			\langle p,q'\rangle_X
			=(2\pi i)^{-a}\int_X p_c\smile q' .
		\end{flalign*}
		We use the following intersections, taking an empty product of
		spaces to be a point. Choose a smooth stratum
		$S$ closed in a torus, a unit $a_S\in\mathcal{O}(S)^*$ (equal to one
		if no unit is specified) and
		an auxiliary monomial $b_S$ having nonzero order on every boundary
		divisor of a fixed smooth normal crossings compactification.
		Let $T^\circ$ be the locus $P\ne0$ in $(\mathbb{C}^*)^h/\Gamma$, where
		$\Gamma$ is a finite translation group of order $e$,
		$P=\prod_j(1+z_j^e)$ in covering coordinates and
		$z^N=\prod_j z_j^{N_j}$ is invariant. We take $\nu_j,N_j>0$
		integral. The trivial group is omitted from the notation.
		Use a basis of characters of the quotient to form their wedge
		$\varpi$ of logarithmic differentials. Set $M_j=\nu_j+sN_j$.
		The notation $\mathfrak{I}(S;M_1,\ldots,M_h;\Gamma)$ means the
		intersection on $S^2\times T^\circ$ for the connection
		\begin{flalign*}
			\mathrm{d}+s\,\mathrm{d}\log\!\left(\frac{a_S(x)}{a_S(y)}z^N\right)
			+\sum_j\nu_j\,\mathrm{d}\log z_j
			+\tau\,\mathrm{d}\log\!\left(\frac{b_S(x)}{b_S(y)}P\right).
		\end{flalign*}
		Write $\Delta:S\to S^2$ for the diagonal and
		$L_S=(\mathcal{O}_S,\mathrm{d}+s\,\mathrm{d}\log a_S+\tau\,\mathrm{d}\log b_S)$.
		Via $\Delta^*(L_S\boxtimes L_S^\vee)\simeq\mathcal{O}_S$ and the dual
		identification, set
		\begin{flalign*}
			p=\Delta_*1\boxtimes\varpi,\qquad
			p'=\Delta_*^\vee 1\boxtimes
			\frac{(-1)^{h(h-1)/2}\varpi}{P},
			\qquad \mathfrak{I}=\langle p,p'\rangle_{S^2\times T^\circ}.
		\end{flalign*}
		Here $\Delta_*^\vee$ is the Gysin map with the dual coefficients.
		Both classes have degree $2\dim S+h$. A scalar multiplier
		acts on the first class. A constructible $S$ means a sum over
		smooth pieces of the indicated kind. Section~\ref{sec:geometry}
		proves existence and independence of the auxiliary choices for
		the values. Specialization means evaluation at $\tau=0$ of the
		rational intersection number.
	\end{definition}

	\begin{definition}\label{in:marked}
		To specify the motivic construction, let $\mathcal{T}_I$ be the
		fiber product over $S_I(B)$ of the punctured normal lines of
		$E_i$ in $Y$, for $i\in I$. If $v=(v_i)$ lies over $x$, write
		$f\circ\pi=a\prod_{i\in I}x_i^{N_i}$ in local normal coordinates
		and put
		\begin{flalign*}
			\Phi_I(v)=a(x)\prod_{i\in I}\big(\mathrm{d}x_i(v_i)\big)^{N_i}.
		\end{flalign*}
		A change of frames multiplies $a(x)$ by the inverse of the
		factor acquired by the product. Take the normal pairing above
		with $S$ a point, $\Gamma$ trivial, $h=|I|$ and
		$\varpi=\bigwedge_{i\in I}\mathrm{d}\log z_i$ in a fixed order.
		Choose $j\in I$ and set
		\begin{flalign*}
			P_*=\prod_{i\ne j}(1+z_i),\qquad
			P_v=P_*(1-\Phi_I(v)z_j^{N_j}),\qquad
			\sigma_h=(-1)^{h(h-1)/2}.
		\end{flalign*}
		Use $P_v$ in the connection in place of $P$ and define
		\begin{flalign*}
			\Pi_v(s,\tau)=\left\langle\varpi,\
			\sigma_h\left(\frac{\varpi}{P_v}
			+\frac{M_j+N_j}{N_j}\frac{z_j^{-N_j}\varpi}{P_*}\right)
			\right\rangle_{\{P_v\ne0\}}.
		\end{flalign*}
		The indicated open set lies in the normal torus. Write
		$W_I=\{v\in\mathcal{T}_I\mid\Pi_v(s,-1)=0\}$, with equality in
		$\mathbb{C}(s)$. For $k\in\mathbb{Z}_{>0}^{I}$ put $N(k)=\sum_i k_iN_i$,
		$\nu(k)=\sum_i k_i\nu_i$. We use the action of $\mu_{N(k)}$ on
		$W_I$ induced by $v_i\mapsto\zeta^{k_i}v_i$.

	\end{definition}

	\subsection{Strong monodromy with multiplicities}
	For the radial contribution define
	\begin{flalign*}
		\mathfrak{g}_F=\{C\in\operatorname{Mat}_{n}(\mathbb{C})\mid
		(Cx)\cdot\nabla F=0\},\qquad
		\epsilon_F=
		\begin{cases}
			1&\text{if }\operatorname{tr} C=0\text{ for all }C\in\mathfrak{g}_F,\\
			0&\text{otherwise}.
		\end{cases}
	\end{flalign*}

	The trace condition is the one in the root criterion of
	\cite[Theorem C]{LinBV}, in view of \cite[Lemma 3.11]{LinBV}.
	We use it to specify the exponent of the radial factor in
	Theorem~\ref{main:cone}.

	\begin{thmletter}\label{main:cone}
		Let $F\in\mathbb{C}[x_1,\ldots,x_n]$ be homogeneous of degree $d>0$.
		Assume that the singular locus $\Sigma$ of $H=V_{\mathbb{P}^{n-1}}(F)_{\mathrm{red}}$
		is finite and that each point of $\Sigma$ is weighted homogeneous. For $B=V(F)$ or
		$B=\{x\}$ with $F(x)=0$, the following hold.
		\begin{enumerate}
			\item[\textup{(i)}] There are finitely many intersections $\mathcal{I}_j(s,\tau)$
			as in Definition~\ref{in:pair}, including scalar multipliers, such that
			\begin{flalign*}
				Z^{\mathrm{top}}_{F,B}(s)=\left.\sum_j \mathcal{I}_j(s,\tau)\right|_{\tau=0},
				\qquad b_{F,B}(s)\mathcal{I}_j(s,\tau)\in\mathbb{C}[s]\quad\text{for every }j .
			\end{flalign*}
			In fact, for each summand the product of its normal linear forms
			divides $b_{F,B}$ up to a nonzero scalar. The classes, strata and
			regroupings are chosen without computing $b_{F,B}$.
			\item[\textup{(ii)}] For every embedded log resolution the marked intersections of
			Definition~\ref{in:marked} satisfy
			\begin{flalign*}
				\Pi_v(s,\tau)=\frac{1+\tau\Phi_I(v)}{\prod_{i\in I} M_i}.
			\end{flalign*}
			In particular $W_I=\Phi_I^{-1}(1)$ is independent of the marked
			axis. Summing over nonempty $I$ and $k\in\mathbb{Z}_{>0}^I$, one has
			\begin{align*}
				Z^{\mathrm{mot}}_{F,B}(T)&=\sum_{I,k}[\mathcal{T}_I]\,q^{\nu(k)}T^{N(k)},\\
				Z^{\widehat{\mu}}_{F,B}(T)&=\sum_{I,k}[W_I,\mu_{N(k)}]\,q^{\nu(k)}T^{N(k)} .
			\end{align*}
			There is a common list $\mathfrak{D}$
			as in Definition~\ref{main:def} such that
			\begin{flalign*}
				D_{\mathfrak{D}}Z^{\mathrm{mot}}_{F,B}\in\mathcal{M}[T],\qquad
				D_{\mathfrak{D}}Z^{\widehat{\mu}}_{F,B}\in\mathcal{M}^{\widehat{\mu}}[T],
				\qquad p_{\mathfrak{D}}\mid b_{F,B}.
			\end{flalign*}
			In particular $b_{F,B} Z^{[e]}_{F,B}\in\mathbb{C}[s]$ for every $e\ge1$.
			\item[\textup{(iii)}] Suppose $F$ is reduced, $n\ge3$ and $d\ge2$.
			At the vertex the list in \textup{(ii)} can be chosen with
			\begin{equation}\label{main:list}
				p_{\mathfrak{D}}(s)=(s+1)(s+r)^{\epsilon_F}
				\prod_{\beta\in\{\beta_P:P\in\Sigma\}}(s+\beta).
			\end{equation}
			Each distinct $\beta$ occurs once in the product. At the vertex
			and globally the order at $\beta$ of each motivic series is
			$1+\mathbf{1}_{\beta=1}+\mathbf{1}_{\beta=r}$. If $\beta=r$, then
			$\operatorname{ord}_{-r}b_F=2+\mathbf{1}_{r=1}$.
		\end{enumerate}
	\end{thmletter}

	The denominator in \textup{(ii)} is a denominator of the two sums.
	The normal lists in \textup{(i)} are those of the intersections
	after the regroupings specified in the proof. An individual chart
	of an arbitrary resolution may have further factors.

	\subsection{Outline of the proof of Theorem A}
	For a smooth piece $S$ in a stratum the self-intersection of the
	diagonal gives $\chi_c(S)$. The lattice of characters of the normal
	torus gives the index $|\Gamma|$. The two identities used in the
	construction are
	\begin{align*}
		\mathfrak{I}(S;M_1,\ldots,M_h;\Gamma)
		&=\frac{|\Gamma|\chi_c(S)}{\prod_{j=1}^h M_j},\\
		M_j[\mathrm{d}\log z_j]&=[-\tau\,\mathrm{d}\log(1+z_j^{|\Gamma|})].
	\end{align*}
	The second follows from $\nabla(1)$ in one variable. In the
	rotation-invariant logarithmic complex, the quotient by the image
	of top forms regular at all $z_j=0$ is
	$\mathbb{C}(\tau)[s]/(\prod_j M_j)$, by Proposition~\ref{co:quot}.
	In the marked family the vanishing of the intersection at
	$\tau=-1$ selects the coefficient-one fiber. Keeping this family
	over $S$ retains the cover and its rotation action.

	For example, if $F$ is reduced, $n\ge3$ and $d\ge2$,
	the homogeneous formula of \cite[Lemma 2.12]{LinBV} and
	the angular intersections of Proposition~\ref{ge:cone} give
	\begin{equation}\label{main:formula}
		(1+s)Z^{\mathrm{top}}_{F,0}(s)=\frac{1}{n+ds}
		\left(n+s\chi_c(U)+s\sum_{P\in\Sigma}
		\frac{U_P/D_P-1}{s+\beta_P}\right).
	\end{equation}
	Here $U_P$ is the stabilizer-weighted Euler characteristic
	in \eqref{mo:UP}. At $\epsilon_F=0$ a torus action replaces
	this expression by a sum on its fixed directions, with no
	additional factor of slope $r$. At $\beta_P=r$ every linear
	symmetry has trace zero. In a quotient supported on the singular
	lines, the classes $u,z$ of Theorem~\ref{lc:double} satisfy
	\begin{flalign*}
		(s+r)u=z/d,\qquad (s+r)z=0,\qquad z\ne0 .
	\end{flalign*}
	This accounts for the square of $s+r$ in $\widetilde b_F$.
	The factor $s+1$ is retained separately even at $r=1$.
	For plane curves with unequal multiplicities we differentiate a
	homogeneous Bernstein identity and test its primitive by boundary
	residues on a cyclic cover.

	\subsection{Differential linear type and the projective singularities}
	The proof of Theorem~\ref{main:cone} uses a presentation of
	$\mathcal{D}_0[s]F^s$ by first-order operators at the vertex. This raises
	a separate question. Among homogeneous polynomials with isolated
	projective singularities, which ones admit such a presentation?

	\begin{definition}[{\cite[Definition 3.25]{LinBV}}]\label{in:linear}
		For a polynomial or an analytic germ $h$, let $\mathcal{D}$ be the
		corresponding ring of differential operators. Give coefficients
		degree zero and give $\partial_i$ and $s$ degree one. We say that
		$h$ is of \emph{differential linear type} if
		\begin{flalign*}
			\operatorname{Ann}_{\mathcal{D}[s]}h^s=\mathcal{D}[s]\big(\operatorname{Ann}_{\mathcal{D}[s]}h^s
			\cap F_1\mathcal{D}[s]\big),
		\end{flalign*}
		where $F_1$ denotes filtration degree at most one.
	\end{definition}

	The first-order relations are determined by logarithmic vector
	fields. For a vector field $\delta$ and a function $c$ one has
	\cite[Remark 3.26]{LinBV}
	\begin{flalign*}
		(\delta-cs)h^s=0\quad\Longleftrightarrow\quad
		\delta(h)=ch .
	\end{flalign*}
	For reduced local equations of locally quasihomogeneous free
	divisors, Calder\'on-Moreno and Narv\'aez-Macarro proved that these
	relations generate the annihilator \cite[Corollary 5.8(b)]{CMNM}.
	Narv\'aez-Macarro formulated differential linear type in this
	setting and proved that it follows from commutative linear type
	of the Jacobian ideal \cite[Definition 2.2.8 and Proposition 2.2.9]{NM08}.
	Walther established first-order generation for tame, strongly
	Euler-homogeneous, Saito-holonomic divisors
	\cite[Theorem 3.26]{LinWal}. For central indecomposable
	hyperplane arrangements he also used generation of
	$\operatorname{Ann}_{\mathcal{D}}F^s$ by derivations to obtain the root $-n/d$
	\cite[Theorem 5.13]{LinWal}.

	Bath and Veys extended this last argument to homogeneous
	polynomials. Suppose that $D_F$ is not a projective cone, so
	that no linear change of coordinates eliminates a variable.
	Their Proposition~3.27, together with Lemma~3.11 in
	\cite{LinBV}, gives
	\begin{flalign*}
		F\text{ of differential linear type},\quad\epsilon_F=1
		\quad\Longrightarrow\quad b_F(-r)=0 .
	\end{flalign*}
	In the proof of \cite[Theorem C]{LinBV} they apply Walther's
	theorem to obtain differential linear type from the geometric
	hypothesis of Theorem~\ref{main:cone}. Their root criterion then reads
	\begin{flalign*}
		b_F(-r)=0
		\quad\Longleftrightarrow\quad
		\epsilon_F=1\ \text{or}\ b_{\mathrm{pr}}(-r)=0 .
	\end{flalign*}
	When $b_{\mathrm{pr}}(-r)=0$, the multiplicity at the vertex is still
	undetermined by this equivalence. For a reduced $F$ with
	$\beta_P=r$, the proof of Theorem~\ref{lc:double} uses the
	first-order presentation to define a map $F^s\mapsto u$
	with $(s+r)u\ne0$ and $(s+r)^2u=0$. Verifying the logarithmic
	relations suffices precisely because they generate the annihilator.

	The next theorem gives the converse to the first-order generation
	statement used by Bath and Veys. It includes projective cones
	and allows the components to have different multiplicities.

	\begin{thmletter}\label{obs:criterion}
		Let $F$ be homogeneous of degree $d>0$ in $n\ge3$ variables,
		with arbitrary positive component multiplicities. Suppose
		$H=V_{\mathbb{P}^{n-1}}(F)_{\mathrm{red}}$ has finite singular locus. Then the following
		are equivalent.
		\begin{enumerate}
			\item[\textup{(i)}] Every singular point of $H$ is analytically weighted homogeneous.
			\item[\textup{(ii)}] $F$ has differential linear type in the polynomial Weyl algebra.
			\item[\textup{(iii)}] $F$ has differential linear type in the analytic local ring at the vertex.
		\end{enumerate}
	\end{thmletter}

	Only the implications from \textup{(i)} enter the proof of
	Theorem~\ref{main:cone}. The converse identifies the scope of
	the first-order presentation. If a projective germ fails to be
	quasihomogeneous, Section~\ref{sec:obstruction} constructs, on a
	transverse slice with local equation $g$, a point mass killed by
	all first-order relations. A Bernstein equation gives a further
	relation with
	\begin{flalign*}
		\big(b_g(s)-P(s)g\big)\delta_0=b_g(s)\delta_0\ne0 .
	\end{flalign*}
	Thus higher-order relations are indispensable in this case.
	Theorem~\ref{obs:criterion} leaves open whether the same
	monodromy bounds hold without the quasihomogeneity hypothesis.

	\subsection{Organization}
	Section~\ref{sec:prelim} fixes the resolution, specialization and
	duality conventions. Sections~\ref{sec:basic} and~\ref{sec:linear}
	recall the Bernstein estimates of Bath and Veys and identify
	the quotient at the vertex used in the multiplicity argument. Section~\ref{sec:geometry}
	constructs the diagonal and
	normal classes. Section~\ref{sec:lift} recovers the angular coefficient
	from the marked intersections. Section~\ref{sec:motive} computes the
	motivic contributions and removes the radial factor in the presence
	of a symmetry of nonzero trace. Section~\ref{sec:genuine} proves the
	lower bounds for the motivic orders. Section~\ref{sec:linecollision}
	treats equality of a projective slope with $n/d$.

	For projective plane curves Section~\ref{sec:planegysin} constructs
	the boundary class, Section~\ref{sec:smoothcancel} computes the
	covers on the resolution graph, Section~\ref{sec:plane} establishes
	the multiplicity bounds at its vertices and edges, and
	Section~\ref{sec:nonredtrace} treats the action of a symmetry with
	nonzero trace. Section~\ref{sec:complete} proves Theorem~\ref{main:cone}
	for all bases. Section~\ref{sec:sharp} gives sharp examples in every
	dimension at least four. Section~\ref{sec:radialexample} compares cones
	with equal motivic series and different radial Bernstein
	multiplicities. Section~\ref{sec:obstruction} proves
	Theorem~\ref{obs:criterion}.

	\subsection*{Use of artificial intelligence}
	The authors used ChatGPT (OpenAI) to assist in developing the
	proofs, checking computations, and drafting and revising the
	manuscript. The authors take responsibility for the mathematical
	arguments and the exposition.

	\section{Preliminaries}\label{sec:prelim}

	\subsection{Jets and the resolution formulas}
	Let $X$ be smooth of dimension $b$. For $j\ge0$ its jet scheme
	$J_j(X)$ represents the functor
	\begin{flalign*}
		A\longmapsto X(A[t]/(t^{j+1}))
	\end{flalign*}
	on complex algebras. Denote the truncation by
	$\psi_{k,j}:J_k(X)\to J_j(X)$ for $k\ge j$. In particular
	$J_0(X)=X$. If $X=\mathbb{A}^b$, a point has the expression
	$\gamma(t)=\sum_{l=0}^j a_l t^l$ with $a_l\in\mathbb{C}^b$.
	The order at most $j$ of $f(\gamma)$ and its first nonzero
	coefficient $\operatorname{ac}(f(\gamma))$ depend only on this jet. We take the
	order of the zero jet to be infinity.

	\begin{lemma}\label{pre:jet}
		Let $A\subset J_j(X)$ be constructible and invariant under the
		rotation action of a finite cyclic group. Then for $k\ge j$
		\begin{flalign*}
			[\psi_{k,j}^{-1}A]q^{bk}=[A]q^{bj}.
		\end{flalign*}
		The same formula holds after forgetting the action.
	\end{lemma}
	\begin{proof}
		Choose a finite partition by centers in open sets $V$ admitting
		an \'etale morphism to $\mathbb{A}^b$. Formal \'etaleness gives
		$J_l(V)=V\times_{\mathbb{A}^b}J_l(\mathbb{A}^b)$. Over each piece
		the remaining coordinates are $(a_{j+1},\ldots,a_k)$ and rotation
		by $\xi$ acts on $a_l$ by $\xi^l$. The affine lift relation gives
		$[\psi_{k,j}^{-1}A]=\mathbb{L}^{b(k-j)}[A]$ on each piece. Add the
		equalities and use $q=\mathbb{L}^{-1}$.
	\end{proof}

	Fix the data of Definition~\ref{in:zeta}. For a nonempty $I$ put
	$S_I=S_I(B)$, $m_I=\gcd_{i\in I}N_i$ and
	\begin{flalign*}
		X_i=\frac{q^{\nu_i}T^{N_i}}{1-q^{\nu_i}T^{N_i}} .
	\end{flalign*}
	The cyclic cover $\widetilde S_I$ has the local equation
	$z^{m_I}=a^{-1}$ when $f\circ\pi=a\prod_{i\in I}x_i^{N_i}$.
	For $x_i'=u_i x_i$ the new unit and the new coordinate are
	\begin{flalign*}
		a'=a\prod_i u_i^{-N_i},\qquad
		z'=z\prod_i u_i^{N_i/m_I}.
	\end{flalign*}
	These transitions satisfy the cocycle relation and commute with
	the multiplication action of $\mu_{m_I}$.

	\begin{theorem}[Denef--Loeser {\cite[Theorem 3.3.1 and Corollary 3.3.2]{PlaneDL}}]
		\label{pre:DL}
		For $B$ as in Definition~\ref{in:zeta} the two series are
		\begin{align}
			Z^{\mathrm{mot}}_{f,B}(T)
			&=\sum_{I\ne\varnothing} [S_I](\mathbb{L}-1)^{|I|}\prod_{i\in I}X_i,
			\label{pre:ordinary}\\
			Z^{\widehat{\mu}}_{f,B}(T)
			&=\sum_{I\ne\varnothing}[\widetilde S_I,\mu_{m_I}]
			(\mathbb{L}-1)^{|I|-1}\prod_{i\in I}X_i . \label{pre:mono}
		\end{align}
	\end{theorem}

	The restriction to $B$ is the pullback of the relative formulas
	over $V(f)$ followed by forgetting the map to $B$. We use the
	positive-order convention in both formulas.

	\subsection{The homogeneous resolution of Bath and Veys}
	\label{sec:bv}
	We fix the normalization of the formulas from
	\cite[Section 2.3, Lemma 2.12 and (2.6)]{LinBV}.
	For $n\ge2$ choose an embedded resolution
	$\pi:S\to\mathbb{P}^{n-1}$ of $D_F$. Denote the angular components by
	$E_i$, their numerical data by $(N_i,\nu_i)$, and their strata
	by $E_I^\circ$, including $E_\varnothing^\circ=U$.
	The induced resolution of the affine cone is the total space of
	$\pi^*\mathcal{O}_{\mathbb{P}^{n-1}}(-1)$. The zero section has data $(d,n)$ and
	the vertical components have data $(N_i,\nu_i)$, as in
	\cite[pp.~9--10]{LinBV}. Put
	\begin{flalign*}
		a=q^nT^d,\qquad
		B_F(T)=\sum_I[E_I^\circ]\prod_{i\in I}\big((\mathbb{L}-1)X_i\big),
		\qquad M_F=\{x\in\mathbb{C}^n:F(x)=1\}.
	\end{flalign*}
	The normalized form of \cite[Lemma 2.12, (2.5)]{LinBV} is
	\begin{equation}\label{bv:ordinary}
		Z^{\mathrm{mot}}_{F,0}=(\mathbb{L}-1)\frac{a}{1-a}B_F,\qquad
		Z^{\mathrm{mot}}_F=(\mathbb{L}-1)\left(\frac{B_F}{1-a}-[U]\right).
	\end{equation}
	Specifically, substitute $T=\mathbb{L}^{-s}$ in their displayed
	resolution expression, remove its overall factor $\mathbb{L}^{-n}$
	and omit the constant coefficient in the global series. Indeed,
	we use the jet weight $q^{nj}$ of \cite[Definition 2.6]{LinBV}
	in degree $j$, starting at $j=1$, and
	$[\mathbb{C}^n\setminus V(F)]=(\mathbb{L}-1)[U]$. The vertex series has zero
	constant coefficient. These conventions also apply to the
	ordinary series in \cite[Theorem 2.8 and Proposition 5.2]{LinBV}.
	The order of a pole is unaffected by this change.

	\begin{proposition}\label{bv:both}
		With the scalar $\mu_d$-action on $M_F$, the positive-order
		series satisfy
		\begin{align}
			Z^{\mathrm{mot}}_{F,0}&=a\big(Z^{\mathrm{mot}}_F+(\mathbb{L}-1)[U]\big),\label{bv:naive}\\
			Z^{\widehat{\mu}}_{F,0}&=a\big(Z^{\widehat{\mu}}_F+[M_F]\big).\label{bv:action}
		\end{align}
		For either series the lists presenting the global function are
		exactly those presenting the vertex function.
	\end{proposition}
	\begin{proof}
		The first identity is \eqref{bv:ordinary}. For the second,
		denote by $\widetilde E_{0I}^\circ$ the cover of the stratum of
		the zero section indexed by $I$ in the angular resolution.
		For $I=\varnothing$ it is $M_F$ with scalar action.
		For $I\ne\varnothing$, let $m=\gcd_{i\in I} N_i$ and $h=\gcd(m,d)$.
		Over a piece of $E_I^\circ$ with chosen frames write
		$F\circ\pi_{\mathrm{cone}}=t^d u\prod_i z_i^{N_i}$.
		The cover off the zero section, in the variables $(t,y)\in\mathbb{G}_{m}^2$,
		has equation $y^m t^d=u^{-1}$ with $\mu_m$ acting on $y$.
		The primitive character
		\begin{flalign*}
			w=y^{m/h}t^{d/h}
		\end{flalign*}
		extends to a basis of the character lattice. The equation becomes
		$w^h=u^{-1}$, with $\mu_m$ acting through $\mu_h$ on $w$.
		The second character contributes a punctured line by the affine
		lift relation. Stratifying by the choices of frames, the class
		of this cover off the zero section is
		$(\mathbb{L}-1)[\widetilde E_{0I}^\circ]$. Thus, with
		\begin{flalign*}
			C_F=\sum_{I\ne\varnothing}(\mathbb{L}-1)^{|I|}
			[\widetilde E_{0I}^\circ]\prod_{i\in I}X_i,
		\end{flalign*}
		formula \eqref{pre:mono} gives
		\begin{flalign*}
			Z^{\widehat{\mu}}_{F,0}=\frac a{1-a}\big([M_F]+C_F\big),\qquad
			Z^{\widehat{\mu}}_F-Z^{\widehat{\mu}}_{F,0}=C_F .
		\end{flalign*}
		Eliminating $C_F$ proves \eqref{bv:action}. For a polynomial
		$D(T)$, either identity has the form $DZ_0=q^nT^d(DZ+Dc)$
		with $c$ constant. Since $q$ is invertible and multiplication
		by $T^d$ shifts coefficients, $DZ_0$ is polynomial if and only
		if $DZ$ is polynomial.
	\end{proof}

	\subsection{Local coordinates and cyclic quotients}
	We regard ordinary classes as equivariant classes with trivial
	action. A germ $g$ at the origin in $\mathbb{C}^b$ determines jet loci by
	Definition~\ref{in:mot} using its Taylor polynomials. Let
	$Y_j(g)=\mathcal{X}_{j,1}(g,\{0\})$, where $\mathcal{X}_{j,1}$
	is the jet locus of Section~\ref{sec:intro}.

	\begin{lemma}\label{mo:change}
		Both local series are invariant under formal changes of coordinates
		with invertible linear part and multiplication by a unit.
	\end{lemma}
	\begin{proof}
		Write $g'=u(g\circ\phi)$ with $u(0)\ne0$. For any based jet $x$
		the transformation $x(t)\mapsto\phi(x(t))\bmod t^{j+1}$ is polynomial
		in its coefficients, with inverse obtained from $\phi^{-1}$.
		It commutes with $t\mapsto\zeta t$. For $\lambda^j=u(0)$ we have
		\begin{flalign*}
			[t^j]g(\phi(x(\lambda t)))=u(0)[t^j]g(\phi(x(t)))=[t^j]g'(x(t))
		\end{flalign*}
		whenever the first $j-1$ coefficients vanish. The first map
		identifies the order loci, and its composite with rescaling
		identifies their coefficient-one loci equivariantly.
	\end{proof}

	For a good $\mu_j$-action on $Y$ and $e\ge1$ define
	\begin{flalign*}
		P_e[Y]=[Y/\mu_{j/h},\mu_h],\qquad h=\gcd(e,j).
	\end{flalign*}
	The residual group is identified by $\zeta\mapsto\zeta^{j/h}$.
	In particular $P_1$ gives the ordinary quotient with trivial action.
	Here $P_1$ takes its values in the ordinary ring, with trivial action
	if viewed in the equivariant ring.

	\begin{lemma}\label{mo:quot}
		These assignments are compatible with inflation. The $P_e$ extend to additive
		$\mathbb{Z}[\mathbb{L},\mathbb{L}^{-1}]$-linear
		operators, applied coefficientwise to power series. One has
		\begin{flalign*}
			Z^{\mathrm{mot}}_{g,B}=(\mathbb{L}-1)P_1Z^{\widehat{\mu}}_{g,B}
		\end{flalign*}
		for any of the indicated bases $B$.
	\end{lemma}
	\begin{proof}
		For the natural quotient $\pi:\mu_{aj}\longrightarrow\mu_j$,
		$\zeta\mapsto\zeta^a$, one has
		\begin{flalign*}
			\pi\big((\mu_{aj})^e\big)=(\mu_j)^e=\mu_{j/h}.
		\end{flalign*}
		The quotient sets and actions after inflation therefore coincide.
		We verify the affine lift relation for the quotient by a subgroup $B$
		of a finite abelian group $A$, keeping the residual action.
		Stratify the base by its stabilizer $K$ and then by invariant affine
		pieces, obtained by inverse images of affine strata on the finite
		quotient. A torsor under a vector bundle has a section on an affine
		base. Averaging this section gives an equivariant origin. Decompose
		the resulting vector bundle by the characters of $K$. Extend each
		character to $A$ and twist by its inverse. The twisted bundles descend
		along the free $A/K$-action, hence are trivial on the inverse images
		of a further stratification of the quotient. More explicitly, on such a stratum $Z$ the bundle has the form
		\begin{flalign*}
			V|_Z\simeq\bigoplus_{\chi\in K^\vee}
			\pi_Z^* W_\chi\otimes\widetilde\chi,\qquad
			\pi_Z:Z\longrightarrow Z/(A/K),
		\end{flalign*}
		where $\widetilde\chi$ extends $\chi$ and $W_\chi$ is trivial
		on the chosen quotient stratum. Thus the fiber action is diagonal.

		On a coordinate support of size $l$, the quotient of the fiber torus
		by $B\cap K$ is a torus of dimension $l$, on which the remaining
		action is diagonal in character coordinates. Descending along the
		free action of $B/(B\cap K)$ gives a product of punctured line bundles
		over the base quotient, with compatible residual action. By the affine
		lift and scissor relations its class is $(\mathbb{L}-1)^l$ times the
		class of that quotient. In detail, the characters on a coordinate
		support $I$ which are trivial on $B\cap K$ form a finite-index
		sublattice of $\mathbb{Z}^I$. In a basis of this lattice the induced
		action on each coordinate is by a character, giving the indicated
		punctured line bundles by descent. In rank $r$ this gives
		\begin{flalign*}
			[V|_Z/B,A/B]=[Z/B,A/B]\sum_{I\subseteq\{1,\ldots,r\}}
			(\mathbb{L}-1)^{|I|}
			=\mathbb{L}^r[Z/B,A/B].
		\end{flalign*}
		This proves the first assertion. For the second,
		rescaling the parameter identifies the order-$j$ locus with
		\begin{flalign*}
			(\mathbb{G}_m\times Y_j(g))/\mu_j,\qquad
			\zeta(u,y)=(\zeta^{-1}u,\zeta y).
		\end{flalign*}
		Indeed adjoining a $j$-th root of the leading coefficient trivializes
		the angular normalization and the displayed group is its deck group.
		The punctured-line calculation gives
		\begin{flalign*}
			q^{bj}[\mathcal{X}_j(g,\{0\})]
			=q^{bj}(\mathbb{L}-1)[Y_j(g)/\mu_j]
			=(\mathbb{L}-1)P_1[T^j]Z^{\widehat{\mu}}_{g,0}.
		\end{flalign*}
		The same proof works with the center jet varying over a
		constructible base, since rotation fixes that center.
	\end{proof}

	\subsection{Denominator lists and specialization}

	\begin{lemma}\label{pre:common}
		For a finite collection of presentations in either ring there is
		a common list whose count at each slope is the largest count among
		the given lists. The same list presents every sum in a fixed ring.
	\end{lemma}
	\begin{proof}
		For each slope $\alpha$ let $L_\alpha$ be the least common multiple
		of the $N$ at that slope and $a_\alpha$ their maximal count in a
		single list. Then $L_\alpha\alpha$ is integral. With $X=q^\nu T^N$
		and $c=L_\alpha/N$ we have
		\begin{flalign*}
			1-q^{L_\alpha\alpha}T^{L_\alpha}
			=(1-X)\sum_{j=0}^{c-1}X^j .
		\end{flalign*}
		It follows that
		$\prod_\alpha(1-q^{L_\alpha\alpha}T^{L_\alpha})^{a_\alpha}$
		is a polynomial multiple of each given denominator. Multiplying
		by it and adding proves the second assertion.
	\end{proof}

	For a complex variety $V$ write
	\begin{flalign*}
		E_c(V;u,v)=\sum_{a,p,q'}(-1)^a
		\dim_{\mathbb{C}}\operatorname{Gr}_F^p\operatorname{Gr}_{p+q'}^W
		H_c^a(V,\mathbb{C})\,u^p v^{q'} .
	\end{flalign*}
	Here $F^\bullet$ and $W_\bullet$ are the Hodge and weight
	filtrations. The exact sequence for a closed subset and the
	K\"unneth formula for mixed Hodge structures \cite{ColInv} give
	\begin{flalign*}
		E_c(V)=E_c(Z)+E_c(V\setminus Z),\qquad
		E_c(V\times V')=E_c(V)E_c(V'),\qquad E_c(\mathbb{L})=uv .
	\end{flalign*}
	Thus $E_c$ extends to $\mathcal{M}$, with $E_c(V;1,1)=\chi_c(V)$.

	\begin{lemma}\label{end:twist}
		Suppose $\mathfrak{D}$ presents the naive series. Then
		$p_{\mathfrak{D}}(s) Z^{[e]}_{f,B}(s)$ is polynomial for every $e\ge1$.
	\end{lemma}
	\begin{proof}
		Apply $E_c$ to \eqref{pre:ordinary}, setting
		both variables equal to $\exp(\epsilon/2)$. For a primitive $e$-th
		root of unity $\zeta$, substitute $T=\zeta\exp(-s\epsilon)$.
		The normal crossings expansion of the naive function has a factor
		\begin{flalign*}
			\frac{(\exp\epsilon-1)\zeta^N}
			{\exp((\nu+Ns)\epsilon)-\zeta^N}
		\end{flalign*}
		for every component in a stratum. Its limit is $(\nu+Ns)^{-1}$
		if $e\mid N$, and zero otherwise. Hence the limit of the series
		as a rational function is precisely $Z^{[e]}_{f,B}(s)$.
		In the presentation with denominator $D_{\mathfrak{D}}$ let $c$
		be the number of entries with $e\mid N$. Write $J=\{i:e\mid N_i\}$, with repeated entries indexed
		separately. The factors of the realized denominator satisfy
		\begin{flalign*}
			1-\zeta^{N_i}\exp(-(\nu_i+N_i s)\epsilon)=
			\begin{cases}
				(\nu_i+N_i s)\epsilon+O(\epsilon^2)&i\in J,\\
				1-\zeta^{N_i}+O(\epsilon)&i\notin J.
			\end{cases}
		\end{flalign*}
		Thus its first nonzero coefficient is
		\begin{flalign*}
			[\epsilon^c]D_{\mathfrak{D}}(\zeta e^{-s\epsilon})
			=\prod_{i\notin J}(1-\zeta^{N_i})
			\prod_{i\in J}(\nu_i+N_i s)
		\end{flalign*}
		after realization. All the numerator coefficients are
		polynomials in $s$. Existence of the limit forces the coefficients
		below degree $c$ to vanish. If $A=D_{\mathfrak{D}} Z^{\mathrm{mot}}_{f,B}$ and $A_c(s)$ is the
		coefficient of $\epsilon^c$ in its specialization, then
		\begin{flalign*}
			p_{\mathfrak{D}}(s)Z^{[e]}_{f,B}(s)=
			\frac{A_c(s)\prod_{i\notin J}(s+\nu_i/N_i)}
			{\prod_{i\notin J}(1-\zeta^{N_i})\prod_{i\in J}N_i}
			\in\mathbb{C}[s].
		\end{flalign*}
		This also proves independence of the chosen resolution.
	\end{proof}

	\subsection{Duality and transposition}
	For a smooth complex variety $X$ of dimension $b$ and a regular
	singular flat line bundle $L$ write
	\begin{flalign*}
		H^j(X,L)=\mathbb{H}^j(X,\Omega_X^\bullet\otimes L,\nabla).
	\end{flalign*}
	We use the comparison with cohomology of the horizontal local
	system and its compactly supported version \cite{ColDel}. Whenever
	the comparison map $H_c^j(X,L)\to H^j(X,L)$ is an isomorphism
	we denote its inverse by $p\mapsto p_c$. Our normalization is
	\begin{equation}\label{ge:pair}
		\langle p,q\rangle_X
		=\operatorname{Tr}_X(p_c\smile q),\qquad
		\operatorname{Tr}_X(\gamma)=(2\pi\mathrm{i})^{-b}\int_X\gamma ,
		\quad q\in H^{2b-j}(X,L^\vee).
	\end{equation}
	Gysin maps have the corresponding de Rham normalization, so
	integration of a Gysin class against a compactly supported class is
	integration on the source against the pullback. Exterior products
	use the usual graded sign. Parameters will first be taken at generic
	complex values. All the intersection numbers below are rational in
	the parameters by their explicit calculation.

	\begin{lemma}\label{pre:gysin}
		For a closed embedding $j:Z\hookrightarrow X$ of smooth varieties
		of codimension $c$ and a flat line $L$, use the Gysin morphism
		$j_*:H^l(Z,j^*L)\to H^{l+2c}(X,L)$. For complementary classes
		with the second class compactly supported,
		\begin{flalign*}
			\operatorname{Tr}_X(j_*a\smile b)
			=\operatorname{Tr}_Z(a\smile j^*b).
		\end{flalign*}
		For two varieties $X_1,X_2$ of dimensions $b_1,b_2$, respectively,
		and middle-dimensional classes for which all three pairings are defined as in
		\eqref{ge:pair},
		\begin{flalign*}
			\langle p_1\boxtimes p_2,q_1\boxtimes q_2\rangle_{X_1\times X_2}
			=(-1)^{b_1 b_2}
			\langle p_1,q_1\rangle_{X_1}\langle p_2,q_2\rangle_{X_2}.
		\end{flalign*}
	\end{lemma}
	\begin{proof}
		The de Rham Thom class has fiber integral $(2\pi\mathrm{i})^c$.
		Its multiplication with the pullback of $a$ in the normal bundle
		and integration against $b$ give the first formula, since
		$(2\pi\mathrm{i})^{-b}(2\pi\mathrm{i})^c=(2\pi\mathrm{i})^{-\dim Z}$.
		For the second formula use $p_{1,c}\boxtimes p_{2,c}$ as compact
		lift. Moving $q_1$ past $p_{2,c}$ gives the sign
		$(-1)^{\deg q_1\deg p_2}=(-1)^{b_1 b_2}$. The normalized integral
		then factors by the product formula.
	\end{proof}

	\begin{lemma}\label{pre:transpose}
		Write an operator as $P(s)=\sum_\alpha a_\alpha(s)\partial^\alpha$,
		and put $P(s)^t=\sum_\alpha(-\partial)^\alpha\circ a_\alpha(s)$.
		For $\Omega=\mathrm{d}y_1\wedge\cdots\wedge\mathrm{d}y_b$ and a
		local section $v$ of the rank one system represented by $f^s$,
		\begin{flalign*}
			u P(s)v\,\Omega-(P(s)^t u)v\,\Omega=\mathrm{d}\eta
		\end{flalign*}
		for a form $\eta$ of degree $b-1$ with coefficients in the same
		system, whenever $u$ is holomorphic and single valued.
	\end{lemma}
	\begin{proof}
		For $P=\partial_i$ use
		\begin{flalign*}
			(u\partial_i v+(\partial_i u)v)\Omega
			=\mathrm{d}(uv\,\iota_{\partial_i}\Omega).
		\end{flalign*}
		Multiplication by a function is self-transpose. For $P=AB$ the
		difference is the sum of the differences for $(A,u,Bv)$ and
		$(B,A^tu,v)$, since $(AB)^t=B^t A^t$. Induct on the order and
		sum over $\alpha$. The formulas commute with a constant change
		of branch of $f^s$.
	\end{proof}

	\section{The point contribution to a Bernstein equation}\label{sec:basic}
	Let $\mathcal{D}$ denote the ring of germs of analytic differential
	operators on a smooth complex space, and let $D$ denote a polynomial
	Weyl algebra. The distinction is relevant in
	Proposition~\ref{glob:upper}.
	For a germ $h$ vanishing at the point under consideration put
	\begin{flalign*}
		J_h=(h,h_1,\ldots,h_b),\qquad h_i=\partial_i h,\qquad
		\widetilde b_h=b_h/(s+1).
	\end{flalign*}
	The subscript on a local Bernstein polynomial will be suppressed
	when its base point is clear.

	\begin{lemma}\label{glob:reduced}
		The monic generator of
		$\{p\in\mathbb{C}[s]:p h^s\in\mathcal{D}[s]J_h h^s\}$ is $\widetilde b_h$.
		Both $b_h$ and $\widetilde b_h$ are unchanged under local analytic
		coordinates, multiplication by a unit, or addition of variables
		on which $h$ does not depend.
	\end{lemma}
	\begin{proof}
		In a Bernstein equation $b_h(s)h^s=P(s)h^{s+1}$ put the
		coefficients of $P$ on the left. Evaluation at $s=-1$ gives
		$b_h(-1)=h P(-1)1$. Thus $b_h(-1)=0$ and the derivative-free
		coefficient of $P$ is divisible by $s+1$. Every positive-order
		term has a last derivative, to which one applies
		$\partial_i h^{s+1}=(s+1)h_i h^s$. In particular, writing $P=(s+1)a+\sum_i P_i\partial_i$ gives
		\begin{flalign*}
			\widetilde b_h(s)h^s=a h^{s+1}+\sum_iP_i h_i h^s .
		\end{flalign*}
		Conversely, if $p(s)h^s=Qh^{s+1}+\sum_i Q_i h_i h^s$, then
		\begin{flalign*}
			(s+1)p(s)h^s=\left((s+1)Q+\sum_iQ_i\partial_i\right)h^{s+1},
			\quad b_h(s)\mid(s+1)p(s).
		\end{flalign*}
		Coordinate invariance follows by conjugation, and invariance under
		units is \cite[Remark 2.2(b)]{LinBV}. For an extra variable,
		extend a Bernstein equation in one direction. In the other, write
		all derivatives on the right, discard the terms differentiating
		that variable, and restrict the coefficients to its zero section.
		The assertions for $\widetilde b_h$ follow by division by $s+1$.
	\end{proof}

	\begin{lemma}[{\cite[Remark 2.2(a), (g)]{LinBV}}]\label{glob:monomial}
		In local coordinates, for $h=\prod_{i=1}^a x_i^{m_i}$, $m_i\ge1$,
		one has
		\begin{flalign*}
			b_h(s)=\prod_{i=1}^a\prod_{j=1}^{m_i}(s+j/m_i).
		\end{flalign*}
	\end{lemma}

	For $n\ge2$ let $g_P$ be a local equation of $D_F$ at $P$,
	including all multiplicities. In the notation of
	\cite[Definition 2.3 and Remark 2.4]{LinBV}, put
	\begin{flalign*}
		b_{\mathrm{pr}}(s)=b_{D_F}(s)=
		\operatorname{lcm}_{P\in H} b_{g_P,P}(s)
		=\operatorname{lcm}_{x\in V(F)\setminus\{0\}} b_{F,x}(s).
	\end{flalign*}
	An empty least common multiple is one.

	\begin{proposition}[Bath--Veys {\cite[Remarks 2.2, 2.4 and Proposition 3.23]{LinBV}}]
		\label{glob:upper}
		For any homogeneous polynomial $F$ of degree $d>0$ in $n\ge2$ variables,
		\begin{flalign*}
			b_{\mathrm{pr}}\mid b_F=b_{F,0},\qquad
			b_F\mid b_{\mathrm{pr}}\prod_{0\le j<n(d-1)}
			\left(s+\frac{n+j}{d}\right).
		\end{flalign*}
		In particular at every root the increase from $b_{\mathrm{pr}}$ to $b_F$
		is at most one. If $\epsilon_F=0$, then
		$\operatorname{ord}_{-n/d}b_F=\operatorname{ord}_{-n/d}b_{\mathrm{pr}}$.
	\end{proposition}
	\begin{proof}
		The displayed bound enlarges the product of
		\cite[Proposition 3.23]{LinBV} by allowing every index in its range.
		For the last assertion retain their restriction $\Xi_j\ne R_j$.
		If $\operatorname{tr} C\ne0$ for $C\in\mathfrak{g}_F$, then the eigenvalue of
		$(Cx)\cdot\partial$ on $1$ is $0\ne-\operatorname{tr} C$. Thus
		$\Xi_0=R_0=\mathbb{C}$ in that proposition. The index zero is omitted,
		and no other index can contribute $s+n/d$.

		The point support in this bound can also be read directly from
		\cite[proof of Proposition 3.23, (3.5)]{LinBV}.
		Let $v=b_{\mathrm{pr}}(s)[F^s]$ in $D[s]F^s/D[s]F^{s+1}$.
		By that proof $\mathfrak{m}^Nv=0$ for some $N$, and
		\begin{flalign*}
			(ds+n+j)D[s]\mathfrak{m}^j v\subseteq D[s]\mathfrak{m}^{j+1}v .
		\end{flalign*}
		After localization at $s=-n/d$ the factors on the left are
		units for $j\ge1$. Descending from $N$ gives $\mathfrak{m} v=0$ there.
	\end{proof}

	\subsection{The weighted volume}
	Let $h$ have an isolated critical point at the origin in $b$ variables
	and be homogeneous of degree $D$ for positive integral weights $w_i$.
	Use $W=\sum_i w_i$, $\beta=W/D$, $dy=dy_1\wedge\cdots\wedge dy_b$ and
	$Y=\sum_i(w_i/D)y_i\partial_i$. In particular $Yh=h$.

	\begin{proposition}\label{glob:weighted}
		Let $A_h=\mathbb{C}[y_1,\ldots,y_b]/(\partial_1h,\ldots,\partial_b h)$,
		graded by $\deg y_i=w_i$, and let
		$\mathcal{W}_h=\{c\ge0:(A_h)_c\ne0\}$. Then
		\begin{flalign*}
			\widetilde b_h(s)=
			\prod_{c\in\mathcal{W}_h}\left(s+\frac{W+c}{D}\right),
			\qquad \operatorname{ord}_{-\beta}b_h=1+\mathbf{1}_{\beta=1}.
		\end{flalign*}
		Moreover $h^{-\beta}dy$ is nonzero in top twisted de Rham
		cohomology of the local complement, and so is its product by
		any holomorphic unit. This holds in any analytic coordinates and
		for any local equation of the same divisor.
	\end{proposition}
	\begin{proof}
		For the polynomial calculation mentioned in
		\cite[Remark 3.29]{LinBV} we use the formula of Brian\c{c}on,
		Granger and
		Maisonobe \cite{BGM86}. We use the statement in
		\cite[Theorem 2.4]{Popa} with weights $w_i/D$.
		The set of weights of a graded monomial basis is
		$\{c/D:c\in\mathcal{W}_h\}$, without repetitions. Since
		$(A_h)_0=\mathbb{C}$, the asserted multiplicity follows.

		We prove the assertion about the volume. Use polynomial differential
		forms graded by $\deg y_i=\deg dy_i=w_i$. Write
		\begin{flalign*}
			\mathcal{B}=\Omega^b_{\mathrm{pol}}/
			(\mathrm{d}h\wedge\mathrm{d}\Omega^{b-2}_{\mathrm{pol}}),
		\end{flalign*}
		using zero for negative degrees. Multiplication by $h$ is well defined
		because $h\,\mathrm{d}h\wedge\mathrm{d}\eta=\mathrm{d}h\wedge\mathrm{d}(h\eta)$.
		It is injective. In fact if $h\gamma=\mathrm{d}h\wedge\mathrm{d}\eta$
		for a homogeneous top form of weight $c$, then
		$\mathrm{d}h\wedge(\iota_Y\gamma-\mathrm{d}\eta)=0$. The partials are
		a regular sequence in the polynomial ring, since any other common
		zero would scale to the origin. Koszul exactness gives
		$\iota_Y\gamma-\mathrm{d}\eta=\mathrm{d}h\wedge\tau$. Hence
		$(c/D)\gamma=-\mathrm{d}h\wedge\mathrm{d}\tau$. Here $c>0$.

		We first treat the constant volume on the affine complement
		$X=\mathbb{C}^b\setminus V(h)$. If it were zero, regular singular comparison
		\cite{ColDel} and affineness would give an algebraic primitive for
		the differential $\nabla_{h,-\beta}=\mathrm{d}-\beta\,\mathrm{d}\log h\wedge$.
		In fact, for a holomorphic coefficient $u$ with $u(0)\ne0$, suppose
		$u\,dy=\nabla_{h,-\beta}\xi$ with a meromorphic primitive whose only
		poles are in $h=0$. Write $\xi=h^{-p}\xi_0$ with $p\ge0$ and
		$\xi_0$ holomorphic. The degree $W+(p+1)D$ part of the equality
		after clearing $h^{p+1}$ is
		\begin{flalign*}
			u(0) h^{p+1}dy=h\,\mathrm{d}\zeta-(p+\beta)\,\mathrm{d}h\wedge\zeta ,
			\qquad \zeta=(\xi_0)_{W+pD}.
		\end{flalign*}
		Since $p+\beta>0$, we have
		\begin{flalign*}
			\mathrm{d}h\wedge\zeta=h\gamma,\qquad
			\gamma=(p+\beta)^{-1}\big(\mathrm{d}\zeta-u(0)h^pdy\big),
			\quad \deg\gamma=W+pD.
		\end{flalign*}
		Again $\zeta=\iota_Y\gamma+\mathrm{d}h\wedge\tau$. Since
		$\mathrm{d}\iota_Y\gamma=(p+\beta)\gamma$, substitution gives
		$u(0) h^pdy=-\mathrm{d}h\wedge\mathrm{d}\tau$. This contradicts
		injectivity and $[dy]\ne0$ in $\mathcal{B}$, the latter following
		by evaluation at the critical point.

		In particular the constant volume has nonzero global class.
		Choose a compact twisted cycle $\Gamma$ in $X$ detecting it by
		the de Rham pairing with homology with dual coefficients. The
		positive real dilation $D_t(y)=(t^{w_i}y_i)_i$ satisfies
		$h(D_t y)=t^D h(y)$ and $D_t^*dy=t^Wdy$. Transporting the
		branches along that dilation gives
		\begin{flalign*}
			\lim_{t\downarrow0}\int_{(D_t)_*\Gamma}h^{-\beta}u\,dy
			=\lim_{t\downarrow0}t^{W-D\beta}
			\int_\Gamma h^{-\beta}u(D_t y)\,dy
			=u(0)\int_\Gamma h^{-\beta}dy\ne0 .
		\end{flalign*}
		These cycles lie in arbitrarily small balls. Thus the local class
		is nonzero. For $g=v(h\circ\phi)$ the coefficient after changing
		variables is multiplied by
		$(v\circ\phi^{-1})^{-\beta}\det d\phi^{-1}$, a holomorphic unit
		after a local choice of branch.

	\end{proof}

	\begin{lemma}\label{glob:powers}
		For a nonzero germ $G$ vanishing at the origin and $a\ge1$,
		\begin{flalign*}
			b_G(as)\mid b_{G^a}(s),\qquad
			Z^{\mathrm{top}}_{G^a,0}(s)=Z^{\mathrm{top}}_{G,0}(as),\qquad
			Z^{\mathrm{mot}}_{G^a,0}(T)=Z^{\mathrm{mot}}_{G,0}(T^a).
		\end{flalign*}
		If $Z^{\widehat{\mu}}_{G,0}$ has a denominator presentation by scalar binomials,
		replacing $T$ by $T^a$ in the denominator gives one for $Z^{\widehat{\mu}}_{G^a,0}$.
	\end{lemma}
	\begin{proof}
		After $v=as$ the generator $G^{v+a}$ belongs to
		$\mathcal{D}[v]G^{v+1}$. A Bernstein equation for $G^a$ thus gives one for
		$G$. The next two assertions follow by multiplying resolution
		multiplicities by $a$ or directly by orders of arcs. For the last
		assertion let $\mathrm{Ind}_a$ send a variety $V$ with $\mu_j$-action
		to $(\mu_{aj}\times V)/\mu_j$, with the quotient by
		$(\xi,x)\mapsto(\xi\zeta^{-1},\zeta x)$ and residual multiplication
		on the first coordinate. This is a union of $a$ copies of $V$ with
		the generator permuting them and acting by the old generator on
		return. The description proves compatibility with inflation,
		scissors and affine lifts, and $\mathbb{Z}[\mathbb{L}^{\pm1}]$-linearity.
		For order $aj$ of $G^a$, the leading coefficient of $G$ is an
		$a$-th root of unity. Rotation by $\mu_{aj}$ permutes the $a$
		fibers transitively, with stabilizer $\mu_j$. Coefficients beyond
		degree $j$ are equivariant affine lifts canceled by the jet normalization.
		Therefore
		\begin{flalign*}
			Z^{\widehat{\mu}}_{G^a,0}(T)=\mathrm{Ind}_a\big(Z^{\widehat{\mu}}_{G,0}(T^a)\big)
		\end{flalign*}
		coefficientwise. For every scalar denominator $D(T)$ it follows that
		\begin{flalign*}
			D(T^a)Z^{\widehat{\mu}}_{G^a,0}(T)
			=\mathrm{Ind}_a\!\left((DZ^{\widehat{\mu}}_{G,0})(T^a)\right).
		\end{flalign*}
		A polynomial on the right before induction stays polynomial.
	\end{proof}

	\section{A first-order presentation and the quotient at the vertex}
	\label{sec:linear}

	Let $R=\mathbb{C}[x_1,\ldots,x_n]$, $n\ge2$, and let $F\in R$ satisfy
	the hypotheses of Theorem~\ref{main:cone}. Write $D$ for its Weyl
	algebra, $\mathfrak{m}=(x_1,\ldots,x_n)$ and $E=\sum_i x_i\partial_i$.
	Set
	\begin{flalign*}
		\mathcal{T}_F=\{\delta\in\operatorname{Der}_{\mathbb{C}}R:\delta(F)=0\},
		\qquad (\mathcal{T}_F)_0=\{(Cx)\cdot\partial:C\in\mathfrak{g}_F\}.
	\end{flalign*}
	These are $\operatorname{Der}_R(-\log_0 F)$ and its degree-zero
	part in \cite[Definition 3.6]{LinBV}. We reserve the term
	\emph{projective cone} for a divisor whose equation is independent
	of a variable after a linear change of coordinates, as in
	\cite[Remark 2.4(b)]{LinBV}.

	\subsection{The presentation used on the singular lines}
	For a reduced equation compare also the criterion for the
	gradient ideal in \cite[Proposition 2.3]{LinFN}.
	The following presentation is the one used by Bath and Veys.

	\begin{proposition}[{\cite[proof of Theorem C]{LinBV}, \cite[Theorem 3.26]{LinWal}}]
		\label{lin:ann}
		Let $\mathcal{D}_0$ be the ring of analytic differential operators at
		the vertex. For either $\mathscr{D}=D$ or $\mathscr{D}=\mathcal{D}_0$ one has
		\begin{flalign*}
			\operatorname{Ann}_{\mathscr{D}[s]}F^s
			=\mathscr{D}[s](E-ds)+\mathscr{D}[s]\mathcal{T}_F .
		\end{flalign*}
		In particular the polynomial syzygies suffice in the analytic ring.
	\end{proposition}
	\begin{proof}
		For $n\ge3$ and $D_F$ not a projective cone, use the proof of
		\cite[Theorem C, pp.~21--22]{LinBV}.
		In that proof local weighted homogeneity is checked for the
		divisor with its multiplicities, and tameness and Saito holonomicity
		are checked on the reduced support. Walther's theorem
		\cite[Theorem 3.26]{LinWal} applies in both categories.
		At the vertex the kernel of the row $(F_{x_1},\ldots,F_{x_n})$
		over $\mathcal{O}_0$ is $\mathcal{O}_0\otimes_R\mathcal{T}_F$ by flatness.
		Indeed $R_{\mathfrak{m}}$ and $\mathcal{O}_0$ have a common completion faithfully
		flat over each. This gives the asserted choice of generators.

		For completeness, choose the smallest $m$ such that after a linear
		change $F=G(x_1,\ldots,x_m)$. If $m<n$, the reduced hypersurface
		of $G$ in $\mathbb{P}^{m-1}$ is smooth. A singular point there would give
		a family of singular points of $H$ of dimension $n-m>0$ by varying
		the unused coordinates. Thus the same reference applies to $G$
		when $m\ge3$. When $m=2$, the divisor is a central arrangement of
		lines with multiplicities. The reduced arrangement is tame since
		logarithmic forms on a smooth surface are reflexive, hence locally
		free. The arrangement case of Walther's theorem
		\cite[Theorems 3.26 and 5.2]{LinWal} gives the presentation.
		For $m=1$, $G=c x_1^d$. In the ring of operators in one variable
		one can divide a polynomial in the central variable $s$ on the left
		by $s-x_1\partial_1/d$, leaving a remainder $P=\sum_j a_j\partial_1^j$.
		A nonzero remainder of order $k$ cannot annihilate $G^s$, since
		\begin{flalign*}
			[s^k]G^{-s}P G^s=a_k d^k x_1^{-k}\ne0.
		\end{flalign*}

		Finally, modulo the left ideal generated by the $\partial_i$ for
		$i>m$, write any polynomial operator as $\sum_\gamma x''^\gamma
		P_\gamma(x',\partial_{x'},s)$, with $x'=(x_1,\ldots,x_m)$ and
		$x''=(x_{m+1},\ldots,x_n)$. Independence of the monomials in $x''$
		shows that it annihilates $F^s$ precisely when all $P_\gamma$
		annihilate $G^s$. The additional derivatives belong to $\mathcal{T}_F$,
		and $E-\sum_{i\le m}x_i\partial_i$ belongs to their left ideal.
		The polynomial presentation passes to $\mathcal{D}_0$ by tensoring the
		kernel of $D[s]\to R[1/F,s]F^s$ over $R$ with $\mathcal{O}_0$.
	\end{proof}

	\subsection{The quotient and the radial root}
	By \cite[Lemma 3.11]{LinBV}, if a linear derivation annihilates
	$F$, its semisimple part also annihilates $F$ and has the same
	trace. Consequently, for $n\ge3$ and $D_F$ not a projective
	cone, \cite[Theorem C]{LinBV} reads
	\begin{equation}\label{lin:root}
		b_F(-r)=0
		\quad\Longleftrightarrow\quad
		\epsilon_F=1\ \text{or}\ b_{\mathrm{pr}}(-r)=0 .
	\end{equation}
	For a projective cone the identity follows from
	\cite[Remark 2.4(b)]{LinBV}, since scaling an unused variable
	gives $\epsilon_F=0$ and $b_F=b_{\mathrm{pr}}$.
	To detect a factor of $\widetilde b_F$ even when $r=1$ we need
	the target of the map in \cite[Proposition 3.27]{LinBV}.

	\begin{proposition}[The vertex quotient of Bath and Veys]
		\label{lin:trace}
		Put
		\begin{flalign*}
			Q_F=\mathcal{D}_0[s]F^s/\mathcal{D}_0[s]\mathfrak{m} F^s,\qquad
			\Delta_0=\mathcal{D}_0/\mathcal{D}_0\mathfrak{m} .
		\end{flalign*}
		For $\epsilon_F=1$ one has $Q_F\simeq\Delta_0$ with $s$ acting
		by $-r$. In particular $b_{F,0}(-r)=0$. For $\epsilon_F=0$ one
		has $Q_F=0$ and there are linear coordinates and integers $c_i$
		satisfying
		\begin{flalign*}
			F(t^{c_1}x_1,\ldots,t^{c_n}x_n)=F(x),\qquad
			\sum_i c_i\ne0 .
		\end{flalign*}
	\end{proposition}
	\begin{proof}
		If $\epsilon_F=1$, there is no unused coordinate. By the ideal
		inclusion in the proof of \cite[Proposition 3.27, pp.~20--21]{LinBV}
		and Proposition~\ref{lin:ann},
		\begin{flalign*}
			\operatorname{Ann}_{D[s]} F^s\subseteq D[s]\mathfrak{m}+D[s](n+ds).
		\end{flalign*}
		This inclusion applies also for a binary form with no unused
		coordinate. The reverse inclusion after adding $D[s]\mathfrak{m}$ follows
		from $n+ds=\sum_i\partial_i x_i-(E-ds)$. Extension to $\mathcal{O}_0$
		therefore gives
		\begin{flalign*}
			Q_F\simeq\Delta_0[s]/(n+ds)\Delta_0[s]\simeq\Delta_0\ne0 .
		\end{flalign*}
		Since $F\in\mathfrak{m}$, $b_{F,0}$ annihilates $Q_F$.

		If $\epsilon_F=0$, choose $C\in\mathfrak{g}_F$ of nonzero trace.
		By \cite[Remark 3.12]{LinBV},
		$0=((Cx)\cdot\partial)[F^s]=-\operatorname{tr}(C)[F^s]$ in $Q_F$.
		This forces $Q_F=0$. Diagonalize the semisimple part as above.
		If $A$ has the exponents of the monomials of $F$ as rows, its
		weight vector belongs to $\ker_{\mathbb{C}} A$ and has nonzero sum.
		Since $\ker_{\mathbb{C}} A=\mathbb{C}\otimes_{\mathbb{Q}}\ker_{\mathbb{Q}} A$,
		one rational basis vector has nonzero sum. Clearing denominators
		gives the integers $c_i$.
	\end{proof}

	\section{Intersections on the strata and their normal tori}\label{sec:geometry}

	We construct the two classes of each pairing before computing its
	value. The angular classes are Gysin images of the diagonal. The
	normal classes use the integral character lattice of the normal
	torus. Both the stabilizer index of a weighted chart and the shift
	by the order of the volume form will enter through these classes.

	\subsection{The diagonal of a stratum}

	\begin{lemma}\label{ge:aux}
		A constructible stratum has a finite partition into smooth locally
		closed pieces $S$ that embed as closed subvarieties of algebraic
		tori. Each such $S$ admits a compactification with simple normal
		crossings boundary and a Laurent monomial $b_S$ whose order along
		each boundary component is nonzero.
	\end{lemma}
	\begin{proof}
		In an irreducible piece choose a smooth dense affine open
		$V\hookrightarrow\mathbb{A}^k$, closed in that affine space.
		Translation makes $S=V\cap\mathbb{G}_{m}^k$ dense in $V$. The complement has
		smaller dimension, so induction gives the partition. Resolve the
		closure in $(\mathbb{P}^1)^k$, leaving $S$ unchanged. Every boundary
		divisor maps into the zero or pole set of a coordinate, since $S$
		is closed in $\mathbb{G}_{m}^k$. In particular, for $v_E=(\operatorname{ord}_E z_i)_{i=1}^k$,
		\begin{flalign*}
			v_E\ne0,\qquad a\in\mathbb{Z}^k\setminus\bigcup_E v_E^\perp
			\quad\Longrightarrow\quad \operatorname{ord}_E(z^a)=v_E\cdot a\ne0
			\quad\text{for all } E.
		\end{flalign*}
		A finite union of proper rational hyperplanes cannot contain
		$\mathbb{Z}^k$. Take $b_S=z^a$, and $b_S=1$ for a point.
	\end{proof}

	Fix a piece $S$ of dimension $b$, and a unit $a$ on $S$. Put
	\begin{flalign*}
		L_S=\big(\mathcal{O}_S,\mathrm{d}+s\,\mathrm{d}\log a+\tau\,\mathrm{d}\log b_S\big)
	\end{flalign*}
	with $\tau$ an auxiliary parameter. Let $\Delta:S\hookrightarrow S^2$
	be the diagonal. On it the two coefficient lines cancel by evaluation.
	This defines two ordinary Gysin classes
	\begin{flalign*}
		\delta_S=\Delta_*1\in H^{2b}(S^2,L_S\boxtimes L_S^\vee),\qquad
		\delta_S^\vee=\Delta_*1\in H^{2b}(S^2,L_S^\vee\boxtimes L_S).
	\end{flalign*}

	\begin{lemma}\label{ge:diagonal}
		At generic parameters the compact-support lifts exist uniquely on
		$S$ and $S^2$ for the indicated coefficients. One has
		\begin{flalign*}
			\langle\delta_S,\delta_S^\vee\rangle_{S^2}
			=\chi_c(S).
		\end{flalign*}
	\end{lemma}
	\begin{proof}
		The residue along a boundary component $E$ is
		$s\operatorname{ord}_E a+\tau\operatorname{ord}_E b_S$, which is generically nonintegral.
		The cohomology of each boundary polydisk with the boundary removed
		vanishes, since a punctured coordinate disk with nontrivial scalar
		monodromy has an acyclic circle complex. In fact the complex
		for $k$ punctured factors is the tensor product
		\begin{flalign*}
			\bigotimes_{j=1}^{k}
			\left[\mathbb{C}\xrightarrow{\ \exp(-2\pi\mathrm{i}\lambda_j)-1\ }\mathbb{C}\right],
			\qquad \lambda_j=\operatorname{Res}_{E_j}\nabla .
		\end{flalign*}
		A factor is contractible as soon as $\lambda_j\notin\mathbb{Z}$. Hence for the open inclusion
		$j$ the morphism $j_!\to Rj_*$ is an isomorphism on the local
		system and on its dual. This gives the compact-support isomorphisms
		on $S$ and, by exterior product, on $S^2$.

		Affineness gives $H^i(S,L_S)=0$ for $i>b$ by the complex of
		global regular forms. Compact-support comparison and duality give
		the same vanishing for $i<b$. Choose bases
		$u_j\in H^b(S,L_S)$ and $v_j\in H^b(S,L_S^\vee)$ satisfying
		$\operatorname{Tr}_S((u_i)_c\smile v_j)=\delta_{ij}$.
		Placing compact support on the other factor gives the same integral
		by compatibility with the forgetful map. The projection formula
		and K\"unneth isomorphism give
		\begin{flalign*}
			\delta_S=(-1)^b\sum_j u_j\boxtimes v_j,\qquad
			\delta_S^\vee=\sum_j v_j\boxtimes u_j.
		\end{flalign*}
		Indeed the pairing of $u_i\boxtimes v_i$ with
		$v_j\boxtimes u_k$ is $\delta_{ij}\delta_{ik}$, since the exterior
		product sign $(-1)^{b^2}$ cancels the sign of reversing the second
		pair. The restriction of $v_j\boxtimes u_k$ to the diagonal has
		normalized integral $(-1)^b\delta_{jk}$, and that of
		$u_j\boxtimes v_k$ has integral $\delta_{jk}$.
		Taking the trace and then using a finite cellular complex and
		Poincar\'e duality gives
		\begin{flalign*}
			\langle\delta_S,\delta_S^\vee\rangle
			=(-1)^b\dim H^b(S,L_S)
			=\chi(S,L_S)=\operatorname{rank}(L_S)\chi(S)=\chi_c(S).
		\end{flalign*}
	\end{proof}

	\subsection{The integral logarithmic volume}
	Let $z_1,\ldots,z_h$ be coordinates on a torus $\widehat T$ and
	let $\Gamma\subset\widehat T$ be a finite subgroup of order $e$,
	acting by multiplication. Write $T=\widehat T/\Gamma$ and
	$\pi:\widehat T\to T$. Suppose a monomial $z^N$ is invariant,
	where $N_j>0$. Given positive integers $\nu_j$ put
	\begin{flalign*}
		M_j=\nu_j+sN_j,\qquad
		P(z)=\prod_{j=1}^h(1+z_j^e),\qquad T^\circ=T\setminus\{P=0\}.
	\end{flalign*}
	The forms $\mathrm{d}\log z_j$ descend because they are invariant, even when
	the functions $z_j$ do not. On $T^\circ$ use the connection
	\begin{equation}\label{ge:normalconnection}
		\nabla_T=\mathrm{d}+\sum_j M_j\,\mathrm{d}\log z_j+\tau\,\mathrm{d}\log P.
	\end{equation}
	For an integral basis $u_1,\ldots,u_h$ of the character lattice of
	$T$ let $\varpi=\mathrm{d}\log u_1\wedge\cdots\wedge\mathrm{d}\log u_h$.
	The two classes will be represented by
	\begin{flalign*}
		p_T=\varpi,\qquad
		q_T=(-1)^{h(h-1)/2}\frac{\varpi}{P}
	\end{flalign*}
	for $\nabla_T$ and its dual, respectively. A change of integral
	basis changes both forms by the same sign.

	\begin{lemma}\label{ge:normal}
		The compact-support comparison is an isomorphism at generic parameters,
		and
		\begin{flalign*}
			\langle p_T,q_T\rangle_{T^\circ}
			=\frac{e}{\prod_j M_j}.
		\end{flalign*}
	\end{lemma}
	\begin{proof}
		On the cover the connection is an exterior product. In one variable
		its residues at zero, the roots of $1+z^e$ and infinity are
		$M$, $\tau$ and $-M-e\tau$. They are all generically nonintegral.
		Thus comparison holds on the cover and descends by finite trace.
		For the two one-forms $\mathrm{d}\log z$ and $\mathrm{d}\log z/(1+z^e)$ the local
		primitive $v$ of the first solves
		\begin{flalign*}
			\mathrm{d}v+(M\,\mathrm{d}\log z+\tau\,\mathrm{d}\log(1+z^e))v=\mathrm{d}\log z .
		\end{flalign*}
		In a local parameter $w$, write the connection form as
		$\lambda\,\mathrm{d}\log w+\mathrm{d} A(w)$ and $\mathrm{d}\log z=f(w)\mathrm{d}\log w$.
		Then
		\begin{flalign*}
			[w^j](e^A v)=\frac{[w^j](e^A f)}{j+\lambda},\qquad j\ge0 .
		\end{flalign*}
		For nonintegral $\lambda$ this gives a unique holomorphic solution
		with the same lower bound on the convergence radius as $e^A f$. At zero $v(0)=1/M$, and at the roots of
		$1+z^e$ the constant term is zero. The second form is regular
		at infinity. To compute the compact lift, subtract $\nabla_T(\chi v)$
		on each punctured disk, where $\chi$ equals one near the puncture
		and vanishes near the outer circle. For $\eta=\mathrm{d}\log z/(1+z^e)$,
		$\mathrm{d}\log z\wedge\eta=0$ and $\nabla_T^\vee\eta=0$. With the inner
		circle oriented counterclockwise, Stokes' formula gives
		\begin{align*}
			\langle\mathrm{d}\log z,\eta\rangle
			&=-\frac1{2\pi\mathrm{i}}\sum_x\int_{\mathrm{annulus}_x}
			\mathrm{d}(\chi_x v_x\eta)
			=\sum_x\operatorname{Res}_x(v_x\eta)=\frac1M .
		\end{align*}

		The pullback of the character lattice is the sublattice of characters
		trivial on $\Gamma$, of index $e$. Indeed its quotient is the
		character group of $\Gamma$. Hence
		$\pi^*\varpi=\pm e\,\mathrm{d}\log z_1\wedge\cdots\wedge\mathrm{d}\log z_h$.
		The sign in $q_T$ cancels the sign of putting the two forms of
		each line next to each other in the integral. Both pulled-back
		forms contribute the determinant $e$ in absolute value, and
		integration over the cover multiplies the integral downstairs by
		$e$. Therefore
		\begin{flalign*}
			e\langle p_T,q_T\rangle_{T^\circ}
			=e^2\prod_j M_j^{-1}.
		\end{flalign*}
	\end{proof}

	On $S^2\times T^\circ$ take the external product of $L_S$,
	$L_S^\vee$ and \eqref{ge:normalconnection}. The positive connection
	form, displayed on the cover, is
	\begin{equation}\label{ge:connection}
		s\,\mathrm{d}\log\left(\frac{a(x)}{a(y)}z^N\right)
		+\sum_j\nu_j\,\mathrm{d}\log z_j
		+\tau\,\mathrm{d}\log\left(\frac{b_S(x)}{b_S(y)}P(z)\right).
	\end{equation}
	Write $\mathfrak{I}(S;M_1,\ldots,M_h;\Gamma)$ for the intersection
	of $\delta_S\boxtimes p_T$ and $\delta_S^\vee\boxtimes q_T$.
	When the group is trivial we suppress it. An empty list means
	$T$ is a point. For a constructible set the notation denotes the
	sum over a refinement from Lemma~\ref{ge:aux}.

	\begin{proposition}\label{ge:product}
		With the above normalizations one has
		\begin{equation}\label{ge:intersection}
			\mathfrak{I}(S;M_1,\ldots,M_h;\Gamma)
			=\frac{|\Gamma|\chi_c(S)}{\prod_j M_j}.
		\end{equation}
		The value is independent of the refinement and of the auxiliary
		monomials, and admits specialization at $\tau=0$.
	\end{proposition}
	\begin{proof}
		Lemma~\ref{pre:gysin} gives the exterior product sign $(-1)^{h(2\dim S)}=1$. By
		Lemmas~\ref{ge:diagonal} and~\ref{ge:normal} the trace is
		\begin{flalign*}
			\langle\delta_S,\delta_S^\vee\rangle_{S^2}
			\langle p_T,q_T\rangle_{T^\circ}
			=\chi_c(S)\frac{e}{\prod_jM_j}.
		\end{flalign*}
		Use $\chi_c(S)=\sum_\alpha\chi_c(S_\alpha)$ for any refinement.
		The right side is constant in $\tau$. Specialization uses this
		rational value even if the comparison map at zero fails to be
		invertible.
	\end{proof}

	\begin{remark}
		The second term of \eqref{ge:connection} records the
		volume form. For a normal expression
		$F_{\mathrm{in}}=a(x)z^N$ and a pulled-back volume with normal factor
		$\prod_j z_j^{\nu_j-1}\mathrm{d}z_j$, the coefficient in the
		logarithmic frame is $z^\nu$. On the cover multiplication by
		$z^\nu$ identifies \eqref{ge:normalconnection} with the twist
		$s\,\mathrm{d}\log z^N+\tau\,\mathrm{d}\log P$. It changes the positive and dual
		representatives by the factors $z^\nu$ and $z^{-\nu}$,
		respectively. Indeed
		\begin{flalign*}
			z^{-\nu}\big(\mathrm{d}+s\,\mathrm{d}\log z^N+\tau\,\mathrm{d}\log P\big)z^\nu
			=\mathrm{d}+\sum_i(\nu_i+sN_i)\mathrm{d}\log z_i+\tau\,\mathrm{d}\log P .
		\end{flalign*}
	\end{remark}

	\subsection{Moving the positive class away from a resonant boundary}
	There is a second use of the normal torus calculation. Once a factor
	has been supplied by a Bernstein equation, it can be applied to the
	class itself.

	\begin{lemma}\label{ge:move}
		Fix $s_0\in\mathbb{C}$ and let $J=\{j:M_j(s_0)=0\}$. If a polynomial
		$b(s)$ vanishes to order at least $|J|$ at $s_0$, multiplication by
		$b(s)$ gives a representative of the positive class in
		\eqref{ge:intersection} whose pairing is regular at $s_0$.
		If $\prod_j M_j$ divides $b$, then the pairing with this new
		representative is polynomial.
	\end{lemma}
	\begin{proof}
		On the covering torus, let $\nabla_j$ be the single-variable
		connection from \eqref{ge:normalconnection}. The exact form
		\begin{flalign*}
			\nabla_j(1)=M_j\,\mathrm{d}\log z_j+\tau\,\mathrm{d}\log(1+z_j^e)
		\end{flalign*}
		gives the replacement
		\begin{equation}\label{ge:replace}
			M_j[\mathrm{d}\log z_j]=[-\tau\,\mathrm{d}\log(1+z_j^e)].
		\end{equation}
		Apply this in the exterior product for each $j\in J$, leaving the
		other factors unchanged. The new forms are invariant under
		$\Gamma$ and equality of classes descends by finite trace.
		Multiply the result by $b(s)/\prod_{j\in J}M_j$, regular at $s_0$.
		The diagonal class is unchanged.

		In a replaced variable the new positive form is regular at zero,
		so the primitive has zero constant term there at generic parameters.
		Write $v_x$ for this primitive near a removed point $x$ and
		$\eta=\mathrm{d}\log z_j/(1+z_j^e)$. At a root $a^e=-1$,
		\begin{flalign*}
			v_a(a)=\frac{\operatorname{Res}_a(-\tau\mathrm{d}\log(1+z_j^e))}
			{\operatorname{Res}_a(M_j\mathrm{d}\log z_j+\tau\mathrm{d}\log(1+z_j^e))}
			=-1,\qquad
			\operatorname{Res}_a\eta=\frac1{a\,e a^{e-1}}=-\frac1e .
		\end{flalign*}
		The dual form is regular at infinity. Hence the local
		calculation on this line gives
		\begin{flalign*}
			\sum_x\operatorname{Res}_x(v_x\eta)
			=\sum_{a^e=-1}(-1)(-1/e)=1 .
		\end{flalign*}
		In particular this calculation has no denominator in $s$.
		The remaining normal factors are regular at $s_0$, and the
		diagonal intersection is constant by Lemma~\ref{ge:diagonal}.
		For the polynomial assertion apply \eqref{ge:replace} in all
		the variables. All these equalities are taken at generic parameters
		and then continued as intersection numbers.
	\end{proof}

	\subsection{The quotient of the logarithmic lattice}\label{sec:cochains}
	We give an integral version of the preceding calculation. It records
	the number of replacements required \emph{before} the scalar
	intersection is taken. Put $R=\mathbb{C}(\tau)[s]$. Let $\widehat X=(\mathbb{P}^1)^h$ and
	let $D$ be the union of the
	coordinate divisors $z_j=0,\infty$ and $1+z_j^e=0$. The
	logarithmic complex is
	\begin{flalign*}
		\left(\Omega_{\widehat X}^\bullet(\log D)\otimes_{\mathbb{C}} R,\quad
		\mathrm{d}+\left(\sum_j M_j\,\mathrm{d}\log z_j+
		\tau\sum_j\mathrm{d}\log(1+z_j^e)\right)\wedge\right).
	\end{flalign*}
	We use the invariant forms
	\begin{flalign*}
		\alpha_j=\mathrm{d}\log z_j,\qquad
		\gamma_j=-\tau\,\mathrm{d}\log(1+z_j^e),\qquad
		\alpha=\alpha_1\wedge\cdots\wedge\alpha_h .
	\end{flalign*}
	Up to an invertible constant, $\alpha$ is the positive integral
	volume form. Integrality of coefficients here means that no
	nonconstant polynomial in $s$ has been inverted.

	\begin{proposition}\label{co:quot}
		In the logarithmic complex invariant under the separate rotations
		$z_j\mapsto\zeta_j z_j$, $\zeta_j^e=1$, let $\mathcal{H}$ be the
		top cohomology over $R$ and let $\mathcal{H}_0$ be the image of
		the top forms regular at all $z_j=0$. Then
		\begin{equation}\label{co:formula}
			\mathcal{H}=R\cdot[\alpha],\qquad
			\mathcal{H}_0=R\cdot[\gamma_1\wedge\cdots\wedge\gamma_h],\qquad
			\mathcal{H}/\mathcal{H}_0\simeq R/\left(\prod_j M_j\right).
		\end{equation}
		For $M_i=\nu_i+N_i s$, $M_j=\nu_j+N_j s$ with
		$\rho_i=\nu_i/N_i\ne\rho_j=\nu_j/N_j$, there is an identity
		\begin{equation}\label{co:split}
			[\alpha_i\wedge\alpha_j]=
			\frac{[\alpha_i\wedge\gamma_j]-(N_j/N_i)[\gamma_i\wedge\alpha_j]}
			{\nu_j-\rho_i N_j}.
		\end{equation}
		Both assertions persist under exterior product with unchanged
		normal factors, with \eqref{co:formula} interpreted for the selected
		factors.
	\end{proposition}
	\begin{proof}
		In the variable $u_j=z_j^e$ the compactification is $\mathbb{P}^1$
		with logarithmic divisor $\{0,-1,\infty\}$. The logarithmic
		sheaves in degrees zero and one are $\mathcal{O}$ and $\mathcal{O}(1)$, so
		they have no higher cohomology. Pullback identifies their global
		sections with the rotation-invariant logarithmic forms upstairs.
		Indeed an invariant logarithmic coefficient at a branch point is
		a power series in $z_j^e$ and $\mathrm{d}\log z_j=e^{-1}\mathrm{d}\log u_j$.
		This gives the tensor product of the complexes
		\begin{flalign*}
			R\longrightarrow R\alpha_j\oplus R\gamma_j,\qquad
			1\longmapsto M_j\alpha_j-\gamma_j .
		\end{flalign*}
		The coefficient of $\gamma_j$ is a unit. Thus the last cokernel
		is free on $[\alpha_j]$, and the top group of the tensor product
		is free on $[\alpha]$. A global logarithmic top form without
		residue at any of the zero divisors must have the $\gamma_j$
		factor at every index, since the other basis element $\alpha_j$
		has residue one there. This proves \eqref{co:formula} by
		\eqref{ge:replace}. In the same complex
		$M_j-(N_j/N_i)M_i=\nu_j-\rho_iN_j$ proves \eqref{co:split}.
		The relations have invariant primitives and therefore also hold
		on the quotient by $\Gamma$.
	\end{proof}

	\begin{corollary}\label{co:scalar}
		Let $C_f$ be the $\mathbb{C}[s]$-span of $[f^s]$ in
		$\mathcal{D}[s]f^s/\mathcal{D}[s]f^{s+1}$, with $\mathcal{D}$ interpreted as the analytic
		ring at the specified point
		or as the polynomial Weyl algebra globally.
		There is an $R$-linear map
		\begin{flalign*}
			R\otimes_{\mathbb{C}[s]}C_f\longrightarrow \mathcal{H}/\mathcal{H}_0,
			\qquad 1\otimes [f^s]\longmapsto [\alpha]\bmod\mathcal{H}_0
		\end{flalign*}
		if and only if $\prod_j M_j$ divides the corresponding Bernstein
		polynomial. If such a map exists, it is surjective.
	\end{corollary}
	\begin{proof}
		The source and target are cyclic $R$-modules with presentations
		$R/(b_f)$ and $R/(\prod_j M_j)$, respectively, by definition and
		\eqref{co:formula}. Sending generator to generator is well defined
		if and only if $(b_f)\subseteq(\prod_jM_j)$.
	\end{proof}

	This criterion concerns the specified logarithmic lattice. In
	Section~\ref{sec:linecollision} the quotient for two coincident
	factors will be realized inside a module supported on singular
	lines.

	\subsection{The projective and weighted charts}
	Write $m=n-1$, $A=n+ds$, $U=\mathbb{P}^m\setminus H$. Use the reduced
	support for the stratification of $H$, writing its irreducible
	components as $C_i$ with multiplicities $m_i$ in $F$. Put
	\begin{flalign*}
		\Sigma=\operatorname{Sing}(H_{\mathrm{red}}),\qquad
		C_i^\circ=C_i\setminus\Sigma,\qquad L_i=1+m_i s .
	\end{flalign*}
	In the weighted charts below $n\ge3$ and $\Sigma$ is finite.
	For $n\ge4$ we take $F$ reduced.
	For $n=3$ we allow arbitrary multiplicities. At a point $P\in\Sigma$
	take a dehomogenization $g_P$. Unless the reduced plane support is
	a node, choose a weighted homogeneous representative $h_P$ of
	the full equation, up to an analytic coordinate change and a unit.
	Such a representative exists by \cite[Lemmas 3.17 and 3.21]{LinBV}.
	Let $D_P$ be its degree for positive integer weights $w_j$.
	The reduced support has an isolated singularity. Use
	\begin{flalign*}
		W_P=\sum_{j=1}^m w_j,\qquad
		L_P=W_P+D_Ps,\qquad \beta_P=W_P/D_P.
	\end{flalign*}
	We take primitive weights. The ratio $W_P/D_P$ is unchanged under common scaling.
	We divide out any common factor before computing the stabilizer
	actions in a weighted chart.

	We compute with $h_P$ itself because analytic coordinate changes
	and multiplication of the equation by a unit preserve the orders
	of the equation and of the volume in the resolution formula. Fix a weighted point and omit the
	subscript $P$ on $h,D,W$.
	For each nonempty support $J\subseteq\{1,\ldots,m\}$ put
	$e_J=\gcd(w_j:j\in J)$. Choose integers $b_j$ with
	$\sum_{j\in J}b_jw_j=e_J$ and write
	$\ell_J(Y)=\prod_{j\in J}Y_j^{b_j}$. The torus of exact support
	$J$ has an orbit section $\ell_J=1$ for the primitive weights
	$w_j/e_J$. Let $Q_J$ be the part of the section where $h\ne0$
	and $Q_J^0$ the complementary part.

	\begin{lemma}\label{ge:chart}
		With $U_P$ defined by the first equality, one has
		\begin{equation}\label{ge:orbEuler}
			U_P=\sum_J e_J\chi_c(Q_J),\qquad
			\sum_J e_J\chi_c(Q_J^0)=W_P-U_P.
		\end{equation}
		A chart of the weighted blowup near the section is given by
		\begin{equation}\label{ge:slice}
			y_j=\rho^{w_j}Y_j,\qquad \ell_J(Y)=1,\qquad Y_j\ne0\ (j\in J)
		\end{equation}
		modulo the action of $\mu_{e_J}$ given by
		$(\rho,Y_j)\mapsto(\xi^{-1}\rho,\xi^{w_j}Y_j)$.
		Its radial numerical data are $(D,W)$.
	\end{lemma}
	\begin{proof}
		The two parts partition $\mathbb{G}_{m}^{|J|-1}$, hence
		\begin{flalign*}
			\sum_J e_J\big(\chi_c(Q_J)+\chi_c(Q_J^0)\big)
			=\sum_{|J|=1} e_J=\sum_i w_i.
		\end{flalign*}
		The weighted blowup is obtained from $(\rho,Y)$ with
		$Y\ne0$ by the same scaling for $\xi\in\mathbb{C}^*$, and the section
		leaves precisely the displayed finite group. The pulled-back equation
		has the factor $\rho^D h(Y)$ and the volume has the factor
		$\rho^W\mathrm{d}\log\rho$. To verify the latter equality, pull back
		$\bigwedge_j\mathrm{d}y_j$ and obtain
		\begin{flalign*}
			\rho^W\mathrm{d}\log\rho\wedge
			\iota_{\sum_jw_jY_j\partial_{Y_j}}
			(\mathrm{d}Y_1\wedge\cdots\wedge\mathrm{d}Y_m).
		\end{flalign*}
		The contraction is a volume on the section since the vector field
		sends $\ell_J$ to $e_J\ell_J$. The analytic coordinate change and
		the unit of the original germ contribute only units.

		On $Q_J$ the normal coordinate is $\rho$ and $e_J\mid D$ by
		the presence of a nonzero monomial on the support. Use the angular
		unit $a=h(Y)$ in \eqref{ge:connection}. On $Q_J^0$ the reduced
		strict transform is smooth in the slice because its reduced
		equation has nonzero differential off the origin and the weighted
		Euler field is tangent to its zero set and transverse to the slice. Denote by $Q_{J,i}^0$ the locus where
		it lies over the component $C_i$. Choose a transverse parameter $z$
		for this strict transform. It can be chosen of character
		$\xi\mapsto\xi^c$ for $\mu_{e_J}$, by averaging a local equation
		with the character of its differential. In this case
		\begin{flalign*}
			h(Y)=\text{unit}\cdot z^{m_i},\qquad
			c m_i\equiv D\pmod{e_J}.
		\end{flalign*}
		The congruence follows by taking the leading term at the fixed point.
		For reduced $F$ one can take $z=h(Y)$ on the slice. For a plane
		curve each $Q_{J,i}^0$ is finite, so the value of the unit on each
		point suffices. Refine by the character if necessary. In the normal
		torus the group acts by
		\begin{equation}\label{ge:action}
			(\rho,z)\longmapsto(\xi^{-1}\rho,\xi^c z).
		\end{equation}
		Thus $\rho^D z^{m_i}$ is invariant. The characters $\rho^{e_J}$
		and $\rho^c z$ are an integral basis downstairs, since
		$\{(a,b):-a+cb\equiv0\bmod e_J\}
		=\mathbb{Z}(e_J,0)+\mathbb{Z}(c,1)$. Off the strict
		transform $\rho^{e_J}$ alone is a basis. In both cases the
		stabilizer acts faithfully on the selected normal coordinates.
	\end{proof}

	For the sets $Q_{J,i}^0$ and the normal actions we use the
	notation of the proof of Lemma~\ref{ge:chart}.

	\begin{proposition}\label{ge:angular}
		At a weighted point we have $Z^{\mathrm{top}}_{g_P,0}(s)=\mathfrak{A}_P$, where
		\begin{equation}\label{ge:angularsum}
			\mathfrak{A}_P=
			\sum_J\mathfrak{I}(Q_J;L_P;\mu_{e_J})
			+\sum_{J,i}\mathfrak{I}(Q_{J,i}^0;L_P,L_i;\mu_{e_J}).
		\end{equation}
		For reduced $F$ it has value
		\begin{equation}\label{ge:angularvalue}
			\frac{1}{L_P}\left(U_P+\frac{W_P-U_P}{1+s}\right).
		\end{equation}
		For a plane germ other than a node write $B$ for a local branch, $i(B)$ for its
		global component and $e_B=e_J$ for the stabilizer on its orbit.
		Then the value is
		\begin{equation}\label{ge:plane}
			\frac{U_P}{L_P}
			+\sum_B\frac{e_B}{L_P L_{i(B)}} .
		\end{equation}
		At a node of the reduced plane support with branches $B,B'$ we
		use instead
		\begin{equation}\label{ge:node}
			\mathfrak{A}_P=\mathfrak{I}(\mathrm{pt};L_{i(B)},L_{i(B')})
			=\frac{1}{L_{i(B)}L_{i(B')}} .
		\end{equation}
		The two branches may belong to the same global component.
	\end{proposition}
	\begin{proof}
		The values of the intersections follow from \eqref{ge:intersection}
		and \eqref{ge:orbEuler}. In two variables a weighted homogeneous
		polynomial on the full torus is a monomial times a polynomial in
		the primitive ratio $Y_1^{w_2}/Y_2^{w_1}$ for coprime weights.
		Indeed the integral relations of the two weights form the
		lattice $\mathbb{Z}(w_2,-w_1)$. For a nonzero root $\lambda$,
		\begin{flalign*}
			Y_1^{w_2}=\lambda Y_2^{w_1},\qquad
			(Y_1,Y_2)=(\lambda^{1/w_2}t^{w_1},t^{w_2})\quad(t\in\mathbb{C}^*)
		\end{flalign*}
		is a single orbit and gives a single branch, since
		$\gcd(w_1,w_2)=1$. The coordinate
		axes, when present, give the remaining branches. This proves
		\eqref{ge:plane}. At a node analytic coordinates make the equation
		a unit times the two coordinate powers, giving \eqref{ge:node}
		also by the normal crossings formula.

		For clarity we explain the local index in the topological
		calculation. This is the abelian quotient formula of
		\cite[Corollary~3.5]{GeQ}.
		At a point of the section in \eqref{ge:slice}, linearize the
		finite action in all $m$ coordinates, retaining $\rho$ and the
		transverse parameter $z$ when present. This is possible by lifting
		a character basis of the cotangent space by averaging, then using
		the inverse function theorem. Write $e=e_J$ and $a_1,\ldots,a_m$
		for the integer weights of the finite action, with $a_1=-1$.
		There are no pseudoreflections in the full chart. Indeed every
		nonidentity element acts nontrivially on $\rho$ and on at least
		one of the coordinates outside $J$, since the weights are primitive.
		The quotient chart has positive orthant cone in the lattice
		\begin{flalign*}
			N'=\mathbb{Z}^m+\mathbb{Z}\frac{(a_1,\ldots,a_m)}e.
		\end{flalign*}
		On this orthant put $L(v)=\sum_{j=1}^m M_jv_j$, with $M_1=L_P$,
		the entry $L_i$ for $z$ if present, and all other entries one.
		On a regular toric subdivision the numerical linear form at a ray
		with primitive vector $v$ is $L(v)$. Indeed the monomial orders pair
		with $v$, and the logarithmic volume has coefficient $\rho^W$
		times the product of the other coordinates. Its exponent on the
		ray gives the discrepancy parameter. Coordinates with no vanishing
		of the function and unit volume contribute the number one.

		The fiber over the chosen point is stratified by torus orbits.
		Only the fixed points have nonzero Euler characteristic. Each full
		cone with basis $v_1,\ldots,v_m$ contributes $\prod_j L(v_j)^{-1}$.
		For positive real $s$ their sum is
		\begin{flalign*}
			\sum_{\text{full cones}}\prod_{j=1}^m L(v_j)^{-1}
			=\int_{\mathbb{R}_{\ge0}^m} e^{-L(v)}\,d\mu_{N'}(v)
			=\frac{e}{\prod_{j=1}^m M_j}.
		\end{flalign*}
		Here $\mu_{N'}$ gives a lattice cell volume one. In fact for a full regular cone the substitution
		$v=\sum t_j v_j$ has determinant one in lattice measure, and
		\begin{flalign*}
			\int_{\sum\mathbb{R}_{\ge0}v_j}e^{-L(v)}d\mu_{N'}(v)
			=\prod_{j=1}^m\int_0^\infty e^{-t_jL(v_j)}\,\mathrm{d}t_j
			=\prod_{j=1}^m L(v_j)^{-1}.
		\end{flalign*}
		The second equality for the orthant uses
		$d\mu_{N'}=[N':\mathbb{Z}^m]\,dv=e\,dv$ in standard coordinates. The identity holds rationally in $s$.
		Integrating over the sections therefore gives exactly
		\eqref{ge:angularsum}. The same index is measured by the two
		integral volume forms and finite trace in Lemma~\ref{ge:normal}.
	\end{proof}

	\subsection{The first radial presentation}
	Let $Z_Q(s)$ denote the local topological function of the
	dehomogenization at $Q\in\mathbb{P}^{n-1}$, set equal to one on $U$.
	Write $\mathfrak{A}_P^{+}$ for the sum defining $\mathfrak{A}_P$
	with $A$ inserted as an additional first normal entry in every
	intersection. The group acts trivially on the new coordinate.

	\begin{proposition}\label{ge:cone}
		Identity \eqref{ge:radial} holds for every homogeneous $F$ of
		positive degree. Under the hypotheses of this subsection the
		intersection formula is
		\begin{align}
			Z^{\mathrm{top}}_{F,0}(s)
			&=\frac{1}{A}\int_{\mathbb{P}^{n-1}}Z_Q(s)\,d\chi_c(Q)
			\label{ge:radial}\\
			&=\mathfrak{I}(U;A)+\sum_i\mathfrak{I}(C_i^\circ;A,L_i)
			+\sum_{P\in\Sigma}\mathfrak{A}_P^{+}.
			\label{ge:first}
		\end{align}
		In the reduced case this gives
		\begin{equation}\label{ge:top}
			(1+s)Z^{\mathrm{top}}_{F,0}(s)=
			\frac{n+s\chi_c(U)+s\sum_{P\in\Sigma}(U_P-D_P)/L_P}{A}.
		\end{equation}
		For a reduced node in \eqref{ge:top} take $w_1=w_2=1$, $D_P=2$
		and $U_P=0$.
	\end{proposition}
	\begin{proof}
		Use the homogeneous resolution of Section~\ref{sec:bv}.
		The Euler specialization of \eqref{bv:ordinary} is
		\begin{flalign*}
			(n+ds)Z^{\mathrm{top}}_{F,0}=
			\sum_I\chi_c(E_I^\circ)\prod_{i\in I}(\nu_i+N_i s)^{-1}
			=\int_{\mathbb{P}^{n-1}} Z_Q(s)\,d\chi_c(Q).
		\end{flalign*}
		Here the final equality is pushforward of the constructible
		function on the resolved directions. This is the topological
		form of \cite[Lemma 2.12]{LinBV}. For $n=3$ see also
		\cite[Remark 5.16, (5.10)]{LinBV}. In one variable both sides
		of \eqref{ge:radial} equal $(1+ds)^{-1}$.

		For the intersection refinement \eqref{ge:first}, write
		$x=t(1,y)$ and $F=t^d g(y)$ in the radial frames. Then
		$\Omega=\pm t^n\mathrm{d}\log t\wedge dy$. On a disjoint chart partition
		on $U$ take $a=g$ in each chart of \eqref{ge:connection}.
		Along $C_i^\circ$ use the unit of $g$ after extraction of the
		$m_i$-th power of a transverse parameter. The normal expressions
		are respectively $a t^d$ and $a t^d z^{m_i}$. At singular points
		the preceding weighted or node charts apply with the extra
		variable $t$. Equation~\eqref{ge:intersection} proves
		\eqref{ge:first}. In the reduced case
		$(1+s)\mathfrak{A}_P=1+s(U_P-D_P)/L_P$
		by \eqref{ge:angularvalue}, also at a node with the stated weights.
		Consequently
		\begin{flalign*}
			A(1+s)Z^{\mathrm{top}}_{F,0}
			=(1+s)\chi_c(U)+\chi_c(H\setminus\Sigma)
			+\sum_{P\in\Sigma}(1+s)\mathfrak{A}_P .
		\end{flalign*}
		Since $\chi_c(U)+\chi_c(H\setminus\Sigma)+|\Sigma|=n$,
		this is \eqref{ge:top}.
	\end{proof}

	\subsection{A presentation on the fixed directions}
	Suppose there is an integral diagonal action preserving $F$,
	\begin{equation}\label{ge:symmetry}
		F(t^{c_1}x_1,\ldots,t^{c_n}x_n)=F(x),\qquad
		a_0=\sum_i c_i\ne0 .
	\end{equation}
	Denote the projectivized eigenspace of weight $\lambda$ by
	$P_\lambda$. We first prove a geometric identity independent of the
	singularities of the projective hypersurface.

	\begin{lemma}\label{ge:orbits}
		A smooth projective variety $Y$ with a $\mathbb{C}^*$-action admits an
		equivariant projective embedding on each connected component.
		For an invariant constructible subset $B\subset Y$ and an invariant
		constructible function $\varphi$ on $B$ one has
		\begin{flalign*}
			\int_B\varphi\,d\chi_c=\int_{B^{\mathbb{C}^*}}\varphi\,d\chi_c.
		\end{flalign*}
		Here the integral of a function with finite image is
		$\sum_a a\chi_c(\varphi^{-1}(a))$.
	\end{lemma}
	\begin{proof}
		Work on a connected component. For a very ample bundle $L$, the
		map $t\mapsto t^*L\otimes L^{-1}$ to $\operatorname{Pic}^0(Y)$
		extends to $\mathbb{P}^1$ by properness. It is constant since invariant
		differentials span the cotangent spaces of the abelian variety
		and $H^0(\mathbb{P}^1,\Omega^1)=0$. Hence $t^*L\simeq L$ for every $t$.
		The complete linear system embeds $Y$ into $\mathbb{P}^a$ and induces a
		homomorphism $\mathbb{C}^*\to\operatorname{PGL}_{a+1}$, independent of the
		scalar ambiguity in each isomorphism. It is algebraic since the
		image of a projective frame in $Y$ determines the transformation
		algebraically. Such a frame exists because $Y$ is irreducible and
		spans $\mathbb{P}^a$. The image torus lies in a maximal torus. Diagonalizing
		and taking the last diagonal entry equal to one gives integral
		projective weights $c_0,\ldots,c_a$.

		Restrict to one level set of $\varphi$ and one coordinate support
		$J$, using the chart $X_{i_0}=1$ for $i_0\in J$. The weights on
		the other coordinates are $r_i=c_i-c_{i_0}$. If they all vanish
		the stratum is fixed. Otherwise choose $b_i\in\mathbb{Z}$ with
		$\sum b_i r_i=g=\gcd_i|r_i|>0$. The change of coordinates
		\begin{flalign*}
			u=\prod_i X_i^{b_i},\qquad Y_i=X_i u^{-r_i/g},\qquad
			\prod_iY_i^{b_i}=1,\qquad t\cdot(u,Y)=(t^g u,Y)
		\end{flalign*}
		identifies the level set on this support with $\mathbb{G}_{m}$ times its
		section at $u=1$. Its Euler characteristic is therefore zero.
		Summing over the finitely many levels and supports proves the formula.
	\end{proof}

	\begin{lemma}\label{ge:tangent}
		Let $Y$ be smooth projective with a $\mathbb{C}^*$-action. At a fixed point
		$y$ let $\sigma(T_yY)$ be the sum of the tangent weights with their
		multiplicities. Then
		\begin{flalign*}
			\int_{Y^{\mathbb{C}^*}}\sigma(T_yY)\,d\chi_c(y)=0 .
		\end{flalign*}
	\end{lemma}
	\begin{proof}
		Let $Z$ run through the connected fixed components and let $N_{Z,b}$
		be the summand of normal weight $b\ne0$.
		The alternating character
		\begin{flalign*}
			\sum_{p,q}(-1)^q v^p
			\operatorname{Tr}(t\mid H^q(Y,\Omega_Y^p))
		\end{flalign*}
		is independent of $t$ because connectedness gives a trivial action
		on ordinary cohomology and the Hodge decomposition is functorial.
		By the holomorphic Lefschetz formula \cite[Theorem~2.1]{TrCMS},
		with $x_j$ and $y_{b,j}$ denoting the Chern roots of $TZ$ and
		$N_{Z,b}$, respectively, this character is
		\begin{flalign*}
			\sum_Z\int_Z
			\prod_j\frac{x_j(1+v e^{-x_j})}{1-e^{-x_j}}
			\prod_{b\ne0,j}
			\frac{1+v t^{-b}e^{-y_{b,j}}}{1-t^{-b}e^{-y_{b,j}}}.
		\end{flalign*}
		One can evaluate the formula first at roots of unity of sufficiently
		large prime order. The fixed locus then agrees with the torus fixed
		locus, since in the embedding of Lemma~\ref{ge:orbits} any prime
		greater than $\max_{i,j}|c_i-c_j|$ distinguishes all unequal
		weights, and the
		identity follows for rational functions in $t$, as the resulting
		infinite set of evaluation points is Zariski dense.

		Differentiate at $v=-1$. Before differentiation the tangent product
		at this value is the top Chern class of $Z$ and each normal factor
		is one. Differentiating a tangent factor gives a term independent
		of $t$. In the terms obtained from normal factors only their
		degree-zero parts can multiply the top Chern class. For each
		normal root $y$ this part is
		\begin{flalign*}
			\left.\partial_v\frac{1+v t^{-b}e^{-y}}{1-t^{-b}e^{-y}}
			\right|_{v=-1,\ y=0}=\frac1{t^b-1}.
		\end{flalign*}
		Using $\int_Z c_{\dim Z}(TZ)=\chi_c(Z)$, we conclude that
		\begin{flalign*}
			\sum_Z\chi_c(Z)\sum_{b\ne0}
			\frac{\operatorname{rank}N_{Z,b}}{t^b-1}
		\end{flalign*}
		is constant. At $t=e^u$ the coefficient of $u$ in
		$(e^{bu}-1)^{-1}=(bu)^{-1}-1/2+bu/12+O(u^3)$ is $b/12$.
		Thus
		\begin{flalign*}
			0=12[u]\sum_Z\chi_c(Z)\sum_{b\ne0}
			\frac{\operatorname{rank}N_{Z,b}}{e^{bu}-1}
			=\sum_Z\chi_c(Z)\sum_{b\ne0}b\operatorname{rank}N_{Z,b}.
		\end{flalign*}
		The last expression is the required Euler integral.
	\end{proof}

	\begin{theorem}\label{ge:fixed}
		For any homogeneous polynomial of positive degree admitting
		\eqref{ge:symmetry} one has
		\begin{equation}\label{ge:fixedidentity}
			Z^{\mathrm{top}}_{F,0}(s)=\frac1{a_0}\sum_\lambda\lambda
			\int_{P_\lambda}Z_Q(s)\,d\chi_c(Q).
		\end{equation}
		Under the hypotheses of Proposition~\ref{ge:cone}, the angular
		intersection formula becomes
		\begin{equation}\label{ge:fixedsum}
			Z^{\mathrm{top}}_{F,0}(s)=\frac1{a_0}\sum_{\lambda\ne0}\lambda
			\left(
			\sum_i\mathfrak{I}(P_\lambda\cap C_i^\circ;L_i)
			+\sum_{P\in P_\lambda\cap\Sigma}\mathfrak{A}_P
			\right).
		\end{equation}
		No radial normal coordinate occurs in this presentation.
	\end{theorem}
	\begin{proof}
		Take a projective equivariant embedded resolution
		$\pi:Y\to\mathbb{P}^{n-1}$ by functorial resolution in characteristic
		zero \cite{BM}. The connected torus preserves each irreducible component
		$E_i$ of its boundary. Put
		\begin{flalign*}
			M_i=\nu_i+N_i s,\qquad
			I(y)=\{i:y\in E_i\},\qquad
			B(y)=\prod_{i\in I(y)}M_i^{-1},\qquad E_J=\bigcap_{j\in J} E_j
		\end{flalign*}
		with $E_\varnothing=Y$. The resolution formula, also off $H$,
		reads $Z_Q(s)=\int_{\pi^{-1}(Q)}B\,d\chi_c$.
		For $Q\in P_\lambda$ the fiber is invariant. Lemma~\ref{ge:orbits}
		and additivity over the strata give
		\begin{flalign*}
			\int_{P_\lambda} Z_Q\,d\chi_c(Q)
			=\int_{Y^{\mathbb{C}^*}\cap\pi^{-1}(P_\lambda)} B(y)\,d\chi_c(y).
		\end{flalign*}

		Fix $y\in Y^{\mathbb{C}^*}$ over $P_\lambda$ and let $b_i$ be the
		weight on the normal line of $E_i$ at $y$ for $i\in I=I(y)$.
		Dividing the homogeneous coordinates by a coordinate of weight
		$\lambda$ gives angular equation of weight $-d\lambda$ and
		coordinate volume of weight $a_0-n\lambda$.
		Taking the leading normal terms of their pullbacks gives
		\begin{flalign*}
			-d\lambda=\sum_{i\in I}N_i b_i,\qquad
			a_0-n\lambda=\sigma(T_yY)+\sum_{i\in I}(\nu_i-1)b_i .
		\end{flalign*}
		In fact local equations of the preserved smooth components have
		linear normal weights $b_i$ at $y$. The residual units take
		nonzero values at the fixed point and have weight zero there.
		Let $u_i=M_i^{-1}-1$ and $u_J=\prod_{j\in J}u_j$.
		Adding $s$ times the first equation to the second and multiplying
		by $B(y)$ yields
		\begin{align*}
			(a_0-A\lambda)B(y)
			&=\sigma(T_yY)\prod_{i\in I}(1+u_i)
			-\sum_{i\in I}b_i u_i\prod_{j\in I\setminus\{i\}}(1+u_j)\\
			&=\sum_{J\subseteq I}u_J
			\left(\sigma(T_yY)-\sum_{j\in J}b_j\right)
			=\sum_{J\subseteq I}u_J\sigma(T_yE_J).
		\end{align*}
		The final equality uses transversality of the boundary. Each $E_J$
		is smooth projective, so integration over $Y^{\mathbb{C}^*}$ kills the
		last sum by Lemma~\ref{ge:tangent}. The integral of $B$ on the
		fixed part above $P_\lambda$ is the integral of $Z_Q$ over
		$P_\lambda$ by the orbit argument. Integrating the left side
		and using \eqref{ge:radial} gives
		\begin{flalign*}
			0=a_0 AZ^{\mathrm{top}}_{F,0}
			- A\sum_\lambda\lambda\int_{P_\lambda}Z_Q\,d\chi_c(Q),
		\end{flalign*}
		which proves \eqref{ge:fixedidentity}.

		If $\lambda\ne0$, a vector $x$ in the weight space satisfies
		$F(x)=t^{d\lambda}F(x)$ for every $t$, so $P_\lambda\subset H$.
		The angular sum \eqref{ge:fixedsum} now follows from
		Proposition~\ref{ge:angular} and the smooth transverse coordinate
		on $C_i^\circ$. Each scalar $\lambda/a_0$ may be included in the
		first class of the corresponding intersection.
	\end{proof}

	For the relation between the trace and the numerical data of
	a resolution, compare \cite[Lemma 5.3 and Remark 5.17]{LinBV}.
	The following identity uses the weights on the tangent space at a
	fixed direction and applies in arbitrary dimension in the reduced case.

	\begin{lemma}\label{ge:trace}
		Every point of the finite set $\Sigma$ is fixed by the action.
		If $P\in P_\lambda\cap\Sigma$ is a weighted point other than a
		node of the reduced plane support, then
		\begin{flalign*}
			a_0=\lambda(n-d\beta_P).
		\end{flalign*}
		In particular $\lambda\ne0$ and $\beta_P\ne n/d$.
		For reduced $F$ the relation also holds at a node.
	\end{lemma}
	\begin{proof}
		A connected torus acts trivially on a finite set. In the affine
		chart used above the infinitesimal field $V$ vanishes at $P$,
		has linear trace $a_0-n\lambda$ and satisfies
		$Vg_P=-d\lambda g_P$. In weighted coordinates write $g_P=u h$
		with $u$ a unit. For $Y=\sum_j w_jy_j\partial_{y_j}$ put
		\begin{flalign*}
			V_0=V-\frac{-d\lambda-V(u)/u}{D}Y .
		\end{flalign*}
		Then $V_0h=0$ and
		$\operatorname{tr}(dV_0)_0=a_0-n\lambda+d\lambda W/D$.
		Here $V(u)(0)=0$ and the trace of the linear part is invariant under
		the analytic coordinate change. If $h$ is reduced with an isolated
		critical point, its partial derivatives form a regular sequence.
		The coefficients of $V_0$ are a skew-symmetric matrix times the
		gradient of $h$, by Koszul exactness. At the origin the trace of
		the product of that matrix and the symmetric Hessian is zero.

		Now suppose $m=2$ and write $h=\prod_j h_j^{a_j}$ with distinct
		reduced weighted homogeneous factors of degrees $d_j$.
		They may be taken to be coordinates and the binomials described
		in the proof of Proposition~\ref{ge:angular}. Since $V_0h=0$,
		the factorization rule \cite[Remark 3.7]{LinBV} gives
		$V_0h_j=b_j h_j$ with $b_j$ holomorphic and $\sum_j a_j b_j=0$.
		Write $h_0=\prod_j h_j$, $D_0=\sum_j d_j$ and $b=\sum_j b_j$.
		Then $V_1=V_0-(b/D_0)Y$ annihilates $h_0$. Its linear part has
		trace zero by the reduced calculation, and has rank at most one
		since the Hessian of $h_0$ has rank at most one at a singularity
		other than a node. Hence the linear part is nilpotent. Its action
		on every ordinary homogeneous degree is nilpotent as well, by
		putting the linear part in strictly triangular form.
		The lowest ordinary homogeneous part of $h_j$ is an eigenvector
		with eigenvalue $b_j(0)-d_j b(0)/D_0$. All these eigenvalues
		vanish. Thus
		\begin{flalign*}
			0=\sum_j a_j b_j(0)=\frac{D}{D_0}b(0),
		\end{flalign*}
		and $V_0$ has linear trace zero also in this case. This proves
		the claimed relation. For a node with arbitrary powers
		\eqref{ge:node} requires no choice of Euler weights.
	\end{proof}

	\section{Recovering the angular coefficient from a family of intersections}
	\label{sec:lift}

	For a normal monomial with coefficient $a$ on the base one has
	\begin{flalign*}
		\mathrm{d}_{\mathrm{rel}}\log(a z^N)=\sum_iN_i\mathrm{d}\log z_i,\qquad
		\{a z^N=1\}=\{z^N=a^{-1}\}.
	\end{flalign*}
	The differential is independent of $a$ while the second locus
	can be a nontrivial cover. We keep the family of normal vectors
	and use a pole of the auxiliary connection on that locus.
	\subsection{A coefficient identity on a punctured line}
	Let $\Psi\in\mathbb{C}[t]$ with $\Psi(0)=0$. Choose a logarithmic connection
	$\nabla_0=\mathrm{d}+\omega$ on the trivial line on $\mathbb{P}^1$ whose
	poles include $0$ and $\infty$, are disjoint from $\Psi^{-1}(1)$
	in the affine line, and have generically nonintegral residues. We use either
	\begin{flalign*}
		\omega=s\,\mathrm{d}\log t,\qquad\text{or}\qquad
		\omega=s\,\mathrm{d}\log\Psi+\nu\,\mathrm{d}\log t\quad(\Psi\ne0)
	\end{flalign*}
	with fixed $\nu$ in the second choice. Remove the poles of $\omega$,
	the zeros of $1-\Psi$ and infinity, and denote the resulting open
	curve by $X_\Psi$. Set
	\begin{align*}
		\eta&=\mathrm{d}\log(1-\Psi),& \nabla_\tau&=\nabla_0+\tau\eta,\\
		p&=\nabla_0(1),& q_l&=-\nabla_0^\vee(t^{-l}/l),\qquad l\ge1.
	\end{align*}
	Here $\mathrm{d}(t^{-l}/l)=-t^{-l}\mathrm{d}\log t$.
	Use $p$ and $q_l$ as representatives for $\nabla_\tau$ and its
	dual, respectively. They are closed since $X_\Psi$ is a curve.

	\begin{lemma}\label{lift:moment}
		For the pairing \eqref{ge:pair} the intersection number is regular
		at $\tau=0$, with zero constant term. Its first coefficient is
		\begin{equation}\label{lift:series}
			\mathcal{H}_l(\Psi):=[\tau]\langle p,q_l\rangle_{X_\Psi}
			=[t^l]\big(-\log(1-\Psi(t))\big).
		\end{equation}
		In particular this coefficient is independent of $\omega$ and
		depends only on $\Psi\bmod t^{l+1}$. If $\Psi$ has order $j<\infty$,
		then $\mathcal{H}_l=0$ for $l<j$ and
		$\langle p,q_j\rangle_{X_\Psi}=\tau\,\operatorname{ac}\Psi$, where $\operatorname{ac}\Psi$
		denotes its leading coefficient.
	\end{lemma}
	\begin{proof}
		At each removed point $x$, let $B_x$ be the holomorphic local
		solution of $\nabla_\tau B_x=p$. At generic parameters this solution
		exists uniquely. Indeed, in a local coordinate $z$ one can remove the
		holomorphic part of the connection by a holomorphic gauge, and the
		coefficient of degree $k\ge0$ is determined as follows. For
		$\omega+\tau\eta=\lambda\,\mathrm{d}\log z+\mathrm{d}A$ and
		$p=f(z)\mathrm{d}\log z$, write $e^A B_x=\sum_{k\ge0} b_k z^k$. Then
		\begin{flalign*}
			(z\partial_z+\lambda)(e^A B_x)=e^A f,\qquad
			b_k=\frac{[z^k](e^A f)}{k+\lambda},\qquad
			\lambda=\operatorname{Res}_x(\omega+\tau\eta).
		\end{flalign*}
		The denominator is nonzero for generic parameters and grows
		linearly with $k$, so the power series converges locally. At a finite zero of $1-\Psi$ the
		residue of $p$ is zero, whence $B_x(x)=0$. At $0$ one has
		$B_0(0)=1$, since $\eta$ is regular there. The Taylor coefficients
		of $B_0$ are regular at $\tau=0$, where $B_0\equiv1$ by uniqueness.

		The compact-support correction by these primitives, with the
		orientation in Lemma~\ref{ge:normal}, gives
		$\langle p,q_l\rangle=\sum_x\operatorname{Res}_x B_xq_l$. For $a_l=t^{-l}/l$
		one has
		\begin{flalign*}
			B_xq_l=a_l\nabla_0B_x-\mathrm{d}(a_l B_x)
			=a_l\omega-\tau a_l B_x\eta-\mathrm{d}(a_l B_x).
		\end{flalign*}
		The global form $a_l\omega$ has total residue zero, and the last
		term has zero residue at each point. In the middle term $a_l$
		vanishes at infinity, $B_x$ vanishes at the finite poles of
		$\eta$, and $\eta$ is regular at the other finite points. Thus
		\begin{equation}\label{lift:exact}
			\langle p,q_l\rangle=-\frac{\tau}{l}\operatorname{Res}_0 t^{-l}B_0\,\eta .
		\end{equation}
		In particular,
		\begin{flalign*}
			[\tau]\langle p,q_l\rangle
			=-\frac1l[t^{l-1}]\frac{(1-\Psi)'}{1-\Psi}
			=-[t^l]\log(1-\Psi),
		\end{flalign*}
		using $B_0|_{\tau=0}=1$. When
		$\Psi=b t^j+O(t^{j+1})$, the initial term of $\eta$ is
		$-j b t^{j-1}\mathrm{d}t$, so $B_0(0)=1$ gives zero for $l<j$
		and the exact assertion at $l=j$. For $\Psi=0$ take the first connection and $\eta=0$.
	\end{proof}

	\subsection{Jets and the positive normal lattice}
	Let $f$ be any nonzero polynomial on $\mathbb{C}^b$. Let $B\subset V(f)$
	be a point or the whole zero locus, or more generally a constructible
	subset. On the space of $j$-jets based in $B$ let $x(t)$ denote
	the polynomial representative of degree at most $j$ and put
	\begin{flalign*}
		h_l(x)=\mathcal{H}_l(f(x(t)))\quad (1\le l\le j),\qquad
		B_j=\{h_1=\cdots=h_{j-1}=0\}.
	\end{flalign*}
	Use a log resolution $\pi:Y\to\mathbb{C}^b$ that is an isomorphism off
	$V(f)$, with components $E_i$ of the reduced inverse image of
	$V(f)$. Put
	\begin{flalign*}
		N_i=\operatorname{ord}_{E_i}(f\circ\pi),\qquad
		\nu_i=1+\operatorname{ord}_{E_i}(\pi^*\Omega),\qquad
		S_I=S_I(B)=\left(\bigcap_{i\in I} E_i\setminus
		\bigcup_{k\notin I}E_k\right)\cap\pi^{-1}(B)
	\end{flalign*}
	for nonempty $I$, where $\Omega$ is the coordinate volume form.
	Over $S_I$ let $\mathcal{T}_I$ be the fiber product of the punctured
	normal lines $\mathcal{N}_{E_i/Y}^\times|_{S_I}$, $i\in I$.
	For $v\in\mathcal{T}_I$ over $x$ choose local equations $z_i$ with
	$f\circ\pi=a\prod z_i^{N_i}$, and form the orbit polynomial
	\begin{equation}\label{lift:orbit}
		\Psi_{v,k}(t)=a(x)\prod_{i\in I}
		\big(t^{k_i}\mathrm{d}z_i(v_i)\big)^{N_i},\qquad
		k\in\mathbb{Z}_{>0}^I.
	\end{equation}
	Write $N(k)=\sum k_iN_i$, $\nu(k)=\sum k_i\nu_i$.
	The connection $\omega=s\,\mathrm{d}\log\Psi_{v,k}+\nu(k)\,\mathrm{d}\log t$ is the
	restriction of the normal part of \eqref{ge:connection} at
	$\tau=0$ to this orbit. Define
	$H_I(v)=\mathcal{H}_{N(k)}(\Psi_{v,k})$.

	\begin{theorem}[Intersection families and motivic coefficients]
		\label{lift:main}
		The functions $h_l$ are polynomial and $H_I$ is regular,
		independent of $k$ and of the frames. With $q=\mathbb{L}^{-1}$ and the
		jet normalization of Section~\ref{sec:intro}, the two zeta functions are
		\begin{align}
			Z^{\mathrm{mot}}_{f,B}(T)
			&=\sum_{j\ge1}[B_j\cap\{h_j\ne0\}]q^{bj}T^j
			=\sum_{I,k}[\mathcal{T}_I] q^{\nu(k)}T^{N(k)},\label{lift:na}\\
			Z^{\widehat{\mu}}_{f,B}(T)
			&=\sum_{j\ge1}[B_j\cap\{h_j=1\},\mu_j]q^{bj}T^j\notag\\
			&=\sum_{I,k}[H_I^{-1}(1),\mu_{N(k)}]q^{\nu(k)}T^{N(k)} .
			\label{lift:mu}
		\end{align}
		The first action is parameter rotation and the second is
		$v_i\mapsto\xi^{k_i}v_i$. The sums run over all nonempty $I$
		and all $k\in\mathbb{Z}_{>0}^I$. The Euler specialization of
		\eqref{lift:na} is the sum of scalar intersections
		\begin{equation}\label{lift:Euler}
			Z^{\mathrm{top}}_{f,B}(s)=\sum_I
			\mathfrak{I}\big(S_I;(\nu_i+sN_i)_{i\in I}\big).
		\end{equation}
	\end{theorem}
	\begin{proof}
		By \eqref{lift:series} the $h_l$ are the coefficients of the
		truncated series
		\begin{flalign*}
			-\log(1-f(x(t)))\equiv
			\sum_{a=1}^j f(x(t))^a/a \pmod {t^{j+1}}.
		\end{flalign*}
		This also gives $h_l(x(\xi t))=\xi^l h_l(x(t))$. Indeed, writing $c_i=[t^i]f(x(t))$, one obtains the triangular
		polynomial formula
		\begin{flalign*}
			h_l=c_l+\sum_{a=2}^l\frac1a
			\sum_{\substack{i_1+\cdots+i_a=l\\i_j>0}}c_{i_1}\cdots c_{i_a},
			\qquad (h_1,\ldots,h_l)=(c_1,\ldots,c_l)
		\end{flalign*}
		as ideals in the coefficient ring. Induction identifies
		$B_j$ with the vanishing locus of the first $j-1$ coefficients
		of $f(x(t))$, and there $h_j=[t^j]f(x(t))$. This proves the
		two jet identities, including the action. In fact on $B_j$ the
		entire pairing with $q_j$ equals $\tau h_j$ by \eqref{lift:exact},
		also when $h_j=0$. Testing successive vanishing conditions only
		requires these linear pairings. The construction gives regular
		functions across collisions of the
		punctures, even though the cohomology groups themselves can jump.

		Lemma~\ref{lift:moment} gives
		\begin{flalign*}
			H_I(v)=a(x)\prod_{i\in I}\mathrm{d}z_i(v_i)^{N_i}.
		\end{flalign*}
		For $z'_i=b_i z_i$, $a'=a\prod_i b_i^{-N_i}$ we have
		\begin{flalign*}
			a'(x)\prod_i(\mathrm{d}z'_i(v_i))^{N_i}=H_I(v),\qquad
			H_I((\lambda_i v_i)_i)=\left(\prod_i\lambda_i^{N_i}\right)H_I(v).
		\end{flalign*}
		Parameter rotation acts on the leading vector of an
		order-$k_i$ normal coordinate with weight $k_i$ and hence
		preserves $H_I=1$ for $\xi^{N(k)}=1$.

		To identify the lattice sums put $m_I=\gcd(N_i:i\in I)$ and
		$h=|I|$. In a local frame the primitive character
		$y=\prod_i\mathrm{d}z_i(v_i)^{N_i/m_I}$ extends to an integral
		basis of torus characters. Thus $H_I=1$ is, locally on $S_I$,
		the product of a torus of dimension $h-1$ and the cover
		$y^{m_I}=a^{-1}$. These covers glue to $\widetilde S_I$ by the
		transition factors $\prod b_i^{N_i/m_I}$ on $y$. The action on
		$y$ is multiplication by $\xi^{N(k)/m_I}$, which is inflation
		of the usual $\mu_{m_I}$-action. The remaining character coordinates
		carry scalar actions. Stratifying to trivialize the lines and
		using the equivariant affine lift and scissor relations gives
		\begin{align*}
			[H_I^{-1}(1),\mu_{N(k)}]
			&=(\mathbb{L}-1)^{h-1}[\widetilde S_I,\mu_{m_I}],\\
			[\mathcal{T}_I]&=(\mathbb{L}-1)^h[S_I].
		\end{align*}
		Both classes are independent of $k$. Since
		\begin{flalign*}
			\sum_{k\in\mathbb{Z}_{>0}^I}q^{\nu(k)}T^{N(k)}
			=\prod_{i\in I}\frac{q^{\nu_i}T^{N_i}}{1-q^{\nu_i}T^{N_i}},
		\end{flalign*}
		the two lattice sums are exactly the Denef--Loeser resolution
		formulas restricted to the base $B$
		\cite[Theorem~3.3.1 and Corollary~3.3.2 in the arXiv version]{PlaneDL}.
		In these formulas prescribing a leading normal vector at order
		$k_i$ costs $q^{k_i}$, while the Jacobian contributes
		$q^{(\nu_i-1)k_i}$.

		For the naive series take the compactly supported Hodge--Deligne
		realization at both variables $e^{\epsilon/2}$ and put
		$T=e^{-s\epsilon}$. Each normal factor is now
		\begin{flalign*}
			\frac{e^\epsilon-1}{e^{(\nu_i+sN_i)\epsilon}-1}
			\longrightarrow \frac1{\nu_i+sN_i}.
		\end{flalign*}
		The other factor specializes to $\chi_c(S_I)$. Apply
		\eqref{ge:intersection} with trivial group to get
		\eqref{lift:Euler}. For the monodromic series the passage to
		the naive series is $(\mathbb{L}-1)P_1$ before this limit, with
		$P_1$ the quotient operation of Lemma~\ref{mo:quot}.
	\end{proof}

	\subsection{One normal pairing for the scalar factor and the unit fiber}

	We can use the same two normal classes to recover the denominator
	and the angular condition. The second condition can be tested by
	exactness in the dual complex at generic parameters.

	\begin{proposition}\label{lift:marked}
		Use the torus $T=\widehat T/\Gamma$ of Lemma~\ref{ge:normal}
		with $h\ge1$ and $e=|\Gamma|$. Let $v$ vary in a family of
		torsors under $T$, with normal function $\Phi$ of character $z^N$,
		so that $\Phi(zv)=z^N\Phi(v)$ and $\Phi(v)\ne0$. On the normal
		lines of Theorem~\ref{lift:main} this is the initial form of
		$f\circ\pi$, evaluated at $v$. Choose a normal axis $j$, put
		$r=eN_j$, and let $\gamma_j(t)$ have $j$-th component $t^e$ and
		all other components one in $\widehat T$. Mark the divisor
		$\Phi(\gamma_j(z_j)v)=1$ on this axis. Put
		\begin{align*}
			P_*&=\prod_{i\ne j}(1+z_i^e),&
			P_v&=P_*\big(1-\Phi(\gamma_j(z_j)v)\big),&p_T&=\varpi,\\
			q_v&=(-1)^{h(h-1)/2}\frac{\varpi}{P_v},&
			q'_v&=(-1)^{h(h-1)/2}\frac{\varpi}{P_*}
			\frac{M_j+r}{r}z_j^{-r}.
		\end{align*}
		Use \eqref{ge:normalconnection} with $P_v$ in place of $P$, on
		$T_v^\circ=\{P_v\ne0\}\subset T$. Then
		\begin{equation}\label{lift:markedpair}
			\Pi_v(s,\tau):=\langle p_T,q_v+q'_v\rangle_{T_v^\circ}
			=\frac{e}{\prod_i M_i}\big(1+\tau\Phi(v)\big).
		\end{equation}
		The value at $\tau=0$ is the normal intersection of
		Lemma~\ref{ge:normal}, and
		\begin{equation}\label{lift:markedunit}
			\Phi(v)=1
			\quad\Longleftrightarrow\quad [q'_v-\tau q_v]=0
			\quad\Longleftrightarrow\quad \Pi_v(s,-1)=0 .
		\end{equation}
		The middle condition is in generic twisted de Rham cohomology.
		The two specializations are of rational intersection numbers.
		All three conclusions are independent of the chosen axis.
	\end{proposition}
	\begin{proof}
		The character identity gives
		$\Phi(\gamma_j(z_j)v)=\Phi(v)z_j^r$. Since $e\mid r$, the
		forms and the divisor descend. On the cover, abbreviate $z=z_j$,
		$M=M_j$, $B=\Phi(v)$ and write
		$\nabla_j=\mathrm{d}+M\mathrm{d}\log z+\tau\mathrm{d}\log(1-Bz^r)$.
		The two dual forms on this axis are
		\begin{flalign*}
			u=\frac{\mathrm{d}\log z}{1-Bz^r},\qquad
			u'=\frac{M+r}{r}z^{-r}\mathrm{d}\log z
			=-\nabla_{j,0}^\vee(z^{-r}/r).
		\end{flalign*}
		Here $\nabla_{j,0}$ means $\nabla_j$ at $\tau=0$. Thus $u'$
		is precisely the test from Lemma~\ref{lift:moment}.
		A direct calculation in the dual complex yields
		\begin{flalign*}
			\nabla_j^\vee(z^{-r}/r)=-u'+\tau B u.
		\end{flalign*}
		Taking exterior products with the closed dual forms of the other
		axes and descending gives $[q'_v]=\tau B[q_v]$. Pullback detects
		this equality since the finite trace composed with pullback is
		multiplication by $e$.

		For $\langle\mathrm{d}\log z,u\rangle$ the positive primitive has constant
		term $1/M$ at zero and vanishes at the zeros of $1-Bz^r$.
		The dual form is regular at infinity. The same computation as
		in Lemma~\ref{ge:normal} therefore gives $1/M$, and the product
		and trace give $\langle p_T,q_v\rangle=e/\prod_i M_i$. In
		particular $[q_v]\ne0$ at generic parameters. Thus
		\begin{align*}
			\Pi_v(s,\tau)&=(1+\tau B)\langle p_T,q_v\rangle
			=\frac{e(1+\tau B)}{\prod_i M_i},\\
			[q'_v-\tau q_v]&=\tau(B-1)[q_v],\qquad
			\Pi_v(s,-1)=\frac{e(1-B)}{\prod_i M_i}.
		\end{align*}
		These identities imply \eqref{lift:markedpair} and \eqref{lift:markedunit}. The
		replacement of Lemma~\ref{ge:move} on the marked axis is
		$M[\mathrm{d}\log z]=[-\tau\mathrm{d}\log(1-Bz^r)]$. The extra dual class is a
		polynomial multiple of $[q_v]$, so the same class replacement
		clears the marked intersection whenever it clears the original
		normal product.
	\end{proof}

	\begin{corollary}\label{lift:recover}
		On the punctured normal bundle $\mathcal{T}_I$ of a log resolution
		one has
		\begin{flalign*}
			W_I=\{v:[q'_v-\tau q_v]=0\}=H_I^{-1}(1),\qquad
			\int_{S_I}\Pi_v(s,0)\,d\chi_c
			=\mathfrak{I}(S_I;(M_i)_{i\in I}).
		\end{flalign*}
		In the integral the integrand is the common value in any fiber.
	\end{corollary}
	\begin{proof}
		Here $\Gamma=1$. Equations \eqref{lift:orbit} and \eqref{lift:series}
		give $\Phi_I=H_I$. For $\xi^{N(k)}=1$,
		$\Phi_I((\xi^{k_i}v_i)_i)=\xi^{N(k)}\Phi_I(v)=\Phi_I(v)$.
		The first equality of loci follows from \eqref{lift:markedunit}
		with this action. The integral equals
		$\chi_c(S_I)/\prod_i M_i$ by \eqref{lift:markedpair}.
		Apply Proposition~\ref{ge:product}.
	\end{proof}

	\subsection{The normal orbits of the cone}
	We record how the same family yields the geometric coefficients of
	the two charts in Section~\ref{sec:motive}. For the radial
	calculation we use the geometry of \cite[Lemma 2.12]{LinBV}
	and retain the covers in \eqref{bv:action}. The weighted chart
	calculation assumes $F$ reduced.

	\begin{proposition}\label{lift:cone}
		On the homogeneous resolution of Section~\ref{sec:bv},
		adjoining the radial normal line acts on each positive angular
		term of \eqref{lift:mu} by $(\mathbb{L}-1)P_d$, apart from the radial
		series $q^nT^d/(1-q^nT^d)$. On each weighted chart
		\eqref{ge:slice}, the unit fibers of the orbit moments give
		the two classes of leading vectors in \eqref{mo:angformula}.
	\end{proposition}
	\begin{proof}
		If $c$ denotes the leading radial coordinate, the moment is
		$c^d H_I(v)$ by \eqref{lift:orbit}. Adding this coordinate
		changes $m_I$ to $h'=\gcd(d,m_I)$ and adds one free torus
		coordinate. In a radial frame the new cover is
		$y'^{h'}=a^{-1}$, obtained from $y^{m_I}=a^{-1}$ by
		$y'=y^{m_I/h'}$. This is the quotient by $\mu_{m_I/h'}$
		with the residual $\mu_{h'}$-action, precisely $P_d$. The
		calculation is local on the base and hence applies on a disjoint
		partition trivializing the radial line. In the equivariant ring it reads
		\begin{flalign*}
			(\mathbb{L}-1)^{|I|}[\widetilde S_{I,\mathrm{rad}}]
			=(\mathbb{L}-1)P_d\left((\mathbb{L}-1)^{|I|-1}[\widetilde S_I]\right).
		\end{flalign*}
		The additional weight is
		$(q^nT^d)^v$ at radial order $v\ge1$. Where the angular equation
		does not vanish, the radial unit fiber is $M_F=\{F=1\}$ with
		scalar action. At a smooth point of $H$, the angular order-one
		component has trivial cyclic cover. These are the coefficients
		in \eqref{mo:mon} and, by quotient, \eqref{mo:na}.

		Fix a support $J$, put $e=e_J$, and denote the scaling coordinate
		of \eqref{ge:slice} by $r$, reserving $\rho$ for the level of
		\eqref{mo:angformula}. On $Q_J$ the integral normal coordinate
		is $u=r^e$. The normal function is $u^{D/e}h(Y)$, where
		$\ell_J(Y)=1$. Substituting $u\mapsto t^{\rho e}u$ with
		$\rho e\in\mathbb{Z}_{>0}$ gives order $\rho D$. By
		Lemma~\ref{lift:moment} the unit fiber is
		$u^{D/e}h(Y)=1$. It identifies with the support-$J$ part of
		$h(y)=1$ by
		\begin{flalign*}
			y_i=u^{w_i/e}Y_i\quad(i\in J),\qquad u=\ell_J(y).
		\end{flalign*}
		The rotation weights are $\rho w_i$ since $u$ has weight $\rho e$.

		On $Q_J^0$ use $z=h(Y)$ as transverse coordinate. By
		\eqref{ge:action} the two integral coordinates are $u=r^e$ and
		$v=r^Dz$. The function is $v$. At total order $j>\rho D$ the
		orbit scales $(u,v)$ with weights $(\rho e,j)$. Its moment has
		unit fiber $v=1$, namely $Q_J^0\times\mathbb{G}_{m}$ with scalar action
		on the second factor. Removing this action by the affine lift
		relation gives
		\begin{flalign*}
			[Q_J^0\times\mathbb{G}_{m},\mu_j]=(\mathbb{L}-1)[Q_J^0]
			=[\{y:h(y)=0,\ \operatorname{supp}(y)=J\}]
		\end{flalign*}
		by the same formula for $y_i$. The inequality $j>\rho D$ is
		exactly positivity of the transverse order $j-\rho D$ on the
		cover. The jet costs $q^{H_\rho}$ and
		$q^{H_\rho+j-\lfloor\rho D\rfloor}$ for these two fibers are
		computed in Proposition~\ref{mo:angular}. Thus both the classes
		and the actions entering that calculation come from the normal
		orbit families.
	\end{proof}

	\section{Angular coefficients and the two motivic zeta functions}\label{sec:motive}

	Let $F$ be homogeneous of degree $d\ge 2$ on $\mathbb{C}^n$, $n\ge3$.
	In this section $H=V_{\mathbb{P}}(F)$ is reduced, $U=\mathbb{P}^{n-1}\setminus H$,
	and $\Sigma=\operatorname{Sing}H$ is finite. We put
	\begin{flalign*}
		M_F=\{F=1\},\qquad q=\mathbb{L}^{-1},\qquad
		a=q^n T^d,\qquad S=\frac{(\mathbb{L}-1)qT}{1-qT}.
	\end{flalign*}
	The action on $M_F$ is scalar multiplication by $\mu_d$.
	The angular germ $g_P$ is the dehomogenization of $F$ in an affine
	chart centered at $P$. We first derive the chart transfer with
	no homogeneity assumption on $g_P$.

	\subsection{The radial contribution}
	We use the operators $P_e$ of Lemma~\ref{mo:quot}.
	For the ordinary series the following decomposition is the
	reduced case of \cite[(2.6), proof of Proposition B]{LinBV}.
	The operator $P_d$ records the residual action in its equivariant
	counterpart.

	\begin{proposition}[The radial chart]\label{mo:cone}
		In the respective power series rings we have
		\begin{align}
			Z^{\widehat{\mu}}_{F,0}
			&=\frac{a}{1-a}\left([M_F]+[H\setminus\Sigma]S
			+(\mathbb{L}-1)\sum_{P\in\Sigma}P_d Z^{\widehat{\mu}}_{g_P,0}
			\right),\label{mo:mon}\\
			Z^{\mathrm{mot}}_{F,0}
			&=\frac{(\mathbb{L}-1)a}{1-a}\left([U]+[H\setminus\Sigma]S
			+\sum_{P\in\Sigma} Z^{\mathrm{mot}}_{g_P,0}\right).
			\label{mo:na}
		\end{align}
	\end{proposition}
	\begin{proof}
		For \eqref{mo:na}, group the strata in \eqref{bv:ordinary}
		according to their images in $U$, $H\setminus\Sigma$ and $\Sigma$,
		as in \cite[(2.6)]{LinBV}. Since the smooth components have
		multiplicity one, this reads
		\begin{flalign*}
			B_F(T)=[U]+[H\setminus\Sigma]S+\sum_{P\in\Sigma}Z^{\mathrm{mot}}_{g_P,0}.
		\end{flalign*}
		For \eqref{mo:mon}, the empty angular index gives the cover $M_F$.
		The smooth part contributes $[H\setminus\Sigma]S$ since
		$\gcd(d,1)=1$. Over $P$, the radial calculation of
		Proposition~\ref{lift:cone} sends the angular contribution
		$[\widetilde S_I](\mathbb{L}-1)^{|I|-1}\prod_{i\in I}X_i$ to
		\begin{flalign*}
			(\mathbb{L}-1)P_d\left(
			[\widetilde S_I](\mathbb{L}-1)^{|I|-1}\prod_{i\in I}X_i\right).
		\end{flalign*}
		The operator is additive and commutes with multiplication by
		the scalar series in $q,T$. Summing over $I$ and then $P$
		gives \eqref{mo:mon} by \eqref{pre:mono}.
	\end{proof}

	\subsection{The weighted angular calculation}
	Suppose that $g_P$ is analytically equivalent, up to a unit, to
	$h_P$ of positive integral weights $w_i$ and degree $D_P$, with
	an isolated critical point at zero. Fix $P$ and abbreviate
	$h=h_P$, $D=D_P$, $W=W_P=\sum_i w_i$, $\beta_P=W/D$.
	The hypotheses imply $w_i<D$ for all $i$, since $w_i\ge D$
	would give a linear term or a missing variable. The positive
	dilation of a nonzero critical point would contradict isolation.

	We specify a convenient notation for the finite angular coefficients.
	Let $X$ be a constructible set of leading vectors, $B$ its initial
	polynomial and $l>0$ the indicated order. On visible coordinates
	let $r$ be the integral vector of rotation weights. When nonzero
	on $X$, $B$ has integral degree $l$ for these weights. Set
	\begin{align*}
		\mathcal{J}(X,B,l;r)
		&= [\{B=1\}\cap X,\mu_l]T^l
		+[\{B=0\}\cap X] T^{\lfloor l\rfloor}\frac{qT}{1-qT}.
	\end{align*}
	Here, when $l$ is integral, the action on the first locus is
	$x_i\mapsto\zeta^{r_i}x_i$ for $\zeta\in\mu_l$. The second
	class has trivial action. Omit
	the first term for nonintegral $l$, when $B$ vanishes identically
	on $X$.

	For $\rho>0$ rational define
	\begin{flalign*}
		I_\rho=\{i:\rho w_i\in\mathbb{Z}\},\qquad
		V_\rho=\{y:y_i=0\text{ for }i\notin I_\rho\},\qquad
		H_\rho=\sum_i\lfloor\rho w_i\rfloor.
	\end{flalign*}
	Only levels with $I_\rho\ne\varnothing$ are used.

	\begin{proposition}\label{mo:angular}
		One has
		\begin{equation}\label{mo:angformula}
			Z^{\widehat{\mu}}_{g_P,0}
			=\frac{\displaystyle\sum_{0<\rho\le1}q^{H_\rho}
			\mathcal{J}(V_\rho\setminus\{0\},h,\rho D;
			(\rho w_i)_{i\in I_\rho})}
			{1-q^W T^D}.
		\end{equation}
		Consequently a common list of denominator factors for
		\eqref{mo:mon} and \eqref{mo:na} is given by
		\begin{equation}\label{mo:den}
			(1-qT)(1-q^nT^d)\prod_{\beta}
			(1-q^{m_\beta\beta}T^{m_\beta}),
		\end{equation}
		where $\beta$ ranges over distinct $\beta_P$ and $m_\beta$
		is a common multiple of $D_P$ for all $P$ with that value.
	\end{proposition}
	\begin{proof}
		Put $\rho=\min_i\operatorname{ord}(y_i)/w_i$ on a nonzero arc.
		The leading vector $y^0$ records the coefficients at $\rho w_i$
		on $I_\rho$, with the other entries zero. At jet order $m\ge\rho D$ the number of coefficients left free
		after specifying the leading vector and the preceding zeros is
		\begin{flalign*}
			\sum_i(m-\lfloor\rho w_i\rfloor)=(n-1)m-H_\rho.
		\end{flalign*}
		Their class cancels all but $q^{H_\rho}$ in the normalization. If $h(y^0)\ne0$, the order
		is $l=\rho D$ and its leading
		coefficient is $h(y^0)$. A nonzero monomial on this support forces
		$l$ to be integral.

		If $h(y^0)=0$, choose $i$ with $h_i(y^0)=\partial_i h(y^0)\ne0$.
		A surviving monomial of $h_i$ implies $\rho(D-w_i)\in\mathbb{Z}$.
		For each integer $j>l$ the coefficient of $y_i$ at
		$j-\rho(D-w_i)$ is a new variable, with index strictly above
		$\rho w_i$ and at most $j$. It enters the coefficient of order $j$
		linearly with multiplier $h_i(y^0)$ and enters no lower coefficient.
		For a monomial $y^A$ of weight $D$, a choice of coefficient
		indices $b_{k,u}$ in its factors has total order
		\begin{flalign*}
			\rho D+\sum_{k}\sum_{u=1}^{A_k}(b_{k,u}-\rho w_k).
		\end{flalign*}
		All differences are nonnegative, and the selected index
		$j-\rho(D-w_i)$ contributes $j-l>0$. Equality of the total order
		with $j$ forces all other indices to be leading ones. In particular, for $a=j-\rho(D-w_i)$
		the coefficient equation is
		\begin{flalign*}
			[t^j]h(y(t))=h_i(y^0)y_{i,a}+R_j,\qquad
			\partial_{y_{i,a}}R_j=0 .
		\end{flalign*}
		There are $m-\lfloor l\rfloor$ such equations up to order $m$,
		the last with right hand side one and the others zero. Thus
		\begin{flalign*}
			\sum_{m>l}q^{m-\lfloor l\rfloor}T^m
			=T^{\lfloor l\rfloor}\frac{qT}{1-qT}.
		\end{flalign*}
		The equations give equivariant graphs over the remaining variables,
		which are affine lifts. To see that the action on the zero locus
		can be discarded, stratify by exact coordinate support. Divide the
		rotation weights there by their greatest common divisor and choose a
		Laurent monomial of primitive weight one. It splits the orbit as a
		punctured line with scalar action, leaving a section with trivial
		action. This applies also to the pieces defined by the first nonzero
		derivative. The affine lift and scissor relations remove the scalar
		action. Explicitly, on a support with rotation weights
		$r_i$ of greatest common divisor $g$, choose $\sum a_i r_i=g$,
		put $u=\prod x_i^{a_i}$ and $y_i=u^{-r_i/g}x_i$. Then
		$\prod y_i^{a_i}=1$ and $\zeta\cdot(u,y)=(\zeta^g u,y)$.
		This gives the second term of $\mathcal{J}$.

		Under $\rho\mapsto\rho+1$, $H_\rho$ increases by $W$, $l$ by $D$
		and the visible support is unchanged. On $h(y^0)=1$ the ratios
		$\rho w_i/l=w_i/D$ are unchanged, so the $\widehat{\mu}$-class is
		also constant. More explicitly, on the leading vector the
		generator of $\mu_{\rho D}$ acts by
		$\exp(2\pi\mathrm{i}\,\rho w_i/(\rho D))=\exp(2\pi\mathrm{i}\,w_i/D)$.
		Writing $A_\rho(T)$ for the level contribution gives
		\begin{flalign*}
			A_{\rho+1}(T)=q^WT^D A_\rho(T),\qquad
			\sum_{\rho>0}A_\rho(T)=
			\sum_{0<\rho\le1}A_\rho(T)\sum_{j\ge0}(q^WT^D)^j .
		\end{flalign*}
		This proves \eqref{mo:angformula}. Applying $P_d$
		does not affect the scalar denominator factors. Formula~\eqref{mo:den}
		follows by geometric summation, enlarging factors of equal slope
		arising from different points to a common binomial.
	\end{proof}

	\subsection{Euler specialization}
	For a nonempty coordinate support $J$ put $e_J=\gcd(w_i:i\in J)$.
	On the corresponding torus choose a Laurent monomial of weight one
	for the primitive weights $w_i/e_J$ and set it equal to one. Let
	$Q_J$ be the part of this section where $h\ne0$. Any two such
	sections are isomorphic by translation along orbits. Put
	\begin{equation}\label{mo:UP}
		U_P=\sum_{J\ne\varnothing}e_J\chi_c(Q_J),\qquad
		c_P=\frac{U_P-D_P}{D_P}.
	\end{equation}

	\begin{proposition}\label{mo:top}
		The local topological functions satisfy
		\begin{align}
			(1+s)Z^{\mathrm{top}}_{g_P,0}(s)&=1+\frac{s c_P}{s+\beta_P},
			\label{mo:angtop}\\
			(1+s)Z^{\mathrm{top}}_{F,0}(s)
			&=\frac{n+s\chi_c(U)+s\sum_{P\in\Sigma} c_P/(s+\beta_P)}
			{n+ds}.                          \label{mo:topformula}
		\end{align}
	\end{proposition}
	\begin{proof}
		Apply the Hodge--Deligne realization to the naive series, with
		the two variables equal to $\exp(\epsilon/2)$ and
		$T=\exp(-s\epsilon)$. The limit at $\epsilon=0$ is the topological
		zeta function by the normal crossings formula. On a support $J$ the
		nonzero locus of $h$ has class $(\mathbb{L}-1)[Q_J]$.
		Indeed its orbit coordinate $u$ gives
		$h(y)=u^{D/e_J}h(\bar y)$ whenever this locus is nonempty,
		and $e_J\mid D$ in that case. The zero locus on this support
		also has a punctured orbit factor. The full section is a torus
		of dimension $|J|-1$. The support occurs precisely $e_J$ times
		in $0<\rho\le1$, since $\rho e_J$ must be integral. Thus the weighted
		Euler sum for the zero sections is $W-U_P$, the sum for all sections
		being $\sum_i w_i=W$. The simple denominator $1-q^WT^D$ has leading
		term $\epsilon(W+Ds)$, a punctured line has leading term $\epsilon$,
		and $S$ tends to $1/(1+s)$. By Lemma~\ref{mo:quot} the naive
		specialization of \eqref{mo:angformula} therefore gives
		\begin{flalign*}
			Z^{\mathrm{top}}_{g_P,0}(s)
			=\frac{U_P+(W-U_P)/(1+s)}{W+Ds}.
		\end{flalign*}
		Substitution into \eqref{mo:na}, using
		$\chi_c(U)+\chi_c(H)=n$, yields \eqref{mo:topformula}.
	\end{proof}

	\subsection{A grading with a zero weight}\label{sec:zero}
	We now remove the radial factor from both motivic denominators under
	the trace condition
	\begin{equation}\label{mo:sym}
		F(t^{c_1}x_1,\ldots,t^{c_n}x_n)=F(x),\qquad
		c_i\in\mathbb{Z},\qquad a_0=\sum_i c_i\ne0
	\end{equation}
	in suitable linear coordinates. These coordinates exist when
	$\epsilon_F=0$ by Proposition~\ref{lin:trace}.
	In three variables the absence of the naive radial pole under
	the extra hypotheses of \cite[Theorem F]{LinBV} is already known.
	Here we need the denominator bound for the equivariant series,
	including coincidences with a strict-transform slope.

	\begin{lemma}\label{mo:extreme}
		Under \eqref{mo:sym} the integral weights may be chosen so that
		$c_-=\min_i c_i=-\max_i|c_i|<0$ and the corresponding eigenspace
		is a singular line of the cone.
	\end{lemma}
	\begin{proof}
		When $d\ge3$, reverse the signs if necessary so that
		$c_-:=\min_i c_i=-\max_i|c_i|<0$.
		For $V_-$ the weight space of $c_-$, the restriction of a nonzero
		monomial of $\partial_iF$ gives
		\begin{flalign*}
			(\partial_i F)|_{V_-}\ne0
			\quad\Longrightarrow\quad c_i=-(d-1)c_->-c_-
			=\max_j |c_j| .
		\end{flalign*}
		This is impossible, hence $V_-\subset V(\partial_1F,\ldots,\partial_nF)$. Finiteness of
		$\Sigma$ forces this weight space
		to be a line, denoted $P_-$ in projective space. When $d=2$ a
		nonsingular quadratic form with matrix $Q$ has only traceless
		infinitesimal symmetries, by taking the trace of
		$Q^{-1}(A^tQ+QA)=0$. Thus $F$ has a one-dimensional radical
		by finiteness of $\Sigma$. Assign its missing variable weight
		$-1$ and all other variables weight zero. In either case $a_0$
		denotes the sum of the weights now chosen.
	\end{proof}

	Every $P\in\Sigma$ is fixed by connectedness. Choose an eigenbasis
	with this direction the axis of $x_*$ of weight $c_*$. On $x_*=1$
	the equation $g_P$ has signed weights $b_i=c_*-c_i$, $i\ne *$,
	of signed degree $B=dc_*$. The following simultaneous choice of
	coordinates will preserve the fractional orders used below.

	\begin{lemma}\label{mo:split}
		One has $c_*\ne0$. There is a formal change of coordinates preserving
		the signed weights in which $g_P$ is homogeneous also for positive
		weights $w_i$ of degree $D_P$ with
		\begin{equation}\label{mo:weight}
			\beta_P=\frac{W_P}{D_P}
			=\frac{nc_*-a_0}{dc_*}\ne\frac nd .
		\end{equation}
	\end{lemma}
	\begin{proof}
		The quadratic part pairs only weight spaces whose weights sum to $B$.
		Choose a graded complement of its radical and express the nonsingular
		part $Q(z)$ as a sum of products of paired coordinates and squares of
		coordinates of weight $B/2$. Write $y$ for the remaining variables.
		At each ordinary degree $l\ge3$ write the terms involving $z$ as
		$\sum_i Q_i C_i$, where $Q_i=\partial_i Q$ and $C_i$ has ordinary
		degree $l-1$ and signed weight $b_i$. This is possible since the
		$Q_i$ are nonzero multiples of the paired coordinates. Substitution
		of $z_i-C_i$ for $z_i$ removes those terms without affecting lower
		degrees. Indeed
		\begin{flalign*}
			Q(z-C)=Q(z)-\sum_i Q_i(z)C_i+Q(C),\qquad
			\operatorname{ord}Q(C)\ge2l-2\ge l+1 .
		\end{flalign*}
		At each fixed jet order only finitely many substitutions are visible.
		The substitutions converge formally to a splitting
		$Q(z)+h_0(y)$, with $h_0$ of order at least three. The gradient of
		$h_0$ has finite colength by the chain rule and isolation.

		For each $y_i$, a monomial $y_i^l y_j$ with $l\ge2$ occurs in $h_0$,
		allowing $i=j$, since otherwise its gradient vanishes on that axis.
		If $B=0$ the resulting relation $b_j=-l b_i$ forces all the radical
		weights to be zero by finiteness of the set of weights. Quadratic
		pairs have sum zero in this case. This would give
		$0=\sum_{i\ne *} b_i=nc_*-a_0$ with $c_*=0$, a contradiction.
		For $B\ne0$ put $r_i=b_i/B$. The same monomials give
		$r_j=1-lr_i$. If $r_i\le0$, applying this relation twice gives
		\begin{flalign*}
			r_j=1-lr_i\ge1,\qquad
			r_k=1-l'r_j\le-1+2l r_i<r_i\qquad(l,l'\ge2).
		\end{flalign*}
		Iteration is impossible, so
		all these $r_i$ are positive and then less than $1/2$.
		Thus $h_0$ is a polynomial by positivity. Assign the quadratic
		variables new normalized weight $1/2$, preserving the sum on
		each pair. Clearing denominators gives the required positive grading
		with sum $\sum_{i\ne *} b_i/B$ after normalization.

		This normalized sum agrees with any initial choice of positive
		homogeneous coordinates. Indeed an equation $u h$ with $u$ a unit
		and $h$ weighted homogeneous of degree $D$ can be written as $h$
		in the coordinates $u^{w_i/D}y_i$. Transport both normalized Euler
		fields to the same equation. Their difference annihilates it.
		As the partial derivatives form a regular sequence, the coefficients
		of the difference are $\sum_j C_{ij}\partial_j g_P$ with
		$C_{ij}=-C_{ji}$. Its trace at zero vanishes by symmetry of the
		Hessian and vanishing of the gradient. This proves \eqref{mo:weight}.
	\end{proof}

	Put
	\begin{equation}\label{mo:primary}
		p_i=c_i-c_-,\qquad D_0=-dc_-,\qquad W_0=\sum_i p_i.
	\end{equation}
	Lemma~\ref{mo:extreme} shows that exactly one $p_i$ is zero.
	For $d\ge3$ we have $0\le p_i\le 2|c_-|<d|c_-|=D_0$, while for
	$d=2$ the chosen grading gives $p_i\in\{0,1\}$ and $D_0=2$.
	Every exponent vector $a$ of $F$ satisfies
	$\sum_i p_i a_i=\sum_i c_i a_i-c_-\sum_i a_i=-dc_-=D_0$. The use of zero weight is legitimate
	because every coordinate of an arc based at the origin has positive
	order. In particular the zero-weight variable is always absent
	from the leading vector. By \eqref{mo:weight},
	\begin{flalign*}
		\frac{W_0}{D_0}=\frac{a_0-nc_-}{-dc_-}=\beta_{P_-}.
	\end{flalign*}

	\begin{lemma}\label{mo:torus}
		Let $B_0$ be a nonzero Laurent polynomial on a torus. For every
		integral weight vector $r$ making $B_0$ homogeneous of positive
		degree $m$, give $\{B_0=1\}$ the induced $\mu_m$-action.
		Its class in the equivariant ring is independent of $r,m$.
	\end{lemma}
	\begin{proof}
		The lattice of weight vectors annihilating all differences of
		exponent vectors of $B_0$ is saturated. On this lattice the common
		degree is a homomorphism with image $h\mathbb{Z}$ for $h>0$.
		Choose a basis in which the degree has coordinates $(h,0,\ldots,0)$
		and extend it to a basis of the ambient lattice. In dual torus
		coordinates $B_0=z_1^h B_1$, with $B_1$ independent of all coordinates
		corresponding to the chosen sublattice. The generator of $\mu_m$
		acts on $z_1$ by $\exp(2\pi i/h)$ and fixes the coordinates of
		$B_1$. All remaining coordinates are free punctured lines with
		scalar rotations. Their actions disappear by the affine lift relation.
	\end{proof}

	\begin{theorem}[Simultaneous removal of the radial factor]\label{mo:trace}
		Under \eqref{mo:sym} both motivic zeta functions of the cone at zero
		have a presentation with denominator
		\begin{equation}\label{mo:sharp}
			(1-qT)\prod_{\beta}
			(1-q^{m_\beta\beta}T^{m_\beta}),
		\end{equation}
		where $\beta$ ranges over the distinct angular values and the
		positive integers $m_\beta$ can be chosen sufficiently divisible.
		No additional factor of slope $n/d$ is required. The same
		multiplicity bound holds for the topological function.
	\end{theorem}
	\begin{proof}
		Consider the graded leading level
		$\rho=\min_{p_i>0}\operatorname{ord}(x_i)/p_i$. Arcs with infinite
		level have $F=0$ and make no contribution. The leading vector has
		visible coordinates $i$ with $\rho p_i\in\mathbb{Z}_{>0}$.
		Its cost, including preceding zeros, is $q^{h_\rho}$ times its
		class, where $h_\rho=\sum_i\lfloor\rho p_i\rfloor$.
		For a noncritical leading vector the calculation in
		Proposition~\ref{mo:angular} applies directly, with $F,p_i,D_0$
		in place of $h,w_i,D$. Even if the chosen derivative is in the
		zero-weight direction the new index $j-\rho(D_0-p_i)$ is a
		positive integer for $j>\rho D_0$. The smooth tail therefore
		contributes $1-qT$ to the denominator. The shift $\rho\mapsto\rho+1$
		gives the ratio $q^{W_0}T^{D_0}$.

		The remaining leading vectors are on the lines
		$P\in\Sigma\setminus\{P_-\}$. For each such line choose the
		eigenbasis of Lemma~\ref{mo:split}, which preserves the graded
		level. With $v=\rho p_*\in\mathbb{Z}_{>0}$ write
		\begin{flalign*}
			x_*=t^v C(t),\qquad c=C(0)\ne0,\qquad
			x_i=t^{\rho p_i} C(t)y_i(t)\quad(i\ne *) .
		\end{flalign*}
		The $y_i$ have positive fractional exponents in
		$\mathbb{Z}+\rho b_i$, with denominators dividing $p_*$.
		Conversely these conditions with arbitrary unit $C$ describe
		exactly the given leading line and level. The signed substitutions
		of Lemma~\ref{mo:split} preserve these congruences in both directions,
		since every monomial in the $i$-th coordinate has signed degree $b_i$.
		Call the resulting variables $z_i$. Rotation acts on
		$[t^j]z_i$ with integral weight $j-\rho b_i$.
		Indeed the weight for $[t^j]y_i$ is
		$\rho p_i+j-v=j-\rho b_i$. For a term of a signed substitution
		with multiexponent $a$ and factor orders $j_{p,l}$, the resulting
		weight is
		\begin{flalign*}
			\sum_p\sum_{l=1}^{a_p}(j_{p,l}-\rho b_p)
			= j-\rho\sum_p a_p b_p=j-\rho b_i,\qquad
			j=\sum_{p,l}j_{p,l}.
		\end{flalign*}
		In these variables
		\begin{equation}\label{mo:gradedchart}
			F(x)=t^{\rho D_0}C(t)^d h_P(z(t)).
		\end{equation}

		Write $D=D_P$, $W=W_P$ and
		$\sigma=\min_{i\ne *}\operatorname{ord}(z_i)/w_i$.
		For the leading angular vector $z^0$ only coordinates with
		$\sigma w_i-\rho b_i\in\mathbb{Z}$ are visible. Fixing that vector
		and all earlier zeros costs $q^{J(\rho,\sigma)}$ times its class, with
		\begin{flalign*}
			J(\rho,\sigma)=\sum_{i\ne *}\bigl(
			\lfloor\sigma w_i-\rho b_i\rfloor-\lfloor-\rho b_i\rfloor\bigr).
		\end{flalign*}
		Indeed the exponents in $z_i$ lie in $\mathbb{Z}+\rho b_i$, and
		\begin{flalign*}
			\#\big((\mathbb{Z}+\rho b_i)\cap(0,\sigma w_i]\big)
			=\lfloor\sigma w_i-\rho b_i\rfloor-\lfloor-\rho b_i\rfloor .
		\end{flalign*}
		To compare the costs at different truncations, take a common
		fractional cutoff $K$ larger than all exponents needed in the
		$y_i,z_i$ series. Only the coefficients of the original arcs
		through an integer
		\begin{flalign*}
			k\ \ge\ \max\{m,\ \lceil K+v\rceil,\
			\max_{i\ne *}\lceil K+\rho p_i\rceil\}
		\end{flalign*}
		are needed at order $m$. Indeed $C$ is known through order $K$
		and $y_i=t^{-\rho p_i}x_i/C$ through the same cutoff.
		By Lemma~\ref{pre:jet} extending $m$-jets to $k$-jets preserves
		the normalized class. At target
		order $m$, every enlargement of the jets carries the original
		$\mu_m$-action by parameter rotation, regardless of the enlarged
		truncation index. Division by $C$ is triangular with diagonal
		$c^{-1}\ne0$. Substitution
		and its formal inverse commute with this cutoff since all variables
		have strictly positive order, and they give inverse algebraic maps
		on the retained coefficients. The discarded coefficients are free
		affine lifts and their classes cancel the corresponding powers of $q$.
		This justifies the displayed normalization also for the finite actions.

		Set $l=\rho D_0+\sigma D$. On the product $X$ of the $c$-line
		punctured at zero and the space of nonzero visible angular vectors,
		take $B_0=c^d h_P(z^0)$ with weights
		$r=(v,(\sigma w_i-\rho b_i)_i)$ on visible coordinates.
		Every surviving monomial has weight
		\begin{flalign*}
			dv+\sum_i a_i(\sigma w_i-\rho b_i)
			=dv+\sigma D-\rho B=\rho D_0+\sigma D=l
		\end{flalign*}
		for its exponent vector $(a_i)$ in the angular variables, where
		$B=dc_*$. Thus on the nonzero locus
		$l$ is integral and the leading coefficient is $B_0$.
		On the zero locus choose $i$ with $\partial_i h_P(z^0)\ne0$.
		A surviving monomial of this derivative implies
		\begin{flalign*}
			\sigma(D-w_i)\equiv\rho(B-b_i)\pmod{\mathbb{Z}},\qquad
			\rho(D_0+B)=dv\in\mathbb{Z}.
		\end{flalign*}
		For each integer $m>l$ the new coefficient in $z_i$ has index
		$j=m-\rho D_0-\sigma(D-w_i)\in\mathbb{Z}+\rho b_i$ with
		$j>\sigma w_i$. It enters at order $m$ linearly, with coefficient
		$c^d\partial_i h_P(z^0)$, and at no lower order. Writing $z_{i,j}=[t^j]z_i$, this gives
		\begin{flalign*}
			[t^m]F(x)=c^d\partial_i h_P(z^0) z_{i,j}+R_m,\qquad
			\partial R_m/\partial z_{i,j}=0.
		\end{flalign*}
		To prescribe zeros through order $m-1$ and coefficient one
		at order $m$, we solve in increasing order, using
		$m-\lfloor l\rfloor$ distinct coefficients. Their cost is
		$q^{m-\lfloor l\rfloor}$.
		On each support the zero locus is invariant under the rotation
		torus. The primitive orbit splitting in Proposition~\ref{mo:angular}
		applies to these integral weights as well, including negative weights.
		The contribution at the given pair of levels is exactly
		\begin{flalign*}
			q^{h_\rho+J(\rho,\sigma)}\mathcal{J}(X,B_0,l;r).
		\end{flalign*}

		Under either $\rho\mapsto\rho+1$ or $\sigma\mapsto\sigma+1$ the
		visible supports and all initial equations stay fixed. The equivariant
		classes of the nonzero fibers are unchanged by Lemma~\ref{mo:torus}
		on each support. The floor terms satisfy
		\begin{align*}
			h_{\rho+1}-h_\rho&=W_0,&
			J(\rho+1,\sigma)-J(\rho,\sigma)&=\sum_{i\ne *}(-b_i+b_i)=0,\\
			J(\rho,\sigma+1)-J(\rho,\sigma)&=W,&
			l(\rho+1,\sigma)-l(\rho,\sigma)&=D_0 .
		\end{align*}
		Also $l(\rho,\sigma+1)-l(\rho,\sigma)=D$. Consequently the two
		ratios are $q^{W_0}T^{D_0}$ and $q^WT^D$. There are finitely many representatives
		in $(0,1]^2$ since $\rho p_*\in\mathbb{Z}$ and
		$\sigma w_i-\rho b_i\in\mathbb{Z}$ for at least one $i$.
		Thus each group has the denominator
		\begin{flalign*}
			(1-qT)(1-q^{W_0}T^{D_0})(1-q^WT^D).
		\end{flalign*}
		The last two slopes differ by \eqref{mo:weight}, because $a_0\ne0$
		and $c_*\ne c_-$, more explicitly
		\begin{flalign*}
			\beta_P-\beta_{P_-}=\frac{a_0}{d}\left(\frac1{c_-}-\frac1{c_*}\right)\ne0 .
		\end{flalign*}
		Summation over the groups gives \eqref{mo:sharp}
		by Lemma~\ref{pre:common}. Apply Lemma~\ref{mo:quot} to obtain the
		same list for the naive series, and Lemma~\ref{end:twist} with $e=1$
		to obtain the assertion for the topological function.
	\end{proof}

	\section{The actual orders at the weighted angular slopes}
	\label{sec:genuine}
	We return to the reduced cone of Section~\ref{sec:motive}, with
	isolated weighted homogeneous projective singularities.
	An angular term in \eqref{mo:topformula} can vanish because $U_P=D_P$.
	The following result shows that this loss from Euler specialization
	never lowers the corresponding order in either motivic series.

	\begin{theorem}\label{gen:order}
		For every distinct value $\beta=\beta_P$ the minimum number of
		denominator factors at slope $\beta$ among presentations of each of
		$Z^{\mathrm{mot}}_{F,0}$ and $Z^{\widehat{\mu}}_{F,0}$ is
		\begin{flalign*}
			1+\mathbf{1}_{\beta=1}+\mathbf{1}_{\beta=n/d}.
		\end{flalign*}
		These minima are attained simultaneously.
	\end{theorem}

	Fix a weighted homogeneous angular germ $h$ in
	$m=n-1\ge2$ variables, with weights $w_i$, degree $D$, and normalized
	weights $t_i=w_i/D$. Set $\beta=\sum_i t_i$.

	\begin{lemma}\label{gen:normal}
		For both local series one can replace $h$ by
		$\sum_{i=1}^k x_i^2+h_0(x_{k+1},\ldots,x_m)$, where $h_0$ has
		ordinary order at least three, with the same $\beta$ and
		\begin{flalign*}
			t_i=\tfrac12\quad (i\le k),\qquad 0<t_i<\tfrac12\quad (i>k).
		\end{flalign*}
	\end{lemma}
	\begin{proof}
		The homogeneous
		splitting in Lemma~\ref{mo:split} applies to the original positive
		grading itself. After splitting, diagonalize the quadratic form and
		give its variables normalized weights $1/2$. The sum on each original
		pair is preserved, and the argument with the monomials $y_i^l y_j$
		in that lemma gives $t_i<1/2$ for the remaining variables.
		Explicitly, $t_i+t_j=1$ on each paired quadratic term,
		whereas $l t_i+t_j=1$ for $l\ge2$ on the residual terms used in
		that argument. The latter gives $t_i=(1-t_j)/l<1/2$.
		Apply Lemma~\ref{mo:change} to the splitting.
	\end{proof}
	Henceforth we use these coordinates and clear denominators
	to obtain $w_i,D$.

	\begin{lemma}\label{gen:weight}
		For $0<\rho\le1$ with $\rho D$ integral, let
		$I=\{i:\rho w_i\in\mathbb{Z}\}$, $b=|I|$ and
		$A_\rho=\sum_i\{\rho w_i\}$, where braces denote fractional parts.
		Then
		\begin{equation}\label{gen:estimate}
			A_\rho+\beta+b/2\le m .
		\end{equation}
		In case of equality all variables in $I$ are quadratic variables.
	\end{lemma}
	\begin{proof}
		Put $\theta_i=\{-\rho w_i\}$. Each monomial of $h$ has integral
		$\theta$-weight. Consider the indices with $0<\theta_i<t_i$, and
		order their deficits as $\delta_1\ge\cdots\ge\delta_l>0$.
		For $1\le j\le l$ let $V$ be the coordinate subspace on the first
		$j$ such indices. The restrictions of the partial derivatives of
		$h$ to $V$ have only zero as a common zero. Hence at least $j$ of
		these restrictions are nonzero by the dimension bound for an ideal
		generated by fewer than $j$ elements in $j$ variables.
		For any such derivative with index $k$, there is a monomial $x_k x^a$
		in $h$ with $x^a$ supported on $V$. No monomial of $h$ is supported
		entirely on $V$, since its $\theta$-weight would be strictly between
		zero and one. In particular $k$ lies outside $V$. The quadratic
		part is diagonal, so $|a|\ge2$. Consequently
		\begin{flalign*}
			\theta_k+\sum_i a_i\theta_i\ge1=t_k+\sum_i a_i t_i,
			\qquad \theta_k-t_k\ge 2\delta_j .
		\end{flalign*}
		Writing $\epsilon_1\ge\cdots\ge\epsilon_r>0$ for the positive values
		of $\theta_i-t_i$, we have $r\ge l$ and
		$\epsilon_j\ge2\delta_j$ for $1\le j\le l$. In particular
		\begin{flalign*}
			\sum_i\theta_i-\sum_{i\notin I}t_i
			=\sum_{j=1}^r\epsilon_j-\sum_{j=1}^l\delta_j
			\ge\sum_{j=1}^l\delta_j\ge0 .
		\end{flalign*}
		Since $\sum_i\theta_i=m-b-A_\rho$ and
		$\sum_{i\in I}t_i\le b/2$, this proves \eqref{gen:estimate}.
		Equality requires $t_i=1/2$ for every $i\in I$.
	\end{proof}

	Write $\mathcal{E}_L$ for the Hodge--Deligne polynomial with both
	variables specialized to $\sqrt L$. Thus $\mathcal{E}_L(\mathbb{L})=L$.
	The next computation only needs the weight bound for cohomology
	of a proper variety and the classical description of the Milnor
	fiber of an isolated critical point \cite{ColInv,ColMil}.

	\begin{lemma}\label{gen:visible}
		With the notation of Lemma~\ref{gen:weight} assume $b>0$.
		Let $V_I$ be the coordinate space on $I$, and let
		$B_I=(V_I\setminus\{0\})\cap\{h=0\}$. Then
		\begin{equation}\label{gen:primitive}
			\mathcal{E}_L(B_I)=L^{b-1}-1+(-1)^b(L-1)P_I(L),
		\end{equation}
		where $P_I$ is a polynomial in $\sqrt L$ with nonnegative
		coefficients and degree in $L$ at most $(b-2)/2$. It vanishes
		for $b=1$, and also for odd $b$ in the equality case of
		\eqref{gen:estimate}.
	\end{lemma}
	\begin{proof}
		A derivative in a direction $i\notin I$ vanishes on $V_I$, since
		its restriction could be nonzero only if $\rho(D-w_i)$ were integral.
		It follows that $h|_{V_I}$ has an isolated critical point. For $b=1$
		the set $B_I$ is empty. Assume $b\ge2$ and let $Y$ be the hypersurface
		of $h|_{V_I}$ in the weighted projective space
		$X=\mathbb{P}(w_i:i\in I)$. The primitive orbit splitting on each
		support gives $[B_I]=(\mathbb{L}-1)[Y]$.

		We recall the cohomology calculation for $Y$. Both $X$ and $Y$
		are rational homology manifolds. Each chart is a finite quotient
		of a smooth chart, since slicing the punctured zero cone by a
		nonzero coordinate set equal to one is transverse to the orbit.
		The local links of finite complex linear quotients are rational
		homology spheres by finite averaging on the sphere. This gives
		rational Poincar\'e duality. The rational cohomology of $X$ is that
		of $\mathbb{P}^{b-1}$ by the coordinate power map, which realizes
		$X$ as a finite quotient by diagonal rotations acting trivially
		on cohomology. Similarly $X\setminus Y$ is the finite quotient of
		$\{h|_{V_I}=1\}$ by $\mu_D$. In both uses, taking finite invariants
		computes the cohomology of the quotient, since the finite pushforward
		has no higher terms and its invariant constant sheaf is the constant
		sheaf of the quotient. For clarity, for a quotient map $p:V\to V/G$ with $G$ finite,
		\begin{flalign*}
			(p_*\mathbb{Q}_V)^G=\mathbb{Q}_{V/G},\quad
			R^j p_*\mathbb{Q}_V=0\ (j>0),\quad
			H^j(V/G,\mathbb{Q})=H^j(V,\mathbb{Q})^G .
		\end{flalign*}
		Write $f=h|_{V_I}$. The affine fiber $f=1$ is diffeomorphic to the
		Milnor page $\{z\in S_\epsilon^{2b-1}:f(z)\in\mathbb{R}_{>0}\}$.
		The inverse is $z\mapsto(f(z)^{-w_i/D}z_i)_i$, and each
		positive real weighted orbit meets the sphere once. By the Milnor
		fibration theorem \cite{ColMil}, its reduced cohomology is
		concentrated in degree $b-1$.
		Duality on $X\setminus Y$ gives $H_c^j(X\setminus Y)=0$
		for $j\notin\{b-1,2b-2\}$.

		Apply the exact sequence
		\begin{flalign*}
			H_c^j(X\setminus Y)\longrightarrow H^j(X)
			\longrightarrow H^j(Y)\longrightarrow H_c^{j+1}(X\setminus Y).
		\end{flalign*}
		It gives
		$H^j(X)\simeq H^j(Y)$ for $j<b-2$ and injectivity for $j=b-2$.
		Duality on $Y$ gives the remaining Betti numbers above the middle.
		Outside the middle the even groups are spanned by powers of an
		ample hyperplane class, since its top power has positive degree.
		These classes and the middle hyperplane class when $b-2$ is even
		therefore give $1+L+\cdots+L^{b-2}$ in $\mathcal{E}_L(Y)$.
		The remaining middle group contributes $(-1)^{b-2}P_I(L)$,
		where, for $K=\operatorname{coker}(H^{b-2}(X)\to H^{b-2}(Y))$,
		\begin{flalign*}
			P_I(L)=\sum_{p,q}\dim\operatorname{Gr}_F^p
			\operatorname{Gr}_{p+q}^W K_{\mathbb{C}}\, L^{(p+q)/2}.
		\end{flalign*}
		Properness gives $p+q\le b-2$ whenever the summand is nonzero
		\cite{ColInv}. This also holds for a finite $Y$ at $b=2$.
		Multiplication by $L-1$ proves \eqref{gen:primitive}.

		In the equality case the restriction is a nonsingular quadratic
		form in equally weighted variables. For odd $b$ the corresponding
		projective quadric has polynomial $1+L+\cdots+L^{b-2}$.
		Indeed, writing its first two variables as a hyperbolic pair gives
		an affine open space of dimension $b-2$ and a complement consisting
		of one point and a line bundle over the quadric in $b-2$ variables.
		If $Q_b$ denotes this quadric, it follows that
		$\mathcal{E}_L(Q_b)=L^{b-2}+1+L\mathcal{E}_L(Q_{b-2})$.
		Use $\mathcal{E}_L(Q_1)=0$ to finish the induction.
	\end{proof}

	\begin{proposition}\label{gen:positive}
		With $W=\sum_i w_i$, the polynomial
		\begin{flalign*}
			B_h(T,L)=(1-L^{-1}T)(1-L^{-W}T^D)
			\mathcal{E}_L(Z^{\mathrm{mot}}_{h,0}(T))
		\end{flalign*}
		satisfies $B_h(L^\beta,L)>0$ for all sufficiently large real $L$.
	\end{proposition}
	\begin{proof}
		Use the period of levels in \eqref{mo:angformula} and apply
		$(\mathbb{L}-1)P_1$. Each zero-locus term has the factor for the
		last free nonzero angular coefficient, and the nonzero term uses
		the whole nonzero locus by the rescaling in Lemma~\ref{mo:quot}.
		For $l=\rho D$ nonintegral, every leading vector is on the zero
		locus. Its contribution at $T=L^\beta$ after division by $L-1$ is
		\begin{flalign*}
			L^{-H_\rho+\beta\lfloor l\rfloor+\beta-1}(L^b-1),
		\end{flalign*}
		which is positive for $L>1$. For integral $l$, put $D_I(L)=\mathcal{E}_L(B_I)$.
		The two terms in $\mathcal{J}$ after passing to the naive series,
		multiplying by $1-L^{-1}T$, and including $L^{-H_\rho}$ give
		\begin{flalign*}
			L^{-H_\rho} T^l\big((1-L^{-1}T)(L^b-1-D_I(L))
			+(L-1)L^{-1}T D_I(L)\big).
		\end{flalign*}
		Now $-H_\rho+\beta l=A_\rho$. The contribution after the same division is
		\begin{align*}
			&\frac{L^{A_\rho}}{L-1}
			\big((1-L^{\beta-1})(L^b-1)+(L^\beta-1)\mathcal{E}_L(B_I)\big)\\
			&\hspace{12mm}
			=L^{A_\rho}\big(L^{b-1}-L^{\beta-1}
			+(-1)^b(L^\beta-1)P_I(L)\big)
		\end{align*}
		by Lemma~\ref{gen:visible}. The first term has exponent $A_\rho+b-1\le m-1$ because
		$A_\rho=\sum_{i\notin I}\{\rho w_i\}\le m-b$. Equality holds at $\rho=1$. The negative term
		$-L^{A_\rho+\beta-1}$ has degree strictly below $m-1$
		by \eqref{gen:estimate} since $b>0$. The remaining polynomial has
		degree at most $A_\rho+\beta+(b-2)/2\le m-1$.
		At equality its leading coefficient is nonnegative, since $P_I$
		vanishes for odd $b$ in this case. The finite sum over integral
		levels thus has positive leading coefficient in degree $m-1$.
		Adding the positive contributions from all other levels proves
		the proposition.
	\end{proof}

	\begin{proof}[Proof of Theorem~\ref{gen:order}]
		Fix a sufficiently large $L$ for all angular germs and take
		$T_0=L^\beta$. At each point of ratio $\beta$ the leading coefficient
		of the pole of the realized angular function in the variable
		$1-T/T_0$ is
		\begin{flalign*}
			\begin{cases}
				B_h(T_0,L)/(D(1-L^{\beta-1})) & \beta\ne1,\\
				B_h(T_0,L)/D & \beta=1 .
			\end{cases}
		\end{flalign*}
		Indeed
		\begin{flalign*}
			1-L^{-W}T^D=1-(T/T_0)^D=D(1-T/T_0)+O((1-T/T_0)^2).
		\end{flalign*}
		The order is $1+\mathbf{1}_{\beta=1}$. In either case all leading
		coefficients for that ratio have the same nonzero sign by
		Proposition~\ref{gen:positive}. In \eqref{mo:na} the other terms
		inside the parentheses are regular at $T_0$ if $\beta\ne1$ and have
		at most a simple pole otherwise. The prefactor contributes one
		further order precisely for $\beta=n/d$, and it never vanishes
		at $T_0$. Since a binomial of any other slope is nonzero at $T_0$,
		these are lower bounds for every naive presentation.
		Lemma~\ref{mo:quot} transfers the same bounds to the equivariant
		series, and \eqref{mo:den} attains them simultaneously.
	\end{proof}

	\section{An extension on the singular lines at a radial collision}
	\label{sec:linecollision}
	In this section $F$ is reduced, $n\ge3$, $d\ge2$, and the projective
	hypersurface $H$ has only isolated analytically weighted homogeneous
	singularities. Set $r=n/d$ and $\Sigma=\operatorname{Sing}H$.
	For $P\in\Sigma$ choose a weighted homogeneous local equation up to
	a unit and analytic coordinates. Let $\beta_P$ be the sum of its weights
	divided by its weighted degree. Put
	\begin{flalign*}
		\mathcal{B}=\{P\in\Sigma:\beta_P=r\}.
	\end{flalign*}
	We show that when $\mathcal{B}$ is nonempty the radial factor occurs
	at least twice in the reduced Bernstein polynomial. The extra power
	will be exhibited in a quotient of a module supported on the union
	of the lines represented by $\mathcal{B}$. At such a slope
	$b_{\mathrm{pr}}(-r)=0$ already, so \cite[Theorem C]{LinBV} alone
	does not decide whether the multiplicity increases.

	\subsection{The values of the linear symmetries on the singular lines}
	Let $\mathfrak{g}$ be the space of linear vector fields annihilating
	$F$. Write $L_P\subset\mathbb{C}^n$ for the line of $P$ in this section.
	Choose linear coordinates $(t,y)$ with $L_P=V(y)$, so that
	$F(t,y)=t^d h(y/t)$ for the dehomogenization $h$ at $P$.

	\begin{lemma}\label{lc:tangent}
		A polynomial vector field $\delta$ with $\delta F=0$ is tangent
		to every $L_P$. If $\delta$ is linear, denote its eigenvalue there
		by $c_P(\delta)$. A germ of an Euler field $V$ satisfying
		$V(0)=0$ and $Vh=h$ exists and every such field satisfies
		$\operatorname{tr}(dV)_0=\beta_P$.
	\end{lemma}
	\begin{proof}
		The local flow $\varphi_z$ satisfies
		\begin{flalign*}
			\partial_z(F\circ\varphi_z)=(\delta F)\circ\varphi_z=0,\qquad
			\varphi_z\big(\operatorname{Sing}V(F)\big)=\operatorname{Sing}V(F)
		\end{flalign*}
		on the common domain, with the second equality understood locally.
		Near each nonzero point of $L_P$, the singular locus equals this
		line, proving tangency. Write $h=v h_P$ in weighted coordinates,
		where $v$ is a unit. For $V_0=\sum_i(w_i/D_P)y_i\partial_{y_i}$,
		\begin{flalign*}
			V_0h=(1+V_0(v)/v)h,\quad
			V=(1+V_0(v)/v)^{-1}V_0,\quad
			dV(0)=\operatorname{diag}(w_i/D_P).
		\end{flalign*}
		A change of coordinates conjugates this linear part. Since the
		critical locus of $h$ through zero lies on $h=0$, it is isolated.
		Thus the partials are a regular sequence. If $V'$ is another
		such field, the Koszul complex gives
		\begin{flalign*}
			V'-V=\sum_{i,j}a_{ij}h_j\partial_i,\qquad a_{ij}=-a_{ji},\qquad
			\operatorname{div}(V'-V)(0)=\sum_{i,j}a_{ij}(0)h_{ij}(0)=0 .
		\end{flalign*}
		In particular the weight sum defining $\beta_P$ is intrinsic.
	\end{proof}

	\begin{lemma}\label{lc:trace}
		Let $\delta=a\partial_t+\sum_i b_i\partial_{y_i}$ annihilate $F$,
		with all coefficients homogeneous of the same degree $l\ge1$.
		Write $a(t,0)=c t^l$ and $B(t)=(\partial_{y_j}b_i(t,0))_{ij}$.
		Then
		\begin{flalign*}
			\operatorname{tr} B(t)
			=(n-1-d\beta_P)c t^{l-1}.
		\end{flalign*}
		In particular $\operatorname{tr}\delta=(n-d\beta_P)c_P(\delta)$
		for $\delta\in\mathfrak{g}$.
	\end{lemma}
	\begin{proof}
		Use $u=y/t$ in the chart $t\ne0$ and evaluate at $t=1$.
		The field
		\begin{flalign*}
			W=\sum_i\big(b_i(1,u)-u_i a(1,u)\big)\partial_{u_i}
		\end{flalign*}
		vanishes at zero by tangency. The identity $\delta F=0$ reads
		$Wh=-d a(1,u)h$. Thus $W+d a(1,u)V$ annihilates $h$.
		Its divergence at zero is
		$\operatorname{tr} B(1)-(n-1)c+d c\beta_P$, which vanishes by
		Lemma~\ref{lc:tangent}. Homogeneity gives the formula at all $t$.
		For $l=1$ the total trace is $c+\operatorname{tr} B(1)$.
	\end{proof}

	\begin{lemma}\label{lc:balance}
		If $\mathcal{B}\ne\varnothing$, there are scalars $a_P$ such that
		\begin{flalign*}
			\sum_{P\in\mathcal{B}} a_P=1,\qquad
			\sum_{P\in\mathcal{B}} a_P c_P=0\quad\text{in }\mathfrak{g}^* .
		\end{flalign*}
	\end{lemma}
	\begin{proof}
		By Lemma~\ref{lc:trace}, every $\delta\in\mathfrak{g}$ has trace
		zero. There is no nonzero constant vector field annihilating $F$,
		since it would exhibit a missing variable and its scaling would
		contradict this trace condition. In particular $d\ge3$, for a
		singular quadratic form has nonzero radical.

		If zero were outside the affine span of the $c_P$ for
		$P\in\mathcal{B}$, there would be $\delta\in\mathfrak{g}$ with
		$c_P(\delta)=1$ for every such $P$. Indeed fix $P_0\in\mathcal{B}$
		and take a functional on $\mathfrak{g}^*$ vanishing on all
		$c_P-c_{P_0}$ and equal to one on $c_{P_0}$.
		By \cite[Lemma 3.11]{LinBV}, the semisimple part of $\delta$
		belongs to $\mathfrak{g}$. For the commuting decomposition $\delta=\delta_s+\delta_n$,
		each eigenvector $\delta v=c v$ lies in the $c$-eigenspace of
		$\delta_s$, since $\delta_s+\delta_n-c$ is invertible on every
		other eigenspace of $\delta_s$. Thus assume $\delta$ diagonal, and write
		$V_c$ for its weight-$c$ space in $\mathbb{C}^n$.

		If $c\ne0$ then $F$ vanishes on $V_c$, since every monomial in that
		space has weight $dc\ne0$. If also $c\ne1$, there is no singular
		point of $H$ on $\mathbb{P}(V_c)$. Such a point would have
		$\beta_P=r$ by Lemma~\ref{lc:trace}, hence weight one.
		If $x_i$ has weight $c_i$, then
		\begin{flalign*}
			(\partial_i F)|_{V_c}\ne0
			\ \Longrightarrow\ (d-1)c+c_i=0 .
		\end{flalign*}
		These restrictions are
		homogeneous of degree $d-1>0$ and have only the origin as a common zero.
		The height bound for an ideal generated by a given number of
		elements gives
		\begin{flalign*}
			\dim V_c\le\dim V_{-(d-1)c}\qquad(c\ne0,1).
		\end{flalign*}
		Iteration must reach weight one, since multiplication by $-(d-1)$
		strictly increases the absolute value of a nonzero weight and
		there are only finitely many weights. All nonzero weights are
		therefore $(-1/(d-1))^j$, with multiplicities $m_j$ satisfying
		$m_0\ge m_1\ge\cdots$ and $m_0>0$. The trace is
		\begin{flalign*}
			\sum_{i\ge0}(d-1)^{-2i}
			\left(m_{2i}-\frac{m_{2i+1}}{d-1}\right)>0,
		\end{flalign*}
		taking missing multiplicities to be zero. This is a contradiction.
		The affine span thus contains zero, as asserted.
	\end{proof}

	\subsection{A local model and the common point submodule}
	Let $\mathcal{D}_0$ be the analytic differential operators at the
	origin. For each $P\in\mathcal{B}$ use the linear coordinates
	$(t,y)$ chosen above and set
	\begin{flalign*}
		\Theta=t\partial_t+1,\qquad
		M_P=\mathcal{D}_0\Big/\left(\sum_i\mathcal{D}_0 y_i+
		\mathcal{D}_0 t \Theta\right),
		\qquad u_P=[1],\qquad z_P=\Theta u_P .
	\end{flalign*}
	Define $s+r$ on $M_P$ by right multiplication by $\Theta/d$. This is
	well defined since $y_i\Theta=\Theta y_i$ and $t \Theta^2=(\Theta-1)t\Theta$, and commutes
	with the left $\mathcal{D}_0$-action.

	\begin{lemma}\label{lc:model}
		In $M_P$ the vector $z_P$ generates a copy of $\Delta_0$ with
		$s=-r$. Moreover
		\begin{flalign*}
			(s+r)u_P=z_P/d,\qquad
			(E-ds)u_P=0,\qquad
			Fu_P=(\partial_i F)u_P=0\quad(1\le i\le n).
		\end{flalign*}
		A homogeneous vector field $\delta$ annihilating $F$, of coefficient
		degree $l$, acts on $u_P$ by
		\begin{flalign*}
			\delta u_P=
			\begin{cases}
				c_P(\delta)z_P,& l=1,\\
				0,& l\ge2 .
			\end{cases}
		\end{flalign*}
	\end{lemma}
	\begin{proof}
		The relations give $t z_P=y_i z_P=0$. To check $z_P\ne0$, suppose
		$\Theta=A t \Theta+\sum_i A_i' y_i$. Write each operator uniquely with all
		transverse derivatives on the left and coefficients depending on
		$(t,y)$ followed by powers of $\partial_t$ on the right.
		Extract the term with no transverse derivatives and set $y=0$.
		This operation commutes with right multiplication by operators in
		$t$ alone and kills every $A_i'y_i$. It gives $\Theta=A_0 t \Theta$ in the
		one-variable operator ring. That ring has domain $\mathbb{C}\{t\}[\xi]$ as its associated graded ring. Hence
		$A_0t=1$, so $\operatorname{ord}A_0=0$ and $A_0=1/t$, a contradiction. Now $\Theta
		z_P=\partial_t(tz_P)=0$, whence
		$(s+r)z_P=0$. The point module $\Delta_0$ is simple. On its
		polynomial basis in the derivatives, the coordinates act by negative
		partial differentiation, so every nonzero submodule contains the
		constant vector. This gives the asserted copy.

		Since $y_i\partial_{y_i}u_P=-u_P$, we have
		$(E+n)u_P=\Theta u_P=d(s+r)u_P$. Both $F$ and all its derivatives of
		order one vanish on the singular line. Finally $b_i(t,0)=0$ for
		the transverse coefficients of $\delta$. Thus
		\begin{flalign*}
			\delta u_P
			=c t^l\partial_t u_P-\operatorname{tr} B(t)u_P
			=c t^{l-1}(t\partial_t+1)u_P .
		\end{flalign*}
		Here $B(t)$ denotes the transverse matrix in Lemma~\ref{lc:trace},
		whose trace is $-c t^{l-1}$ since $d\beta_P=n$.
		Here one uses $b_i\partial_{y_i}u_P
		=\partial_{y_i}(b_i u_P)-(\partial_{y_i}b_i)u_P
		=-(\partial_{y_i}b_i)(t,0)u_P$. The result follows from $tz_P=0$.
	\end{proof}

	\begin{theorem}\label{lc:double}
		If $\mathcal{B}\ne\varnothing$ then
		\begin{flalign*}
			(s+r)^2\mid b_{F,0}(s)/(s+1).
		\end{flalign*}
		In particular at $r=1$ the root $-1$ has multiplicity at least three.
	\end{theorem}
	\begin{proof}
		Give $\Delta_0$ the action $s=-r$ and let $z$ denote its generator.
		Form the quotient of $\bigoplus_{P\in\mathcal{B}} M_P\oplus\Delta_0$
		by the submodule generated by all $z_P-a_P z$ with $a_P$ from
		Lemma~\ref{lc:balance}. The last copy of $\Delta_0$ injects into this
		quotient. Indeed the projection of the relations onto the direct sum
		of the point submodules of the $M_P$ identifies their span as a
		module with $\bigoplus_P\Delta_0$, by Lemma~\ref{lc:model}.

		More explicitly, if $\iota_P:\Delta_0\hookrightarrow M_P$ sends
		the generator to $z_P$, the submodule of relations is the image of
		\begin{flalign*}
			(w_P)_P\longmapsto \left((\iota_P w_P)_P,-\sum_Pa_P w_P\right).
		\end{flalign*}
		Its intersection with $0\oplus\Delta_0$ is zero. In the quotient put
		$u=\sum_P u_P$. Lemmas~\ref{lc:balance}
		and~\ref{lc:model} give
		\begin{flalign*}
			(s+r)u=z/d\ne0,\qquad (s+r)^2u=0,\qquad
			(E-ds)u=0,\qquad \delta u=0
		\end{flalign*}
		for each polynomial vector field $\delta$ annihilating $F$,
		by taking its homogeneous parts. Indeed,
		\begin{flalign*}
			d(s+r)u=\sum_Pz_P=\bigg(\sum_Pa_P\bigg)z,\qquad
			\delta_1u=\bigg(\sum_Pa_P c_P(\delta_1)\bigg)z=0
		\end{flalign*}
		for the linear part $\delta_1$ of $\delta$. The constant part is zero
		by Lemma~\ref{lc:balance} and its proof. The ideal
		$J=(F,\partial_1 F,\ldots,\partial_n F)$ also kills $u$.
		By Proposition~\ref{lin:ann} there is consequently a surjective
		$\mathcal{D}_0[s]$-linear map
		\begin{flalign*}
			\mathcal{D}_0[s]F^s/\mathcal{D}_0[s]J F^s
			\longrightarrow \mathcal{D}_0[s]u,
			\qquad [F^s]\longmapsto u .
		\end{flalign*}
		By Lemma~\ref{glob:reduced} the reduced Bernstein polynomial kills
		the source. The annihilator of $u$ in $\mathbb{C}[s]$ is exactly
		$((s+r)^2)$, so the theorem follows.
	\end{proof}

	\begin{corollary}\label{lc:principal}
		Take the radial and angular variables of a point $P\in\mathcal{B}$
		in \eqref{ge:first}. For these two variables $M_1=d(s+r)$
		and $M_2=D_P(s+r)$. The map
		\begin{flalign*}
			[\alpha_1\wedge\alpha_2]\longmapsto u,\qquad
			(s+r)[\alpha_1\wedge\alpha_2]\longmapsto z/d
		\end{flalign*}
		identifies \eqref{co:formula} with the scalar cyclic span of $u$
		after extension to $R=\mathbb{C}(\tau)[s]$. Let $S$ denote the action of $s$ on
		$\mathbb{C}[s]u=\mathbb{C} u\oplus\mathbb{C} z$. For any scalars
		$A,C$ the functional $\ell(u)=C$, $\ell(z)=d A$ satisfies
		\begin{flalign*}
			\ell\big((wI-S)^{-1}u\big)
			= \frac{A}{(w+r)^2}+\frac{C}{w+r}.
		\end{flalign*}
	\end{corollary}
	\begin{proof}
		Both cyclic modules have annihilator $((s+r)^2)$ by
		Proposition~\ref{co:quot} and the proof of Theorem~\ref{lc:double}.
		Since $(S+rI)^2=0$,
		\begin{flalign*}
			(wI-S)^{-1}=(w+r)^{-1}I+(w+r)^{-2}(S+rI).
		\end{flalign*}
		Application to $u$, followed by $\ell$, proves the identity. In particular one can use
		the two Laurent coefficients at $-r$ of a reduced pairing, obtained
		by multiplying the pairing by $w+1$. A simple denominator at
		$-1$ removed in this way is accounted for by the factor $s+1$ in
		$b_{F,0}=(s+1)\widetilde b_{F,0}$.
	\end{proof}

	\section{Boundary residues for a plane curve with multiplicities}
	\label{sec:planegysin}

	In this section $F$ is homogeneous of degree $d\ge3$ in three
	variables. We allow arbitrary positive multiplicities on its
	projective curve. In this section $V(F)$ denotes the projective
	divisor, with its multiplicities. Put $U=\mathbb{P}^2\setminus V(F)$, $r=3/d$,
	$\Omega=\mathrm{d}x_1\wedge\mathrm{d}x_2\wedge\mathrm{d}x_3$ and
	$E=\sum_i x_i\partial_{x_i}$. We will use the radial form
	$\omega=F^{-r}\iota_E\Omega$. The argument also applies to
	\begin{flalign*}
		\omega_A=F^{-\alpha}A\,\iota_E\Omega,\qquad
		\deg A=l,\qquad 0\le l\le d-3,\qquad
		\alpha=\frac{3+l}{d}\le1
	\end{flalign*}
	with $A$ homogeneous. The radial form is the choice $A=1$.
	The contraction is horizontal and the full expression has
	degree zero, so it defines a twisted two-form on $U$. On an
	affine chart with equation $g$ the differential on coefficients
	of the symbol $g^s$ is $\mathrm{d}_y+s\,\mathrm{d}\log g\wedge$.
	At $s=-\alpha$ we use the regular singular comparison
	\cite{ColDel} to interpret its classes in local system cohomology.

	\subsection{A primitive of the homogeneous Bernstein identity}

	\begin{lemma}\label{hom:primitive}
		Use a projective chart $x=t v(y)$ with $g=F(v(y))$,
		$A_0=A(v(y))$, $dy=\mathrm{d}y_1\wedge\mathrm{d}y_2$ and
		$\Omega=c\,t^2\mathrm{d}t\wedge dy$ for a nonzero constant $c$.
		There are a two-form $g^s\xi(s)$ and a one-form $g^s\psi(s)$
		whose coefficients belong to $\mathcal{D}_y[s]g^{s+1}$ with polynomial
		differential operators on the whole affine chart, satisfying
		\begin{equation}\label{hom:localid}
			\mathrm{d}_y(g^s\psi(s))
			=b_F(s)c A_0 g^s dy-d(s+\alpha)g^s\xi(s).
		\end{equation}
		The forms $g^{-\alpha}\psi(-\alpha)$ glue on $U$ to a twisted
		rational one-form $\eta$ with
		\begin{equation}\label{hom:globalid}
			\mathrm{d}\eta=b_F(-\alpha)\omega_A .
		\end{equation}
	\end{lemma}

	\begin{proof}
		Take a polynomial differential operator $P(s)$ such that
		$b_F(s)F^s=P(s)F^{s+1}$, using Proposition~\ref{glob:upper}.
		Multiply by $A\Omega$. At each application of a derivative use
		\begin{flalign*}
			a\partial_i u\,\Omega
			=\mathrm{d}\big(au\,\iota_{\partial_i}\Omega\big)
			-(\partial_i a)u\,\Omega .
		\end{flalign*}
		Moving all derivatives away from $F^{s+1}$ gives
		\begin{flalign*}
			\mathrm{d}\Xi=\big(b_F(s)A-F C(x,s)\big)F^s\Omega,
			\qquad C(x,s)\in\mathbb{C}[x,s] .
		\end{flalign*}
		Every coefficient of $\Xi$ belongs to $\mathcal{D}_x[s]F^{s+1}$.
		Give $x_i$ and $\mathrm{d}x_i$ degree one, $F^{-1}$ degree $-d$
		and omit the common degree $ds$ of the symbol. The differential
		preserves degree, also on terms containing the logarithmic
		derivative of $F$. Retain the component of degree $3+l$.
		Since $l<d$, the term containing $F C$ disappears. The coefficient
		condition persists because $\mathcal{D}_x[s]F^{s+1}$ is graded, as one
		sees by writing the operators as sums of monomials.

		In the chart the retained two-form has the expression
		\begin{flalign*}
			\Xi=t^{3+l+ds}g^s
			\left(\xi(s)-\frac{\mathrm{d}t}{t}\wedge\psi(s)\right).
		\end{flalign*}
		For example, in $x=t(1,y_1,y_2)$ the change of variables gives
		\begin{flalign*}
			F^{s+1}=t^{d(s+1)}g^{s+1},\qquad
			\partial_{x_1}=t^{-1}\left(t\partial_t-\sum_i y_i\partial_{y_i}\right),
			\qquad \partial_{x_{i+1}}=t^{-1}\partial_{y_i}.
		\end{flalign*}
		The operator $t\partial_t$ acts on $t^{j+ds}$ by $j+ds$.
		Thus both angular forms have coefficients in $\mathcal{D}_y[s]g^{s+1}$.
		A linear change of coordinates gives the same conclusion on any
		such chart. Comparing the coefficients of
		$t^{3+l+ds}\mathrm{d}t/t$ in the identity for $\mathrm{d}\Xi$ yields
		\eqref{hom:localid}, since $3+l+ds=d(s+\alpha)$.
		At $s=-\alpha$ the form $-\iota_E\Xi$ is horizontal of degree
		zero. Its chart expressions $g^{-\alpha}\psi(-\alpha)$ therefore
		glue, and \eqref{hom:localid} gives \eqref{hom:globalid}.
	\end{proof}

	\subsection{Residues on the cyclic cover}

	Let $\overline Y$ be the normalization of the hypersurface
	$Z^d=F(x_1,x_2,x_3)$ in $\mathbb{P}^3$ and write
	\begin{flalign*}
		\pi:Y\xrightarrow{\rho}\overline Y
		\xrightarrow{p}\mathbb{P}^2
	\end{flalign*}
	for the composite of a projective resolution and the projection.
	Choose $\rho$ to be an isomorphism on $p^{-1}(U)$ and to make
	$D=(\pi^{-1}V(F))_{\mathrm{red}}$ a simple normal crossings divisor. The cover over $U$ is
	finite and unramified, and it trivializes the twist of $\omega_A$. We work componentwise
	if the cover is disconnected. Write $D=\sum_i D_i$, $D_i^\circ=D_i\setminus\bigcup_{j\ne
	i}D_j$ and $N_i=\operatorname{ord}_{D_i}\pi^*V(F)$, retaining multiplicities in the
	pullback. The pullback of the twist is trivialized by
	$g^{-\alpha}=Z^{-(3+l)}$ in an affine frame. We normalize
	cohomological residue by integration over a positive normal
	circle divided by $2\pi\mathrm{i}$.

	\begin{lemma}\label{plane:neg}
		On each connected component of $Y$, the classes of the curves
		contracted by $\pi$ are linearly independent in $H^2(Y,\mathbb{C})$.
		The map $H^1(Y,\mathbb{C})\to H^3(Y,\mathbb{C})$ given by cup product with
		$L=\pi^*c_1(\mathcal{O}_{\mathbb{P}^2}(1))$ is injective.
	\end{lemma}
	\begin{proof}
		Work on one component, on which $L^2=\deg(\pi)>0$, with the
		degree taken on that component. Taking a real or imaginary part
		of a nonzero relation, and changing its sign if needed, gives
		$[A]=[B]$ for effective real divisors with disjoint sets of
		irreducible components, supported on contracted curves, with
		$A\ne0$. For an ample class $H'$,
		\begin{flalign*}
			H'\cdot A>0,\qquad L\cdot A=0,\qquad A^2=A\cdot B\ge0 .
		\end{flalign*}
		This contradicts the Hodge index theorem, since the intersection
		form is negative definite on $L^\perp$ in the real space of
		divisor classes.
		For the second assertion the two Hodge types in $H^1$ map into
		different types in $H^3$. For $0\ne\gamma\in H^{1,0}(Y)$ we have
		\begin{flalign*}
			\mathrm{i}\int_Y\gamma\wedge\overline\gamma
			\wedge\pi^*\omega_{\mathrm{FS}}>0,
		\end{flalign*}
		where $\omega_{\mathrm{FS}}$ represents the hyperplane class.
		Indeed, the integrand is nonnegative and positive where
		$\gamma\ne0$ and $\pi$ is unramified. This open set is nonempty
		since $\pi$ is generically finite. Hence $L\smile\gamma\ne0$.
		Complex conjugation proves injectivity on $H^{0,1}(Y)$.
	\end{proof}

	\begin{theorem}\label{plane:gysin}
		If $\operatorname{ord}_{-\alpha}b_F\le1$, then for every such resolution and every boundary component,
		\begin{flalign*}
			\operatorname{res}_{D_i}[\pi^*\omega_A]=0
			\quad\text{in }H^1(D_i^\circ,\mathbb{C}).
		\end{flalign*}
		Moreover, for every $P\in V(F)$ the local class $[\omega_A]|_{U(P)}$ vanishes, where
		$U(P)$ is the complement in a sufficiently small ball with the indicated twist.
		In particular, a nonzero boundary residue or local class of $\omega$ forces $(s+r)^2\mid b_F(s)$.
	\end{theorem}

	\begin{proof}
		Apply Lemma~\ref{hom:primitive}. If $b_F(-\alpha)\ne0$, the assertion follows from
		\eqref{hom:globalid}. Suppose therefore that $b_F$ has a simple root at $-\alpha$ and set
		$C=b_F'(-\alpha)\ne0$. The form $\eta$ of that lemma satisfies
		$\mathrm{d}\eta=b_F(-\alpha)\omega_A=0$ on $U$.
		Set $D_s=\mathrm{d}_y+s\,\mathrm{d}\log g\wedge$. Differentiating
		\begin{flalign*}
			D_s\psi=b_F(s)cA_0dy-d(s+\alpha)\xi,\qquad
			\partial_s(D_s\psi)=D_s\psi'+\mathrm{d}\log g\wedge\psi
		\end{flalign*}
		and multiplying the value at $s=-\alpha$ by $g^{-\alpha}$ gives
		\begin{equation}\label{plane:variation}
			\mathrm{d}\log g\wedge\eta+
			\mathrm{d}(g^{-\alpha}\psi'(-\alpha))
			= C\omega_A-d\,g^{-\alpha}\xi(-\alpha).
		\end{equation}
		Here $d$ before the last term is the degree of $F$. The coefficients of
		$g^{-\alpha}\xi(-\alpha)$ are polynomial differential operators applied to $g^{1-\alpha}$.
		Transposition on the whole affine chart by Lemma~\ref{pre:transpose} gives
		\begin{equation}\label{plane:holomorphic}
			g^{-\alpha}\xi(-\alpha)=
			b(y)g^{1-\alpha}dy+\mathrm{d}\theta
		\end{equation}
		for a polynomial $b(y)$ and a twisted meromorphic form $\theta$. The pullback of the first
		term extends holomorphically over the inverse image of the chart, since $g^{1-\alpha}$
		pulls back to $Z^{d-3-l}$ in its local trivialization.

		We first prove that the class of $\pi^*\eta$ extends to $H^1(Y)$. By
		Lemma~\ref{hom:primitive}, the coefficients of $g^s\psi(s)$ belong to
		$\mathcal{D}_y[s]g^{s+1}$. Near a smooth point of a reduced component of multiplicity $a$,
		choose coordinates $(u,v)$ with $g=u^a$, absorbing a unit. Before pullback the
		coefficients of $\eta$ are sums of holomorphic multiples of derivatives of
		$u^{a(1-\alpha)}$.
		Write $\lambda=a(1-\alpha)\ge0$. Every term contributing to
		a residue has the form
		\begin{flalign*}
			h_j(v)(\lambda)_{\underline k}\,u^{\lambda-k+j}\mathrm{d}u,
			\qquad j,k\ge0.
		\end{flalign*}
		If $\lambda$ is integral, then $(\lambda)_{\underline k}=0$ for
		$k>\lambda$, so every nonzero term is holomorphic. If it is nonintegral, the possible
		normal exponents in the coefficient of $\mathrm{d}u$ differ from $a(1-\alpha)$ by
		integers. None equals $-1$. In the ramification coordinate $u=x^e$ the exponent $p$ of $u$
		in $u^p\mathrm{d}u$ becomes $e(p+1)-1$, still different from $-1$. Thus the residue of
		$\pi^*\eta$ vanishes on every component dominating a curve.

		Put $Y^\circ=Y\setminus\bigcup_{i\ne j}(D_i\cap D_j)$.
		The Gysin sequence gives
		\begin{flalign*}
			H^1(Y^\circ)\to H^1(Y\setminus D)
			\xrightarrow{\operatorname{res}}\bigoplus_i H^0(D_i^\circ)
			\xrightarrow{\sum i_*} H^2(Y^\circ).
		\end{flalign*}
		Excision gives $H^j(Y,Y^\circ)=0$ for $j<4$. Thus restriction
		is an isomorphism for $j=1,2$ and injective for $j=3$.
		Writing $\lambda_i=\operatorname{res}_{D_i}[\pi^*\eta]$, exactness
		and the preceding local calculation give
		\begin{flalign*}
			0=\sum_i\lambda_i[D_i]=
			\sum_{\dim\pi(D_i)=0}\lambda_i[D_i]\quad\text{in }H^2(Y).
		\end{flalign*}
		By Lemma~\ref{plane:neg}, all $\lambda_i$ vanish. Exactness now
		gives $v\in H^1(Y)$ restricting to $[\pi^*\eta]$.

		For each $D_i$ choose one affine chart containing its image except possibly for finitely
		many points of the image curve. Taking the residue of \eqref{plane:variation} after
		pullback and using \eqref{plane:holomorphic} yields
		\begin{equation}\label{plane:restriction}
			N_i v|_{D_i^\circ}= C\operatorname{res}_{D_i}[\pi^*\omega_A].
		\end{equation}
		Indeed, where $g\circ\pi=u x^{N_i}$ and $D_i=(x=0)$, take a
		smooth representative $\eta_0$ of $v$. Then
		\begin{flalign*}
			\operatorname{Res}_{D_i}\big[(\mathrm{d}\log u+N_i\mathrm{d}\log x)\wedge\eta_0\big]
			=\left(\frac{1}{2\pi\mathrm{i}}
			\int_{|x|=\epsilon}N_i\mathrm{d}\log x\right)v|_{D_i^\circ}
			=N_i v|_{D_i^\circ}.
		\end{flalign*}
		In this formula the smooth terms have zero limiting residue, and
		on the punctured neighborhood $\eta_0-\pi^*\eta$ is exact. The calculation on the chosen
		chart gives the equality on all of $D_i^\circ$, since deleting finitely many points of a
		smooth curve induces an injection on $H^1$.

		The next part of the Gysin sequence is
		\begin{flalign*}
			H^2(Y\setminus D)\xrightarrow{\operatorname{res}}
			\bigoplus_i H^1(D_i^\circ)
			\xrightarrow{\sum i_*}H^3(Y^\circ).
		\end{flalign*}
		By \eqref{plane:restriction}, the projection formula and injectivity on $H^3$, we obtain in $H^3(Y)$
		\begin{flalign*}
			0=\sum_i N_i [D_i]\smile v
			= d\,\pi^*c_1(\mathcal{O}_{\mathbb{P}^2}(1))\smile v .
		\end{flalign*}
		Lemma~\ref{plane:neg} gives $v=0$. As $C\ne0$,
		\eqref{plane:restriction} proves the asserted vanishing of every residue.
		Finally, on a ball about any $P$, the holomorphic two-form in the pullback of
		\eqref{plane:holomorphic} has zero class in the limit over inverse images of smaller
		balls. Indeed, the fiber of $\pi$ has complex dimension at most one, so the form restricts
		to zero on every stratum of the fiber. Denote the extended two-form by $\zeta$.
		Integration on a
		triangulation compatible with the fiber, followed by proper
		base change, gives
		\begin{flalign*}
			\varinjlim_{V\ni P}H^2(\pi^{-1}V,\mathbb{C})
			\simeq H^2(\pi^{-1}(P),\mathbb{C}),\qquad [\zeta]\longmapsto0 .
		\end{flalign*}
		On the inverse image of the local complement, \eqref{plane:variation} now gives
		$C[\pi^*\omega_A]=0$ since $v=0$. On the unramified cover of $U(P)$, transfer gives
		\begin{flalign*}
			0=\operatorname{Tr}_\pi \pi^*[\omega_A]=d[\omega_A]
			\quad\text{in }H^2(U(P),L_\alpha),
		\end{flalign*}
		where $L_\alpha$ is the local system of the displayed twist.
		The fiberwise sum in the trace includes all $d$ sheets even if
		the cover is disconnected.
	\end{proof}

	\section{Projective curves with arbitrary component multiplicities}
	\label{sec:smoothcancel}
	Let $n=3$, let $F$ be homogeneous of degree $d$ and now write
	$H=V_{\mathbb{P}}(F)_{\mathrm{red}}$. A multiplicity is always taken in
	the divisor of $F$. Fix an embedded resolution
	$\pi:S\to\mathbb{P}^2$ by point blowups over the singularities of
	$H$, and write $E_i$ for all components of the reduced total
	transform. Set
	\begin{flalign*}
		\pi^*\operatorname{div}_{\mathbb{P}}(F)=\sum_i N_i E_i,\qquad
		K_{S/\mathbb{P}^2}=\sum_i(\nu_i-1)E_i,
	\end{flalign*}
	\begin{flalign*}
		\rho_i=\frac{\nu_i}{N_i},\qquad
		M_i=q^{\nu_i}T^{N_i},\qquad X_i=\frac{M_i}{1-M_i}.
	\end{flalign*}
	Each point of $E_i\cap E_j$ contributes one edge between $i$ and
	$j$. Sums over edges or neighbors count these points with their
	multiplicities in the graph. Write $t_i$ for the number of
	incident edges, $g_i$ for the genus of $E_i$, and
	$E_i^\circ$ for the complement of the other components in $E_i$.

	The ordinary series is the surface expansion of
	\cite[Lemma 2.12]{LinBV}. In their semisimple setting,
	\cite[Proposition 5.2 and Remark 5.16, (5.10)]{LinBV} give
	the ordinary and topological expressions, respectively.
	We keep the covers at the vertices and edges of this graph.

	\subsection{The cyclic covers on the projective resolution}
	Set $h_i=\gcd(d,N_i)$ and $h_{ij}=\gcd(d,N_i,N_j)$.
	On $E_i^\circ$ the cover $\widetilde E_i^\circ$ is defined by
	$z^{h_i}=u^{-1}$, where $F$ in the radial line bundle over $S$
	has expression $r^dx^{N_i}u$ and $x=0$ defines $E_i$.
	Under changes of radial and normal frames the unit changes by a
	product of $d$-th and $N_i$-th powers. Dividing both exponents
	by $h_i$ gives the transition functions for $z$.
	Explicitly, if $r'=\lambda r$, $x'=\mu x$, the coordinate on
	the cover changes by
	\begin{flalign*}
		z'=\lambda^{d/h_i}\mu^{N_i/h_i} z,\qquad
		(z')^{h_i}=\lambda^d\mu^{N_i}u^{-1}.
	\end{flalign*}
	The action is multiplication by $\mu_{h_i}$. Here $M_F$ again
	denotes the fiber $\{F=1\}$ with scalar $\mu_d$-action.

	\begin{proposition}\label{sc:formula}
		With $a=q^3T^d$ the monodromic zeta function at the vertex is
		\begin{equation}\label{sc:resolution}
			\begin{aligned}
				Z^{\widehat{\mu}}_{F,0}
				=\frac a{1-a}\bigg(&[M_F]+(\mathbb{L}-1)
				\sum_i[\widetilde E_i^\circ]X_i\\
				&+(\mathbb{L}-1)^2\sum_{\{i,j\}\ {\mathrm{edge}}}
				[\mu_{h_{ij}}] X_i X_j\bigg).
			\end{aligned}
		\end{equation}
		Its naive counterpart is $(\mathbb{L}-1)P_1 Z^{\widehat{\mu}}_{F,0}$,
		and the topological function is
		\begin{equation}\label{sc:top}
			Z^{\mathrm{top}}_{F,0}(s)=\frac1{3+ds}\left(
			\chi_c(U)+\sum_i\frac{2-2g_i-t_i}{\nu_i+N_i s}
			+\sum_{\{i,j\}\ {\mathrm{edge}}}
			\frac1{(\nu_i+N_i s)(\nu_j+N_j s)}
			\right).
		\end{equation}
	\end{proposition}
	\begin{proof}
		Apply \eqref{pre:mono} on the homogeneous resolution of
		Section~\ref{sec:bv}. Every stratum over the vertex lies on
		the zero section. On $U$ its cover is $M_F$. On $E_i^\circ$ it is
		the cover just defined and on an intersection point it is a
		$\mu_{h_{ij}}$-torsor with the regular action. The powers of
		$\mathbb{L}-1$ count the further components through the stratum.
		This proves \eqref{sc:resolution}. The ordinary identity is
		\eqref{bv:ordinary}, or equivalently Lemma~\ref{mo:quot}.
		For \eqref{sc:top} use the expansion in
		\cite[(5.10)]{LinBV} with
		$\chi_c(E_i^\circ)=2-2g_i-t_i$, counting each intersection
		point once. The expansion holds on any such resolution by
		\eqref{ge:radial}.
	\end{proof}

	\subsection{Cancellation at a rational component}
	Call a component eligible for the following calculation if
	\begin{equation}\label{sc:eligible}
		g_i=0,\qquad t_i\le2,\qquad
		E_i\ \text{is exceptional or}\ \rho_i=3/d .
	\end{equation}
	The last alternative includes a strict component of multiplicity
	$d/3$. Put $\ell_i=\deg(\pi_*E_i)$, zero for an exceptional curve,
	and $\kappa_i=-E_i^2$, as in \cite[Notation 5.4]{LinBV}.
	For the ordinary contribution of a bivalent exceptional curve
	the cancellation is \cite[(5.5)]{LinBV}. We need the following
	version with cyclic covers, also for a univalent curve or a
	strict transform satisfying \eqref{sc:eligible}.

	\begin{lemma}\label{sc:cancel}
		For a component satisfying \eqref{sc:eligible}, $t_i$ is one or two
		and $b_i=\kappa_i+3\ell_i$ is a positive integer. Inside the
		parentheses in \eqref{sc:resolution}, the sum of the terms
		containing $X_i$ is
		\begin{align*}
			t_i=1:\quad&
			(\mathbb{L}-1)\mathbb{L}[\mu_{h_i}]
			\frac{\sum_{l=1}^{b_i} M_i^l}{1-M_j},\\
			t_i=2:\quad&
			(\mathbb{L}-1)^2[\mu_{h_{ij}}]
			\frac{\sum_{l=1}^{b_i} M_i^l}{(1-M_j)(1-M_k)} .
		\end{align*}
		Here $j$ or $j,k$ denote the neighbors, with $j=k$ allowed when
		they meet $E_i$ at different points.
	\end{lemma}
	\begin{proof}
		For a bivalent exceptional curve use
		\cite[Lemma 5.5(b)(2)]{LinBV}. For the other curves let $H_0$
		denote the pullback of the class of a line. Intersect
		$\sum N_jE_j=dH_0$ with $E_i$ and apply adjunction
		$(K_S+E_i)E_i=2g_i-2$ to $K_S=-3H_0+\sum_j(\nu_j-1)E_j$.
		Using $H_0E_i=\ell_i$ gives in all cases
		\begin{equation}\label{sc:intersection}
			\sum_{j\sim i}N_j=d\ell_i+\kappa_i N_i,\qquad
			\sum_{j\sim i}\nu_j=3\ell_i+\kappa_i\nu_i+2g_i-2+t_i .
		\end{equation}
		For an exceptional curve $\ell_i=0$. For an eligible strict curve
		$\nu_i=1$, $d=3N_i$. Consequently
		\begin{flalign*}
			\sum_{j\sim i}N_j=b_i N_i,\qquad
			\sum_{j\sim i}\nu_j=b_i\nu_i+t_i-2,\qquad
			\prod_{j\sim i} M_j=\mathbb{L}^{2-t_i}M_i^{b_i}.
		\end{flalign*}
		The first two identities exclude $t_i=0$, and then $b_i>0$.

		For $t_i=1$ the punctured curve is an affine line, hence its cyclic
		cover is trivial with regular permutation of the sheets. Also
		$h_{ij}=h_i$ since $N_j=b_i N_i$. The terms under consideration are
		\begin{flalign*}
			(\mathbb{L}-1)[\mu_{h_i}]X_i
			\big(\mathbb{L}+(\mathbb{L}-1)X_j\big).
		\end{flalign*}
		Using $M_j=\mathbb{L} M_i^{b_i}$ gives
		\begin{flalign*}
			X_i(\mathbb{L}+(\mathbb{L}-1)X_j)
			=\frac{M_i(\mathbb{L}-M_j)}{(1-M_i)(1-M_j)}
			=\frac{\mathbb{L}\sum_{l=1}^{b_i}M_i^l}{1-M_j}.
		\end{flalign*}

		For $t_i=2$ one has $h_{ij}=h_{ik}$. On
		$E_i^\circ\simeq\mathbb{G}_m$ the cyclic cover has equation
		$z^{h_i}=c y^l$ for a coordinate $y$, a constant $c\ne0$, and
		$l\equiv -N_j\pmod {h_i}$ if $y=0$ denotes the intersection
		with $E_j$. Indeed the two line bundles in the definition of the
		cover are trivial on the punctured line. Near the missing point the
		unit after extracting $r^d x^{N_i}$ has order $N_j$, up to changes
		by multiples of $d$ and $N_i$ from the frames.
		A unimodular change of torus coordinates gives $h_{ij}$ sheets
		of a free punctured line. The action on the sheets is the regular
		one, and that on the line disappears by the affine lift relation.
		In particular
		$[\widetilde E_i^\circ]=(\mathbb{L}-1)[\mu_{\gcd(h_i,l)}]
		=(\mathbb{L}-1)[\mu_{h_{ij}}]$.
		Thus the terms sum to
		\begin{flalign*}
			(\mathbb{L}-1)^2[\mu_{h_{ij}}]X_i(1+X_j+X_k).
		\end{flalign*}
		Now use the scalar identity in \cite[(5.5)]{LinBV}, with
		$M_jM_k=M_i^{b_i}$ in place of $M_i^{\kappa_i}$. It multiplies
		the common class $[\mu_{h_{ij}}]$ by the indicated expression
		and gives the second formula.
	\end{proof}

	In the setting of \cite[Theorem F]{LinBV}, their Lemma~5.6
	excludes adjacent components of ratio $3/d$ on their resolution.
	No such exclusion is made in the following bound.

	\begin{proposition}[Simultaneous projection to the remaining slopes]
		\label{sc:bounds}
		For each angular ratio $\beta$ define
		\begin{flalign*}
			p(\beta)=
			\begin{cases}
				2&\text{if some edge has both ends of ratio }\beta,\\
				1&\text{if no such edge exists and a component of ratio }\beta
				\text{ is ineligible},\\
				0&\text{otherwise}.
			\end{cases}
		\end{flalign*}
		If $m_\beta$ is a common multiple of the $N_i$ of ratio $\beta$,
		a simultaneous denominator in both rings is
		\begin{equation}\label{sc:boundformula}
			(1-q^3T^d)\prod_{\beta}
			(1-q^{m_\beta\beta}T^{m_\beta})^{p(\beta)}.
		\end{equation}
		In particular, if all components of ratio $3/d$ are rational with
		at most two boundary points and no two meet, only the radial factor
		is needed at that slope.
	\end{proposition}
	\begin{proof}
		Work first with the expression in parentheses in
		\eqref{sc:resolution}. Replace the classes $[M_F]$, the covers
		not evaluated in Lemma~\ref{sc:cancel}, and the $[\mu_h]$ by basis
		symbols in a free module over $\mathbb{Z}[q,q^{-1},T]$, using
		$\mathbb{L}=q^{-1}$ and the same symbol for each occurrence of a
		given $[\mu_h]$. The lemma holds coefficientwise in this module.
		For $p(\beta)=0$ the incident term groups at all vertices of that
		ratio are disjoint, as none of the vertices are adjacent. The lemma
		removes all factors of that ratio. For $p(\beta)=1$ or $2$, each
		original term has at most that many factors of this ratio and each
		such factor divides $1-q^{m_\beta\beta}T^{m_\beta}$.

		The Laurent polynomial ring just used is a unique factorization
		domain. Two binomials of different ratios have no common irreducible
		factor. Indeed their roots over an algebraic closure of
		$\mathbb{Q}(q)$ have different $q$-valuations and their constant
		terms are one. Let $B_\beta=1-q^{m_\beta\beta}T^{m_\beta}$ and
		$D=\prod_\beta B_\beta^2$. For each basis coefficient $A/D$ the
		separate presentations give
		\begin{flalign*}
			B_\beta^{2-p(\beta)}\mid A\quad\text{for all }\beta,\qquad
			\prod_\beta B_\beta^{2-p(\beta)}\mid A .
		\end{flalign*}
		Indeed, when $p(\beta)=0$ the replacement can introduce a repeated
		neighbor denominator but never more than two copies. In the other
		cases the original terms already have the asserted bounds.
		The last divisibility uses unique factorization in the scalar ring.
		Evaluating the basis symbols in the Grothendieck ring and restoring
		the radial factor proves \eqref{sc:boundformula}, with no cancellation
		by a class of a variety. Apply Lemma~\ref{mo:quot} for the naive case.
	\end{proof}

	\section{Bernstein multiplicities on a plane resolution}
	\label{sec:plane}
	We keep the notation of Section~\ref{sec:smoothcancel}.
	In the argument of this section the reduced projective curve need
	not have weighted homogeneous singularities. Blow up each singular
	point of the reduced support, including each node, and continue only at
	points where simple normal crossings have not yet been obtained.
	No center after the first step is disjoint from the strict transform,
	because the exceptional divisor alone already has simple normal crossings.
	A component is called a rupture component if it is exceptional and
	$t_i\ge3$. For a minimal embedded resolution, the ordinary poles are
	the strict and rupture ratios, with sign reversed
	\cite[Theorem 4.3]{PlaneVeys}, \cite[Theorem 2.10]{LinBV}.
	For the corresponding Bernstein roots we use Loeser
	\cite{PlaneLoe} and the multiplicity theorem of Blanco
	\cite[Theorem 8.2 and Corollary D]{PlaneBl}, as in
	\cite[Section 5.1]{LinBV}. The additional issue here is the
	multiplicity contributed by the zero section at the same ratio.
	For this we need the following inequalities in both orientations,
	including the edges incident to strict transforms.

	\begin{lemma}\label{pg:edges}
		All the ratios $\rho_i$ are at most one. For each oriented edge
		from $E_i$ to $E_j$,
		\begin{flalign*}
			\nu_j-\rho_i N_j<1 .
		\end{flalign*}
	\end{lemma}
	\begin{proof}
		At a blowup center let $m$ be the multiplicity of the strict transform
		with all original multiplicities, and let $a=0,1,2$ be the number
		of exceptional curves through that center. For the new curve $B$,
		\begin{flalign*}
			N_B=m+\sum_{i=1}^a N_i,\qquad
			\nu_B=2-a+\sum_{i=1}^a\nu_i .
		\end{flalign*}
		At the first center $m\ge2$, and later $m\ge1$. Thus $N_B\ge\nu_B$
		by induction. The corresponding assertion on a strict component is
		$N_i\ge1$.

		At any stage, for each exceptional curve $E_i$ through a point of
		strict multiplicity $m$ one has $N_i\ge(\nu_i-1)m$.
		Indeed, if $H$ is the strict equation at the center, write
		$H=H_m+H_{m+1}+\cdots$ in homogeneous parts. In either chart,
		after exchanging the variables if necessary, one has
		\begin{flalign*}
			u^{-m}H(u,uv)=H_m(1,v)+uG(u,v),\qquad
			m_{(0,v_0)}(u^{-m}H)\le\operatorname{ord}_{v_0} H_m(1,v)\le m.
		\end{flalign*}
		Thus if $m'$ is the new strict multiplicity,
		\begin{flalign*}
			N_B\ge m\Big(1+\sum_{i=1}^a(\nu_i-1)\Big)
			=m(\nu_B-1)\ge m'(\nu_B-1).
		\end{flalign*}
		This also gives the initial step $a=0$.
		For a fixed strict branch of multiplicity $M$ in the divisor, the
		first multiplicity at its singular point of the reduced support
		is strictly larger than $M$. At every subsequent center on that
		branch the strict multiplicity is at least $M$. The same induction,
		retaining the strict inequality from a predecessor on the branch,
		shows $N_i>(\nu_i-1)M$ for every exceptional component meeting
		the final branch. This proves the stated inequality from a strict
		component towards an exceptional neighbor. The reverse orientation
		uses $\nu_j=1$ for a strict component. Two strict branches also
		satisfy the inequality.

		For adjacent exceptional curves it suffices to check each new edge
		when it is created. With one predecessor $E_i$ we have
		\begin{flalign*}
			\nu_B-\rho_iN_B=1-\rho_i m<1,\qquad
			N_B(\nu_i-\rho_B N_i)=\nu_i m-N_i\le m<N_B.
		\end{flalign*}
		With predecessors $E_i,E_j$, the old edge satisfies the assertion
		in both orientations. Hence
		\begin{align*}
			\nu_B-\rho_iN_B&=\nu_j-\rho_i N_j-\rho_i m<1,\\
			N_B(\nu_i-\rho_B N_i)&=
			N_j(\nu_i-\rho_jN_i)+\nu_i m
			<N_j+N_i+m=N_B .
		\end{align*}
		Interchanging $i$ and $j$ gives the other two inequalities.
	\end{proof}

	\begin{lemma}[A residue on a punctured curve]\label{pg:vector}
		Let $C$ be a smooth projective connected curve and $C^\circ=C\setminus B$
		for a finite set $B$. Let $\Theta$ be a nowhere zero holomorphic
		one-form on $C^\circ$ with finite scalar monodromy. At each $p\in B$
		assume a local expression
		\begin{flalign*}
			\Theta=z^{\delta_p-1}u(z)\,\mathrm{d}z,\qquad
			\delta_p\in\mathbb{Q},\quad \delta_p<1,\quad u(0)\ne0,
		\end{flalign*}
		where $u$ is holomorphic. If its pullback to a finite unramified
		cover trivializing the character is exact, then $C$ is rational and
		$1\le |B|\le2$.
	\end{lemma}
	\begin{proof}
		Pass to a connected Galois refinement and project a primitive to
		the character of $\Theta$ by finite averaging. Call the resulting
		primitive $K$. If $B$ is empty, $K$ is holomorphic on a compact
		curve and constant, which is impossible. Otherwise the vector field
		$V$ defined by $\Theta(V)=K$ descends to $C^\circ$.
		To check its extension, expand $u(z)=\sum_{j\ge0}u_jz^j$.
		A term with $\delta_p+j=0$ would give a nonzero period unless
		$u_j=0$. Exactness therefore gives
		\begin{flalign*}
			K=C_p+\sum_{\delta_p+j\ne0}\frac{u_j}{\delta_p+j}z^{\delta_p+j}.
		\end{flalign*}
		For a nontrivial local character the constant $C_p$ vanishes.
		For a trivial character its quotient by the coefficient of $\Theta$
		has order $1-\delta_p\ge1$. Each term of the series divided by
		that coefficient has order at least one. Thus $V$ extends and has a
		zero at every point of $B$. It cannot be identically zero since
		$\mathrm{d}K=\Theta$. The degree of the tangent bundle is $2-2g(C)$,
		so
		\begin{flalign*}
			1\le |B|\le\deg\operatorname{div}(V)=2-2g(C).
		\end{flalign*}
		This implies $g(C)=0$ and $|B|\le2$.
	\end{proof}

	\begin{lemma}\label{pg:res}
		Let $\rho=\rho_i$. If $E_i$ is exceptional over a chart with
		equation $g$, the residue of $\pi^*(g^{-\rho}\mathrm{d}y_1\wedge
		\mathrm{d}y_2)$ on $E_i^\circ$ satisfies the local hypotheses of
		Lemma~\ref{pg:vector}. The same assertion holds for a strict
		component of ratio $r=3/d$, with $\omega$ of
		Section~\ref{sec:planegysin} in place of the affine form.
	\end{lemma}
	\begin{proof}
		At an intersection choose $E_i=(x=0)$ and $E_j=(y=0)$.
		Writing $g\circ\pi=u x^{N_i}y^{N_j}$ and the Jacobian as
		$v x^{\nu_i-1}y^{\nu_j-1}$ gives
		\begin{align*}
			\pi^*(g^{-\rho}\mathrm{d}y_1\wedge\mathrm{d}y_2)
			&=u^{-\rho}v x^{\nu_i-\rho N_i}y^{\nu_j-\rho N_j}
			\,\mathrm{d}\log x\wedge\mathrm{d}\log y,\\
			\operatorname{Res}_{E_i}\pi^*(g^{-\rho}\mathrm{d}y_1\wedge\mathrm{d}y_2)
			&=u(0,y)^{-\rho}v(0,y)y^{\nu_j-\rho N_j-1}\mathrm{d}y .
		\end{align*}
		The coefficient off the intersections is a unit. The character
		has order dividing the denominator of $\rho$, and
		$\nu_j-\rho N_j<1$ by Lemma~\ref{pg:edges}. For a strict component
		the expression $F^{-r}\iota_E\Omega$ has degree $3-dr=0$ and is
		horizontal. Its restrictions give the same calculation on all
		projective charts, so the local residues glue.
	\end{proof}

	\begin{proposition}\label{pg:single}
		For each ratio $\rho$ that occurs on a strict transform or on a
		rupture component, $b_{\mathrm{pr}}(-\rho)=0$. If one such component of
		ratio $r=3/d$ has positive genus or at least three boundary points,
		then $\operatorname{ord}_{-r} b_F\ge2$.
	\end{proposition}
	\begin{proof}
		For a strict transform use \cite[Remark 2.2(a)--(e)]{LinBV}
		at a smooth point. For a rupture component over $P$ use
		\cite[Theorem 2.10]{LinBV} and
		\cite[Proposition C]{PlaneBl} for a local equation $g_P$.
		Indeed the blowups over a nonnodal plane germ are those of its
		minimal embedded resolution. The additional blowup of a node
		creates a component of valency two and no rupture component.
		Thus $b_{g_P,P}(-\rho)=0$ in the rupture case, and
		$b_{g_P,P}\mid b_{\mathrm{pr}}$.

		For the second assertion $r\le1$ by Lemma~\ref{pg:edges}, hence
		$d\ge3$. Normalize the degree-$d$ cover of Theorem~\ref{plane:gysin}
		over $S$ and resolve over the boundary. At a general point of the
		component the normal parameter pulls back to a unit times a power of
		a parameter. The residue upstairs is that ramification index times
		the pullback of the residue on the curve. The induced cover of the
		open curve is unramified. This follows locally by taking a root of
		the unit in the normal monomial expression. In parameters $x=\epsilon_0 z^e$
		with $\epsilon_0$ a unit we have
		$\mathrm{d}\log x=e\,\mathrm{d}\log z+\mathrm{d}\log\epsilon_0$, so on the induced cover $p$ the
		residue is $e\,p^*\Theta$. Deleting a further finite set $D$ from
		a smooth curve $C'$ preserves this nonzero class since
		\begin{flalign*}
			0=H^{-1}(D,\mathbb{C})\longrightarrow H^1(C',\mathbb{C})
			\longrightarrow H^1(C'\setminus D,\mathbb{C})
		\end{flalign*}
		is exact.
		Thus Lemma~\ref{pg:vector} gives a nonzero boundary class on this
		model. Theorem~\ref{plane:gysin} implies the assertion.
	\end{proof}

	\subsection{A simultaneous crossing}

	\begin{lemma}\label{pg:positive}
		Let $h$ be a holomorphic germ in $b$ variables. Suppose that on a
		log resolution $b$ distinct components of common ratio
		$0<\rho\le1$ meet over the origin. Then $(s+\rho)^b$ divides $b_h(s)$.
	\end{lemma}
	\begin{proof}
		Take a nonnegative smooth cutoff $\chi$ supported where a local
		Bernstein equation is defined, equal to one near the origin.
		In the meromorphic continuation of
		\begin{flalign*}
			I(s)=\int |h|^{2s}\chi\,dV
		\end{flalign*}
		a chart with fewer than $b$ components has pole order at most $b-1$
		by Taylor subtraction in the normal variables. Shrink the support
		to avoid images of other isolated $b$-fold intersections. Choose a
		partition identically one on a small neighborhood of each of the
		remaining intersection points in its own chart. Write there
		\begin{flalign*}
			h\circ\pi=u(x)\prod_i x_i^{N_i},\qquad
			\pi^*dy=v(x)\prod_i x_i^{\nu_i-1}dx .
		\end{flalign*}
		Here $u,v$ are units and $dV$ denotes ordinary Euclidean volume.
		For one variable let $dA$ denote area measure. For $a,c\ge0$,
		polar coordinates give the meromorphic identity
		\begin{flalign*}
			\int_{|x|<\delta} x^a\bar x^c |x|^{2(Ns+\nu-1)}dA
			=\mathbf{1}_{a=c}\frac{\pi\,\delta^{2(Ns+\nu+a)}}{Ns+\nu+a}.
		\end{flalign*}
		In each variable subtract the Taylor polynomial through degree
		$K$ with $K+1>2\max_i(\rho N_i-\nu_i)$, using a cutoff equal to one
		on a smaller disc. In a remainder variable the radial power at
		$-\rho$ is at least $2(\nu_i-\rho N_i)-1+K+1>-1$.
		Consequently each term with a remainder has pole order at most
		$b-1$. Near the intersection the smooth factor is
		$(vu^s)(\bar v\bar u^s)$ with conjugate choices of logarithms.
		The coefficient of $(s+\rho)^{-b}$ vanishes unless
		$j_i=\rho N_i-\nu_i$ are all nonnegative integers. In that case
		that coefficient equals
		\begin{flalign*}
			\frac{\pi^b}{\prod_i N_i}
			\left|[x^j]\big(vu^{-\rho}\big)\right|^2 .
		\end{flalign*}
		Indeed the radial integral of each surviving factor contributes
		$1/(2N_i)$ to its residue and the angular measure gives $2\pi$.
		At the assumed crossing $j=0$, so at least one contribution is
		positive and all others are nonnegative.

		For large real part of $s$, transposition in the holomorphic variables
		of $b_h(s)h^s=P(s)h^{s+1}$ expresses $b_h(s)I(s)$ as
		$\int h|h|^{2s}P(s)^t\chi\,dV$. The identity continues
		meromorphically. In the transposed integral a monomial with indices $(a,c)$ survives
		angular integration only for $c=N_i+a$. Its denominator at $-\rho$ is
		\begin{flalign*}
			-\rho N_i+\nu_i+c=(1-\rho)N_i+\nu_i+a>0.
		\end{flalign*}
		The preceding Taylor estimate applies to the remainders,
		so $b_h(s)I(s)$ is regular there. The pole order of $I(s)$ proves
		the lemma.
	\end{proof}

	\begin{corollary}\label{pg:double}
		An angular edge of common ratio $\rho$ gives
		$\operatorname{ord}_{-\rho}b_{\mathrm{pr}}\ge2$. If $\rho=r$, then
		$\operatorname{ord}_{-r}b_F\ge3$.
	\end{corollary}
	\begin{proof}
		On the minimal local resolution the first assertion follows
		from \cite[Theorem 8.2 and Corollary D]{PlaneBl}.
		For the blowup of a node with branch multiplicities $a,b$,
		the new ratio $2/(a+b)$ equals $1/a$ or $1/b$ only when
		$a=b$. The result then follows from \cite[Remark 2.2(a)]{LinBV}.
		If $\rho=r$, in the resolution of Section~\ref{sec:bv}
		the corresponding vertical components meet the zero section
		in a triple point of common ratio $r$. Since $r\le1$ by
		Lemma~\ref{pg:edges}, apply Lemma~\ref{pg:positive} with $b=3$.
	\end{proof}

	\subsection{Regrouping the normal pairings}
	Write $L_i=\nu_i+N_i s$ and $A=3+ds$. We count each intersection separately in sums over neighbors.

	\begin{proposition}\label{pg:group}
		Set
		\begin{flalign*}
			c_i=2-2g_i-t_i+\sum_{j\sim i,\ \rho_j\ne\rho_i}
			\frac1{\nu_j-\rho_i N_j}.
		\end{flalign*}
		The normal pairings of \eqref{sc:top} admit the decomposition
		\begin{flalign*}
			Z^{\mathrm{top}}_{F,0}(s)=
			\frac{\chi_c(U)}{A}+\sum_i\frac{c_i}{A L_i}
			+\sum_{\{i,j\}\ {\mathrm{edge}},\ \rho_i=\rho_j}\frac1{A L_i L_j}.
		\end{flalign*}
		If $E_i$ satisfies \eqref{sc:eligible} and all its neighbors have
		different ratio from $E_i$, then $c_i=0$.
	\end{proposition}
	\begin{proof}
		We refine the scalar graph expansion of \cite[Remark 5.16]{LinBV}
		at the level of the normal classes. For each edge with different
		ratios use the identity
		\begin{equation}\label{pg:split}
			\frac1{L_i L_j}=
			\frac{1}{\nu_j-\rho_i N_j}\frac1{L_i}
			+\frac{1}{\nu_i-\rho_j N_i}\frac1{L_j}.
		\end{equation}
		This identity comes from \eqref{co:split} with $M_i=L_i$,
		$M_j=L_j$. Pair each of its two terms with the original dual
		volume. A $\gamma$ factor has intersection one by
		Lemma~\ref{ge:move}. The other factor retains its original
		intersection. The same computation with the radial factor in
		place proves the identity on the cone.
		Keep the twofold pairing on every equal-ratio edge.
		Summing the single factors with numerator $2-2g_i-t_i$ in
		\eqref{sc:top} gives the asserted coefficient $c_i$.
		If $E_i$ satisfies \eqref{sc:eligible} and has no equal-ratio
		neighbor, this coefficient vanishes. Indeed \eqref{sc:intersection}
		gives
		$\sum_{j\sim i}(\nu_j-\rho_iN_j)=t_i-2$.
		For $t_i=1$ the sole defect is $-1$ and for $t_i=2$ the two
		nonzero defects are opposite. Both give $c_i=0$.
	\end{proof}

	\begin{proposition}\label{pg:main}
		Suppose $b_F(-3/d)=0$. Then \eqref{sc:boundformula} satisfies
		the Bernstein multiplicity bound. The pairing sum of Proposition~\ref{pg:group},
		including the radial factor in each term, equals $Z^{\mathrm{top}}_{F,0}$ and
		each term becomes polynomial upon multiplication by $b_F$.
	\end{proposition}
	\begin{proof}
		For the ordinary series away from $3/d$, the transfer of the
		multiplicity bound from the projective germs is
		\cite[Section 5.1]{LinBV}. Here we count factors in the single
		list \eqref{sc:boundformula}, including $3/d$.
		Consider a slope $\rho$ with $p(\rho)=1$ in Proposition~\ref{sc:bounds}.
		A component failing \eqref{sc:eligible} is a strict transform or
		a rupture component. If $\rho=3/d$, it must have positive genus or
		at least three boundary points. Proposition~\ref{pg:single} supplies
		the required order, including the radial factor at coincidence.
		For $p(\rho)=2$ use Corollary~\ref{pg:double}. At a slope with
		$p(\rho)=0$ only the radial factor can occur, covered by the hypothesis.
		In all three cases we have
		\begin{flalign*}
			p(\rho)+\mathbf{1}_{\rho=3/d}
			\le\operatorname{ord}_{-\rho} b_F .
		\end{flalign*}
		For a radial slope absent from the graph take $p(3/d)=0$.
		By Proposition~\ref{pg:group} these counts bound each
		normal pairing after \eqref{pg:split}, since a single factor at an
		eligible vertex is zero or has an equal-ratio neighbor. Realize $c_i/L_i$ by
		$c_i\mathfrak{I}(\mathrm{pt};L_i)$, putting the constant in the
		positive class, and insert $A$ in every normal list. Apply
		Lemma~\ref{ge:move} to each resulting intersection. This proves
		both assertions.
	\end{proof}

	\section{Removing the radial factor for a plane curve with multiplicities}
	\label{sec:nonredtrace}
	We retain $n=3$ and allow arbitrary component multiplicities.
	The normal forms in this section are those of Bath and Veys
	\cite[Definition D and Propositions 4.8--4.9]{LinBV}.
	Their Theorem~F already removes the naive pole $-3/d$ for the
	non-arrangement forms satisfying their non-traceless condition
	when no component has multiplicity $d/3$. We require a bound
	that also applies when $3/d$ occurs as a strict-transform ratio,
	as well as a single list for the coefficients with rotation action.

	\subsection{The angular ratio on a plane resolution}
	The next observation is local and requires no symmetry of the
	ambient polynomial. For the two angular charts of a semisimple
	ternary form compare the resolution graphs of
	\cite[Section 5.2, Figures 3--4]{LinBV}.

	\begin{lemma}\label{nt:rupture}
		Suppose the reduced support of a plane equation is weighted
		homogeneous, singular and not a node. Use positive coprime
		weights $u,v$ and let $D$ be the weighted degree of the equation
		with its multiplicities, after removing a unit. The point-blowup
		resolution of Section~\ref{sec:plane} contains a rupture component
		of ratio $\beta=(u+v)/D$. If $\beta=1/m$ for a local branch
		of multiplicity $m$, the resolution has an edge with both ratios
		equal to $\beta$.
	\end{lemma}
	\begin{proof}
		In the weighted coordinates the equation is a unit times
		\begin{flalign*}
			x^a y^b\prod_{\lambda\in\Lambda}
			(x^v-\lambda y^u)^{m_\lambda},
			\qquad
			D=au+bv+uvM,\qquad M=\sum_\lambda m_\lambda .
		\end{flalign*}
		This is the factorization used in Proposition~\ref{ge:angular}
		with the branch multiplicities restored by
		\cite[Lemmas 3.17 and 3.21]{LinBV}.
		The values $\lambda$ are distinct and nonzero. At least one
		binomial occurs by the assumption on the support.

		Start with the rays $(1,0),(0,1)$ and successively insert the sum
		of the adjacent rays between which $(u,v)$ lies strictly, until
		$(u,v)$ itself has been inserted. The adjacent determinant remains
		one. In the basis of adjacent rays this algorithm subtracts the
		smaller of two positive coefficients from the larger, so it
		terminates. Adjacent rays $(r,s),(r',s')$ give the chart
		$x=z^r w^{r'}$, $y=z^s w^{s'}$, and each insertion is the blowup
		of $z=w=0$. Immediately before each insertion the residual binomials at
		the chosen center have equations
		\begin{flalign*}
			z^{vr-us}-\lambda w^{us'-vr'}=0
		\end{flalign*}
		with both exponents positive. In particular every center meets
		the strict transform. When both incident rays belong to the
		boundary, at least three branches meet there. If just one ray
		is absent from the boundary after the first step, it must be
		a coordinate ray. For example, if $(1,0)$ is absent then $a=0$
		and the intersection multiplicity of each residual binomial with
		the other divisor is $v$. With one binomial and $v=1$ the original
		support would be smooth or a node. In all other cases this center
		still fails to be a normal crossing. The argument for the other
		axis interchanges the variables. The first blowup is required by
		hypothesis. Hence the procedure uses precisely unresolved centers.

		At the central ray $(u,v)$ the strict binomials meet the open
		exceptional curve in distinct transverse points, since the adjacent
		determinants are one. No strict binomial meets any other exceptional
		curve. A neighbor of the central ray is exceptional unless it is
		a coordinate ray. The first coordinate ray can be adjacent only
		when $v=1$, and the second only when $u=1$. Thus if $u,v>1$ the
		central component has two exceptional neighbors and at least one
		branch. If $v=1<u$, it has at least one exceptional neighbor
		and $|\Lambda|+\mathbf{1}_{a>0}\ge2$ further neighbors by the
		nonnode assumption. The case $u=1<v$ follows by exchanging the
		axes. For $u=v=1$ there are at least three distinct tangent lines.
		This proves the rupture assertion, since the numerical data of
		a ray $(r,s)$ are
		\begin{flalign*}
			\nu=r+s,\qquad N=ar+bs+M\min(vr,us)
		\end{flalign*}
		by the monomial map and its Jacobian. For a binomial branch the
		equal-ratio edge is its intersection with the central component.
		For a coordinate branch, $N$ and $\nu$ are linear throughout
		the cone between its ray and $(u,v)$. Equality of the ratios
		on the two extreme rays makes $\nu-\beta N$ zero everywhere on
		that cone, giving an equal-ratio edge there as well.
	\end{proof}

	\subsection{The bound without the radial factor}
	Suppose that $\epsilon_F=0$. By \cite[Lemma 3.11]{LinBV},
	$F$ admits a semisimple annihilating derivation of nonzero trace.
	It is nonscalar since $d>0$. Thus $H$ is semisimple
	$1$-symmetric by \cite[Remark 3.14]{LinBV}. We apply
	\cite[Proposition 4.8]{LinBV} to $H$ and restore the
	multiplicities in the resulting factorization. This gives the two
	cases in the proof below, the arrangement case and the case with
	a nonlinear binomial.

	\begin{theorem}\label{nt:main}
		Both motivic series at the vertex have a common denominator with
		the following list of slopes and upper bounds, using the reduced
		projective support to distinguish smooth points, nodes and the
		remaining singularities.
		\begin{enumerate}
			\item Allow a simple factor of slope $1/m$ for each distinct
			component multiplicity $m$.
			\item At a singularity other than a node allow the sum of the two
			positive weights divided by the weighted degree of the full local
			equation. Use a simple factor at each distinct such slope.
			\item Allow order two at a slope only when two branches of the same
			multiplicity $m$ form a node and the slope is $1/m$, or when
			the ratio in the preceding item equals $1/m$ for a branch of
			multiplicity $m$ at that very point.
		\end{enumerate}
		Repeated occurrences at different points require only the maximum
		order in this list. No additional factor of slope $3/d$ is needed.
		The same bounds hold after Euler specialization.
	\end{theorem}

	\subsection{Leading units on a torus}

	\begin{lemma}\label{nt:cost}
		For arcs based at zero a coordinate of prescribed finite order
		$i\ge1$ contributes $q^i$ times the class of the leading unit,
		with rotation weight $i$. A coordinate subject only to
		$\operatorname{ord} x\ge l\ge1$ contributes $q^{l-1}$. On a torus of leading
		units or a translate of a subtorus, the class of the fiber at one
		of a fixed Laurent polynomial is unchanged when the rotation weights
		vary as in Lemma~\ref{mo:torus}.
	\end{lemma}
	\begin{proof}
		Take a truncation at $k\ge\max(i,l)$ and write $x=\sum_{a=1}^k x_a t^a$.
		The affine bundle relation, with $\xi x_a=\xi^a x_a$, gives
		\begin{align*}
			q^k[\{x_1=\cdots=x_{i-1}=0,\ x_i\in B\}]
			&=q^k\mathbb{L}^{k-i}[B]=q^i[B],\\
			q^k[\{x_1=\cdots=x_{l-1}=0\}]&=q^k\mathbb{L}^{k-l+1}=q^{l-1}.
		\end{align*}
		The first equality holds relatively over any base recording the
		leading units. The second includes the zero series at every
		truncation.
		For the leading-coefficient-one series take the fiber of the initial
		polynomial with value one. When the initial polynomial is a fixed
		Laurent polynomial in the leading units, its equivariant fiber class
		is independent of the varying rotation weights by
		Lemma~\ref{mo:torus}. This also holds on a coset of a subtorus
		preserved by the rotation torus, by translating that coset and using
		character coordinates. In particular a relation given by a primitive
		character with fixed nonzero value can be imposed before using the
		lemma. Free higher coefficients give affine lifts.
	\end{proof}

	Put
	\begin{flalign*}
		R_m=qT^m\quad(m>0).
	\end{flalign*}
	An order variable without positive exponent in the initial monomial
	will be counted by the inequality rule above.

	\subsection{The arrangement case}
	\begin{proof}[Proof of Theorem~\ref{nt:main} for arrangements]
		By the linear-factor case of \cite[Definition D and Proposition 4.8]{LinBV}
		the equation has the form $z^C B(x,y)$, where $C\ge0$ and $B$
		is binary homogeneous. This is the decomposable case in
		\cite[Section 5.8]{LinBV}. If $B$ has at most two distinct
		linear factors, choose coordinates making $F$ a monomial.
		If $F$ is a monomial up to a scalar, let $m_1,\ldots,m_l$ be its
		positive exponents, and put $b=\gcd(m_1,\ldots,m_l)$.
		The order variables are independent, and a primitive monomial
		change of torus coordinates gives
		\begin{flalign*}
			Z^{\widehat{\mu}}_{F,0}
			=(\mathbb{L}-1)^{l-1}[\mu_b]
			\prod_{i=1}^{l}\frac{R_{m_i}}{1-R_{m_i}}.
		\end{flalign*}
		Indeed the primitive first character has weight $j/b$ at total
		order $j$. Three equal positive exponents would force the symmetry
		to have trace zero. Two equal exponents give a node in the projective
		support.

		Now suppose $B$ has at least three distinct linear factors,
		and put $b=\deg B$. The point $[0:0:1]$ has angular
		ratio $2/b$. If $C>0$, the projective curve has a point
		with at least three branches, so \cite[Proposition 4.9]{LinBV}
		applies. The unique line outside the pencil has multiplicity $C$.
		Hence condition (1.3) of \cite[Definition D]{LinBV} with $u=0$
		and $a_1=C$ gives $d\ne3C$, or equivalently $2/b\ne1/C$.

		Put $i=\min(\operatorname{ord}x,\operatorname{ord}y)$.
		Away from the zero lines of $B$, the initial coefficient is
		$B(x_0,y_0)z_0^C$, omitting $z_0$ when $C=0$. Translation
		$i\mapsto i+1$ gives ratio $q^2T^b$, and increasing the order
		of $z$ gives $R_C$ when $C>0$. On a zero line of multiplicity
		$m$, choose linear coordinates $X,Y$ with that line $Y=0$.
		Then $\operatorname{ord}X=i$, $\operatorname{ord}Y=i+j$ for
		$j\ge1$, and the leading coefficient is a fixed nonzero multiple of
		$X_0^{b-m}Y_0^m z_0^C$. The additional ratio is $R_m$. More explicitly, with
		$l=\operatorname{ord} z$ if $C>0$, the monomials in $q,T$ outside and on
		the specified zero line are respectively
		\begin{flalign*}
			q^{2i+l}T^{bi+Cl},\qquad
			q^{2i+j+l}T^{bi+mj+Cl},
		\end{flalign*}
		where $l$ is replaced by zero in these expressions if $C=0$.
		The torus calculation applies on each coordinate support. A coincidence
		$m=C$ gives a projective node, and $1/m=2/b$ is a coincidence
		at the multiple point itself. This proves the stated bounds.
	\end{proof}

	\subsection{The non-arrangement case}
	Use \cite[Definition D and Proposition 4.8]{LinBV}. In their
	notation take $t=h$, $t-u=v$, $(a_1,a_2,a_3)=(A,B,C)$
	and $b_q=m_\lambda$ after indexing the binomials. Up to a
	nonzero constant the equation is
	\begin{equation}\label{nt:form}
		F=x^A y^B z^C\prod_{\lambda\in\Lambda}
		(x^u z^v-\lambda y^h)^{m_\lambda},
		\qquad M=\sum_{\lambda\in\Lambda}m_\lambda>0,\qquad
		d=A+B+C+hM .
	\end{equation}
	Here $u,v>0$ are coprime, $h=u+v$, $A,B,C\ge0$, and the
	$\lambda\in\mathbb{C}^*$ are distinct. The factors on the torus are
	smooth disjoint translates of the kernel of the primitive
	character $x^u z^v/y^h$. The only possible singular directions
	are the coordinate points \cite[Proposition 4.8(a)]{LinBV}.

	Write $P_x=[1:0:0]$, $P_y=[0:1:0]$ and $P_z=[0:0:1]$.
	Use the two pairs of numerical data preceding
	\cite[Lemma 5.3]{LinBV}, with the pair for $E'$ at $P_x$
	and the pair for $E$ at $P_z$. We denote the resulting numbers
	by
	\begin{align*}
		D_x&=vB+hC+vhM,&\qquad W_x&=v+h,&\qquad\beta_x&=W_x/D_x,\\
		D_z&=hA+uB+uhM,& W_z&=u+h,&\beta_z&=W_z/D_z .
	\end{align*}
	The local equations at $P_x$ and $P_z$ have positive weights
	$(v,h)$ on $y,z$ and $(h,u)$ on $x,y$, respectively.
	At $P_y$ the local equation is a unit times $x^A z^C$.

	\begin{lemma}\label{nt:choice}
		Neither $\beta_x$ nor $\beta_z$ equals $3/d$, and the two ratios
		are distinct. After possibly interchanging $x,z$ and $u,v$, the
		point $P_x$ is singular and not a node, and $A\beta_x\ne1$.
	\end{lemma}
	\begin{proof}
		For a divisor which is not normal crossing choose the standard
		form of \cite[Proposition 4.9]{LinBV} so that
		\begin{flalign*}
			\Delta=u(d-3C)-v(d-3A)\ne0.
		\end{flalign*}
		For a normal crossing divisor the same inequality follows
		directly from $\epsilon_F=0$. Indeed every exponent difference
		in \eqref{nt:form} is an integral multiple of $(u,-h,v)$.
		None is $e_i-e_j$ for $i\ne j$, since $h\ge2$.
		Thus in an annihilating linear field the diagonal part annihilates
		$F$ separately and has the same trace. The exponent vectors
		span a plane, since both endpoint monomials occur and all
		exponents have total degree $d$. The diagonal annihilators are
		therefore spanned by $(0,v,h)-(D_x/d)(1,1,1)$, of trace
		$\Delta/d$. This proves the inequality in the remaining case.

		The numerical equivalence is \cite[Lemma 5.3 and Remark 5.7]{LinBV}.
		In the present notation it reads
		\begin{flalign*}
			dW_x-3D_x=\Delta=-(dW_z-3D_z).
		\end{flalign*}
		This identity also applies if a component has multiplicity $d/3$,
		since it follows by substitution from the displayed data.
		Hence the ratios lie strictly on opposite sides of $3/d$.

		At $P_x$ the local branches include $z^v-\lambda y^h=0$.
		If $v>1$ such a branch is singular. If $v=1$ the branches are
		smooth with common tangent $z=0$, and the coordinate $y=0$
		is transverse. Thus $P_x$ is smooth or a node exactly when
		$v=1$, $|\Lambda|=1$ and $C=0$. Similarly $P_z$ is smooth
		or a node exactly when $u=1$, $|\Lambda|=1$ and $A=0$.
		Both alternatives together would give $u=v=1$, $A=C=0$
		and $W_x=3D_x/d$, a contradiction. If only $P_x$ is singular
		other than a node, then $A=0$, as required.

		It remains to choose when both points qualify. Put $B'=B+hM$.
		If $A\beta_x=C\beta_z=1$, then
		\begin{flalign*}
			A=\frac{vB'+hC}{v+h},\qquad
			C=\frac{uB'+hA}{u+h}.
		\end{flalign*}
		Each is a strict convex combination of the other and $B'$.
		The two equations force $A=B'=C$, hence $d=3A$ and
		$\beta_x=3/d$. This is impossible.
	\end{proof}

	\subsection{The order cones and their exact rotations}
	\begin{proof}[Completion of the proof of Theorem~\ref{nt:main}]
		Use the orientation in Lemma~\ref{nt:choice}. Denote the orders
		of $x,y,z$ by $i,j,l$ and set
		\begin{flalign*}
			Q_x=q^{W_x}T^{D_x},\qquad Q_z=q^{W_z}T^{D_z}.
		\end{flalign*}
		First take $j/v\le l/h$. Then $ui+vl>hj$ since $i\ge1$.
		The first monomial of $F$ along the arc, up to a nonzero scalar,
		is the first monomial of
		\begin{flalign*}
			x^A y^{B+hM} z^C.
		\end{flalign*}
		The $x$-coordinate contributes the ratio $R_A$ when $A>0$
		and is free otherwise. For $C>0$ write
		$l=\lceil hj/v\rceil+b$ with $b\ge0$. Increasing $b$ gives
		$R_C$, while $(j,l)\mapsto(j+v,l+h)$ gives $Q_x$.
		For $C=0$ simply impose the lower bound on $l$, at cost
		$q^{\lceil hj/v\rceil-1}$, with the same ratio $Q_x$.
		Taking $1\le j\le v$ gives finitely many representatives.

		In the remaining region put
		\begin{flalign*}
			\rho=l/h,\qquad w=j-v\rho>0 .
		\end{flalign*}
		The translation $\rho\mapsto\rho+1$ at fixed $w$ changes
		$(j,l)$ by $(v,h)$ and contributes $Q_x$. It suffices to
		consider $0<\rho\le1$, $h\rho\in\mathbb{Z}$.

		Suppose first that $P_z$ is smooth or a node. Then $u=1$,
		$A=0$ and there is just one binomial. The substitution
		\begin{flalign*}
			X=x-\lambda y^h/z^v
		\end{flalign*}
		is defined on these arcs since $hj-vl=hw>0$.
		For fixed $y,z$, this is a translation of the positive-order
		series. With $z=t^l z_*$, $z_*(0)\ne0$, a truncation of the new
		coordinate at order $k$ uses only
		\begin{flalign*}
			[t^a]X=[t^a]x-\lambda[t^{a+vl}](y^h z_*^{-v}),
			\qquad 1\le a\le k .
		\end{flalign*}
		In particular the coefficients through $k+vl+l$ of $y,z$ suffice.
		The inverse adds the same expression, and under $t\mapsto\xi t$
		the subtracted coefficient has weight $(a+vl)-vl=a$. Discarding
		the additional free coefficients cancels their normalizing powers
		of $q$. The equation becomes
		$X^M y^B z^{C+vM}$. At fixed $\rho$ the order of $X$ gives $R_M$.
		The order $j\ge\lfloor v\rho\rfloor+1$ gives $R_B$ when $B>0$,
		and only the cost $q^{\lfloor v\rho\rfloor}$ when $B=0$.
		In particular the artificial ratio $\beta_z$ has not entered.

		Now suppose $P_z$ is singular and not a node. In the region
		$ui<hw$ the initial monomial is that of
		$x^{A+uM}y^B z^{C+vM}$. For each $i\ge1$ the allowed $j$ start
		at $\lfloor v\rho+ui/h\rfloor+1$. Their increments give $R_B$
		if $B>0$. For $B=0$ use the cost
		$q^{\lfloor v\rho+ui/h\rfloor}$. Translating $(i,j)$ by
		$(h,u)$ gives $Q_z$ and reduces the initial range to $1\le i\le h$.
		In the region $ui>hw$ use instead
		$x^A y^{B+hM} z^C$. For each allowed $w$ the orders $i$ start
		at $\lfloor hw/u\rfloor+1$, giving $R_A$ if $A>0$ and only the
		cost $q^{\lfloor hw/u\rfloor}$ otherwise. Translation by
		$(h,u)$ again gives $Q_z$, using representatives $0<w\le u$.
		The bounds defining these two sets of representatives are
		compatible with translation since
		\begin{align*}
			\lfloor v\rho+u(i+h)/h\rfloor+1
			&=\lfloor v\rho+ui/h\rfloor+1+u,\\
			\lfloor h(w+u)/u\rfloor+1
			&=\lfloor hw/u\rfloor+1+h .
		\end{align*}
		In these counts, a coordinate whose order can be infinite because
		its exponent is zero is included by the inequality rule. If both
		terms of the binomial vanish identically the arc contributes no
		finite order.

		On $ui=hw$ one has $ui+vl=hj$. Let $x_0,y_0,z_0$ be the three
		nonzero leading units. If none of the leading binomials vanishes,
		the contribution uses $F(x_0,y_0,z_0)=1$ with weights $(i,j,l)$
		at order
		\begin{flalign*}
			m_0=Ai+Bj+Cl+Mhj .
		\end{flalign*}
		Suppose one binomial, indexed by $\lambda$, vanishes initially.
		All the others are nonzero. For additional order $b>0$ of this
		binomial, denote its new leading coefficient by $c\ne0$. The
		equations on the units are
		\begin{align*}
			x_0^u z_0^v &=\lambda y_0^h,\\
			x_0^A y_0^B z_0^C c^{m_\lambda}
			\prod_{\lambda'\ne\lambda}
			(x_0^u z_0^v-\lambda' y_0^h)^{m_{\lambda'}}&=1.
		\end{align*}
		They carry rotation weights $(i,j,l,hj+b)$ at order
		$m_0+m_\lambda b$. For $a=1,\ldots,b$ the coefficient of $x$
		at order $i+a$ enters the binomial in degree $hj+a$ linearly
		with multiplier $u x_0^{u-1} z_0^v\ne0$ and enters no earlier
		degree. Prescribing the $b-1$ zeros and then $c$ costs $q^b$
		in addition to $q^{i+j+l}$ times the class of the displayed
		fiber. All free coefficients give affine lifts.
		The first equation defines a coset of a subtorus as its character
		is primitive. Lemma~\ref{mo:torus} on that coset shows that the
		class of the second fiber is fixed under all three translations.
		The equality region therefore contributes just $Q_x,Q_z$ and
		possibly $R_{m_\lambda}$ as ratios. The representatives for
		$(i,j)$ have $1\le i\le h$ with $w=ui/h$, keeping only integral
		$j$. Indeed, the increments in the exponent of $q$ and in the
		order of $F$ on this last locus are
		\begin{flalign*}
			\begin{array}{c|cc}
				\Delta(i,j,l,b)&\Delta(i+j+l+b)&\Delta(m_0+m_\lambda b)\\ \hline
				(0,v,h,0)&v+h&vB+hC+vhM\\
				(h,u,0,0)&h+u&hA+uB+uhM\\
				(0,0,0,1)&1&m_\lambda .
			\end{array}
		\end{flalign*}
		For an independent translation with ratio $Q$ the series
		$\sum_{a\ge0}Q^a=(1-Q)^{-1}$ accounts for the indicated binomial.

		We check coincidences within a single summand. The possible lists,
		with zero branch exponents omitted, are
		\begin{flalign*}
			\begin{array}{c|l}
				j/v\le l/h & Q_x,\ R_A,\ R_C\\
				j/v>l/h,\ P_z\text{ smooth or a node}&Q_x,\ R_B,\ R_M\\
				j/v>l/h,\ P_z\text{ otherwise}&
				Q_x,\ Q_z,\ \text{at most one of }R_A,R_B,R_{m_\lambda}.
			\end{array}
		\end{flalign*}
		The two $Q$-slopes differ. The slope of $Q_x$ cannot equal
		$1/A$ by Lemma~\ref{nt:choice}. Every other coincidence of a
		$Q$-slope with a branch in its row occurs on a branch through
		the indicated point. The two branch factors in the first row
		meet at the node $P_y$ when both are present. In the second row
		they meet at the node $P_z$ when both are present. A triple
		coincidence in that row would require $B=M$ and $D_x=MW_x$,
		hence $C+(v-1)M=0$ and therefore $C=0$ and $v=1$.
		Then $P_x$ would be smooth or a node, contrary to the choice.
		This proves the stated multiplicities. As in
		Proposition~\ref{mo:angular}, take common binomials at each slope
		across summands, and use Lemma~\ref{mo:quot} and Euler specialization
		for the other versions.
	\end{proof}

	\section{Proof of Theorem A}\label{sec:complete}

	We use the projective decomposition of
	\cite[Proposition B and (2.6)]{LinBV}. In that reduction, checking
	the radial root suffices once the local root assertions are known.
	For multiplicities, the counts at a common slope must be added
	when the factors occur in a single term. We assemble the common
	denominator and the termwise intersections at the same time. A list of slopes with specified repetitions will
	mean a list in Definition~\ref{main:def}, using a common multiple of
	the exponents at any one slope whenever necessary. The integer
	$\nu=N\alpha$ at slope $\alpha$ then changes by the same multiple
	as $N$.

	\subsection{The reduced cone in dimension at least three}

	\begin{proposition}\label{end:reduced}
		Let $n\ge3$, $d\ge2$ and let $F$ be reduced as in
		Theorem~\ref{main:cone}. The polynomial of \eqref{main:list}
		divides $b_F$. It gives a common denominator list at the vertex
		and bounds the normal factors of each summand of the indicated
		intersection formula.
	\end{proposition}
	\begin{proof}
		For each angular germ $g_P$ the polynomial $\widetilde b_{g_P}$
		has the factor $s+\beta_P$ by Proposition~\ref{glob:weighted}
		and Lemma~\ref{glob:reduced}. The projective divisibility
		in Proposition~\ref{glob:upper} therefore gives
		\begin{flalign*}
			\prod_{\beta\ {\mathrm{distinct}}}(s+\beta)
			\mid\widetilde b_F .
		\end{flalign*}
		This includes $\beta=1$, since the universal factor $s+1$ was
		removed from both polynomials. If $\beta_P=r$ for some $P$,
		Lemma~\ref{lc:trace} gives $\operatorname{tr} C=(n-d\beta_P)c_P(C)=0$ for
		every $C\in\mathfrak{g}_F$, so $\epsilon_F=1$ in that case.

		Suppose $\epsilon_F=1$. All
		generators of $J_F$ vanish at zero as $d\ge2$. The map
		\begin{flalign*}
			\mathcal{D}_0[s]F^s/\mathcal{D}_0[s]J_F F^s\ \longrightarrow\
			Q_F,\qquad [F^s]\longmapsto[F^s]
		\end{flalign*}
		is surjective. By Proposition~\ref{lin:trace}, $Q_F$ is nonzero
		with $s=-r$, so $s+r$ divides $\widetilde b_F$. If $r$ is one of
		the angular slopes, Theorem~\ref{lc:double} gives the second copy.
		This proves all divisibilities by unique factorization in $\mathbb{C}[s]$.
		In the collision case the maximum multiplicity in $b_{\mathrm{pr}}$
		is at most $1+\mathbf{1}_{r=1}$ by Proposition~\ref{glob:weighted} and
		the smooth calculation. Proposition~\ref{glob:upper} then gives
		equality at the vertex.

		For $\epsilon_F=1$ take \eqref{mo:den} and \eqref{ge:first}.
		Each normal list has a radial factor, at most one angular factor
		$L_P$, and at most one further factor $1+s$. A reduced node can
		be read as one angular factor of slope one and one strict factor
		of that slope. For $\epsilon_F=0$ take the diagonal action of
		Proposition~\ref{lin:trace}, the presentation \eqref{mo:sharp}
		and the sum \eqref{ge:fixedsum}. Now every list is angular with
		at most one further strict factor. This proves the assertion,
		including the case $\Sigma=\varnothing$.
	\end{proof}

	\subsection{A plane equation with its actual multiplicities}

	\begin{proposition}\label{end:plane}
		For $n=3$ the conclusion of parts \textup{(i)} and \textup{(ii)}
		at zero holds for every $F$ of degree at least two in the theorem.
	\end{proposition}
	\begin{proof}
		Bath and Veys \cite[Theorem A]{LinBV} give the naive motivic
		root assertion for all these forms. We verify the simultaneous
		bounds for the two series and the individual intersections.
		If $\epsilon_F=1$, \eqref{lin:root} gives $b_F(-3/d)=0$, the
		hypothesis of Proposition~\ref{pg:main}. Use \eqref{sc:boundformula} for
		both series and the splitting \eqref{pg:split} in the intersections.
		In particular this rule treats a strict transform with
		$N_i=d/3$ and no equal neighbor by its actual genus and number
		of punctures. It never assumes that a copy of the radial factor
		is distinct from a strict-transform factor.

		Suppose $\epsilon_F=0$. Take the list in Theorem~\ref{nt:main}
		and the intersections \eqref{ge:fixedsum}. A smooth point of a
		component of multiplicity $m$ supplies the root $-1/m$ by
		Lemma~\ref{glob:monomial}. A node with multiplicities $m,m'$
		supplies both factors $s+1/m$ and $s+1/m'$, with repetition,
		by the same lemma. At any other singular point,
		Lemma~\ref{nt:rupture} gives a rupture component of angular ratio
		$\beta_P$ for the full local equation.
		Proposition~\ref{pg:single} gives its factor. When it coincides
		with $1/m$ for a branch there, Lemma~\ref{nt:rupture}
		gives an equal-ratio edge, and Corollary~\ref{pg:double} supplies
		two factors. All these local polynomials divide $b_F$ by
		Proposition~\ref{glob:upper}. Taking the maximum count per slope
		gives the required divisibility for the list. In formulas let
		$g_P$ run over the dehomogenizations at the projective singular
		points and put $\Lambda=\{1/m_i\}_i\cup\{\beta_P:P\text{ a nonnode
		singular point}\}$. The orders $a(\alpha)$ allowed by
		Theorem~\ref{nt:main} satisfy
		\begin{flalign*}
			a(\alpha)\le
			\max\big(\{\mathbf{1}_{m_i\alpha=1}:i\}
			\cup\{\operatorname{ord}_{-\alpha} b_{g_P,0}:P\in\Sigma\}\big)
			\le \operatorname{ord}_{-\alpha} b_F \quad(\alpha\in\Lambda).
		\end{flalign*}
		Equations~\eqref{ge:angularsum} and \eqref{ge:node} show that
		the very same bounds apply to each intersection in
		\eqref{ge:fixedsum}.
	\end{proof}

	\subsection{Small dimensions and powers}

	\begin{lemma}\label{end:binary}
		Parts \textup{(i)} and \textup{(ii)} at zero hold for monomials
		in analytic coordinates up to a unit, and for all homogeneous binary
		forms.
	\end{lemma}
	\begin{proof}
		For a local monomial $\prod_{i=1}^a x_i^{m_i}$, $a\ge1$, put
		$g=\gcd_i m_i$. The identity resolution gives the single
		intersection $\mathfrak{I}(\mathrm{pt};(1+m_i s)_i)$, and
		\begin{flalign*}
			Z^{\widehat{\mu}}_{f,0}=(\mathbb{L}-1)^{a-1}[\mu_g]\prod_i\frac{qT^{m_i}}{1-qT^{m_i}} .
		\end{flalign*}
		Here and below $[\mu_g]$ carries the regular action.
		Lemma~\ref{mo:quot} gives the naive version.
		Lemma~\ref{glob:monomial} supplies the product of all normal factors.
		Invariance under local units follows from Lemma~\ref{mo:change}.

		For a binary form with $h$ distinct linear factors of multiplicities
		$m_1,\ldots,m_h$ we can now assume $h\ge3$. The blowup at zero gives
		\begin{align*}
			Z^{\mathrm{top}}_{F,0}
			&=\mathfrak{I}(U;2+ds)+
			\sum_{i=1}^h\mathfrak{I}(\mathrm{pt};2+ds,1+m_i s)
			=\frac{2-h+\sum_i(1+m_i s)^{-1}}{2+ds},\\
			Z^{\widehat{\mu}}_{F,0}
			&=\frac{q^2T^d}{1-q^2T^d}
			\left([M_F]+(\mathbb{L}-1)\sum_{i=1}^h[\mu_{\gcd(d,m_i)}]
			\frac{qT^{m_i}}{1-qT^{m_i}}\right).
		\end{align*}
		Indeed the cover over the open part of the exceptional line is
		$M_F=\{F=1\}$, and the cover over each intersection is the
		specified finite torsor. A linear annihilating field preserves
		each of the $h$ lines by connectedness of its flow. A two by two
		matrix with three eigenlines is scalar, and a scalar field killing
		$F$ is zero by homogeneity. Thus Proposition~\ref{lin:trace}
		supplies $s+2/d$. The factors $s+1/m_i$ occur projectively.
		If $2/d=1/m_i$ the two curves meet with this ratio, so
		\cite[Theorem 8.2 and Corollary D]{PlaneBl} give the second copy. This proves the
		claim since the common polynomial can be taken to be
		\begin{flalign*}
			(s+2/d)\prod_{m\in\{m_1,\ldots,m_h\}}(s+1/m).
		\end{flalign*}
		Here the set in the product records each multiplicity once.
	\end{proof}

	\begin{lemma}\label{end:power}
		For $n\ge4$ it suffices to prove the assertions at the vertex
		for reduced $F$.
	\end{lemma}
	\begin{proof}
		Two distinct components of $H$ would intersect in dimension at
		least $n-3\ge1$ and the intersection would be singular on $H$.
		Thus $F=G^a$ for some reduced $G$, absorbing a constant over $\mathbb{C}$.
		By Lemma~\ref{glob:powers} replace $s$ by $as$ in every connection
		and $T$ by $T^a$ in the common denominator. More precisely, if $\mathfrak{D}_a$ replaces $(\nu_i,N_i)$
		by $(\nu_i,aN_i)$ in $\mathfrak{D}$, then
		\begin{align*}
			D_{\mathfrak{D}_a}(T)&=D_{\mathfrak{D}}(T^a),&
			p_{\mathfrak{D}_a}(s)&=a^{-|\mathfrak{D}|}p_{\mathfrak{D}}(as),\\
			M_{i,a}(s)&=\nu_i+aN_i s,&
			p_{\mathfrak{D}_a}(s)&\mid b_G(as)\mid b_{G^a}(s).
		\end{align*} The induction of the
		finite action in that lemma is needed for the monodromic series.
	\end{proof}

	\subsection{Bases away from the vertex}

	\begin{lemma}\label{end:local}
		The two assertions on intersections and denominators hold locally
		at every nonzero point of $V(F)$, with the local Bernstein polynomial.
	\end{lemma}
	\begin{proof}
		Use the chart in \cite[Remark 3.22(c) and proof of Proposition B]{LinBV}.
		The local equation is $t^d g_P(y)$ where $t$ is invertible.
		The unit and the dummy variable may be removed. For the latter
		the $j$ extra free coefficients of a based $j$-jet give an
		equivariant affine bundle. For $m=n-1$ and a local angular
		equation $g$ the normalization gives
		\begin{flalign*}
			q^{nj}[\mathcal{X}_{j,1}(g,0)\times\mathbb{A}^j,\mu_j]
			=q^{nj}\mathbb{L}^j[\mathcal{X}_{j,1}(g,0),\mu_j]
			=q^{mj}[\mathcal{X}_{j,1}(g,0),\mu_j].
		\end{flalign*}
		For the unit $t^d$ apply Lemma~\ref{mo:change} and for the
		Bernstein polynomial use Lemma~\ref{glob:reduced}. At smooth points of the support and at plane
		nodes use Lemma~\ref{end:binary}. For an isolated weighted
		homogeneous reduced germ in $m\ge2$ variables use
		\eqref{ge:angularsum} and \eqref{mo:angformula} without the radial
		factor. Proposition~\ref{glob:weighted} supplies both $s+1$ and
		$s+\beta_P$, with repetition if necessary. Powers are covered by
		Lemma~\ref{glob:powers}. The only other possibility is a weighted
		plane germ with unequal branch multiplicities.

		For that germ use the point blowups of Section~\ref{sec:plane}
		above the origin of the plane. Write $M_i=q^{\nu_i}T^{N_i}$ and
		$X_i=M_i/(1-M_i)$. In the local monodromic formula
		the single-component terms now run only over exceptional curves.
		The pair terms run over all edges above the origin, including
		intersections with the strict transforms. In the notation of
		Section~\ref{sec:smoothcancel} the sum is
		\begin{flalign*}
			\sum_{i\ {\mathrm{exceptional}}}[\widetilde E_i^\circ] X_i+
			(\mathbb{L}-1)\sum_{\{i,j\}\ {\mathrm{edge}}}
			[\mu_{\gcd(N_i,N_j)}]X_iX_j ,
		\end{flalign*}
		where the first covers have order $N_i$. For an exceptional $E_i$
		of valency at most two, the proof of Lemma~\ref{sc:cancel} applies
		with $h_i=N_i$, $h_{ij}=\gcd(N_i,N_j)$, $\ell_i=0$ and one fewer
		torus factor in every term. More explicitly, for $t_i=1,2$ the terms
		containing $X_i$ are respectively
		\begin{flalign*}
			\mathbb{L}[\mu_{N_i}]\frac{\sum_{l=1}^{b_i} M_i^l}{1-M_j},
			\qquad
			(\mathbb{L}-1)[\mu_{\gcd(N_i,N_j)}]
			\frac{\sum_{l=1}^{b_i} M_i^l}{(1-M_j)(1-M_k)} .
		\end{flalign*}
		This follows directly by grouping
		the displayed terms, without dividing in the Grothendieck ring.
		The free module argument of Proposition~\ref{sc:bounds} leaves
		only strict and rupture ratios or equal edges, with at most two
		copies in the last case. For the topological intersections use
		\eqref{pg:split} without the radial coordinate, and with no
		single strict term before splitting. The exceptional coefficients
		of valency at most two without an equal neighbor vanish as before.
		For the surviving rupture ratios and equal edges apply
		\cite[Theorem 8.2 and Corollary D]{PlaneBl} to the plane germ,
		as in \cite[Section 5.1]{LinBV}. The nonnodal germ here uses
		the minimal local resolution. The smooth branch factors divide
		its local Bernstein polynomial by \cite[Remark 2.2(a), (d)]{LinBV}. This proves the lemma.
	\end{proof}

	\begin{lemma}\label{end:global}
		The global topological function equals the vertex function.
		The global pairing sum can be chosen to be the vertex sum.
		Both global motivic series admit a common denominator satisfying
		the global Bernstein divisibility. The exact orders of
		Theorem~\ref{gen:order} hold globally under its hypotheses.
	\end{lemma}
	\begin{proof}
		For $n=1$ the base is the origin. For $n\ge2$,
		Proposition~\ref{bv:both} identifies the sets of denominator
		lists for the two bases, separately in each coefficient ring.
		Their intersections are therefore identical as well. By
		\cite[Remark 2.2(g)]{LinBV} we have $b_F=b_{F,0}$. This proves
		the global divisibility and, on taking minima at each slope,
		the assertion about exact orders.

		For the topological function specialize \eqref{bv:naive}.
		With the Hodge--Deligne variables $e^{\epsilon/2}$ and
		$T=e^{-s\epsilon}$ one has
		\begin{flalign*}
			a=e^{-(n+ds)\epsilon}\longrightarrow1,\qquad
			(\mathbb{L}-1)[U]\longrightarrow0.
		\end{flalign*}
		Hence $Z^{\mathrm{top}}_F=Z^{\mathrm{top}}_{F,0}$ and the same finite sum of intersections
		serves for both bases.
	\end{proof}

	\begin{proof}[Proof of Theorem~\ref{main:cone}]
		At the vertex use Propositions~\ref{end:reduced}
		and \ref{end:plane} and Lemmas~\ref{end:binary} and
		\ref{end:power}. Degree one is a smooth coordinate.
		Lemmas~\ref{end:local} and \ref{end:global} give the remaining
		bases. More explicitly, for each slope $\alpha$, collect the
		orders of all denominator lists used for the base $B$, including
		the normal lists of the intersections. The preceding results give
		\begin{flalign*}
			m_B(\alpha)=\max_{\mathfrak{D}'}
			\#\{i\in\mathfrak{D}':\nu_i/N_i=\alpha\}
			\le \operatorname{ord}_{-\alpha} b_{F,B}.
		\end{flalign*}
		The maximum is over a finite set of lists. After the common
		multiples of Lemma~\ref{pre:common} we have
		$p_{\mathfrak{D}}=\prod_{\alpha}(s+\alpha)^{m_B(\alpha)}
		\mid b_{F,B}$.
		For every surviving summand with list $(M_i)$ we have
		proved $\prod_i M_i\mid b_{F,B}$. In the positive class replace
		each $\mathrm{d}\log z_i$ by $-\tau\,\mathrm{d}\log(1+z_i^e)$ and multiply the result by
		$b_{F,B}/\prod_i M_i$. By Lemma~\ref{ge:move} this gives exactly
		the Bernstein multiple of the original intersection and its
		calculation involves no denominator in $s$. The sum specializes by
		\eqref{ge:intersection}, \eqref{ge:first}, \eqref{ge:fixedsum}
		and \eqref{pg:split} as applicable. Explicitly, for a summand on $S^2\times T^\circ$ with scalar
		coefficient $c_j$, normal list $(M_1,\ldots,M_h)$ and $e=|\Gamma|$,
		write $p_j^{\mathrm{reg}}$ for the changed positive class, with $c_j$
		included. Then
		\begin{flalign*}
			b_{F,B}(s)\mathcal{I}_j(s,\tau)
			=\langle p_j^{\mathrm{reg}},p'_j\rangle
			=c_j e\,\chi_c(S)\frac{b_{F,B}(s)}{\prod_{i=1}^h M_i(s)}
			\in\mathbb{C}[s].
		\end{flalign*}
		Here the determinant of the integral character basis multiplies
		the changed wedge just as it multiplies the original wedge.
		This proves \textup{(i)}.

		Theorem~\ref{lift:main} gives the geometric coefficients of both
		series for $S_I(B)$. Proposition~\ref{lift:marked} with trivial
		$\Gamma$ gives the stated formula for $\Pi_v$. By
		\eqref{lift:orbit} and \eqref{lift:series}, its locus
		$W_I=\Phi_I^{-1}(1)$ equals $H_I^{-1}(1)$ in \eqref{lift:mu},
		with the same rotation action. The preceding presentations give the simultaneous
		divisibility, and Lemma~\ref{end:twist} yields the twisted
		topological assertion. This proves \textup{(ii)}.
		Part \textup{(iii)} follows from Proposition~\ref{end:reduced}
		together with Theorem~\ref{gen:order} and Lemma~\ref{end:global}.
	\end{proof}

	\section{A collision in every dimension at least four}
	\label{sec:sharp}
	We use the following convention. For a nonzero convergent series
	$G=\sum_a c_a X^a$ at the origin and $w\in\mathbb{Z}_{>0}^n$ put
	\begin{flalign*}
		m_w=\min_{c_a\ne0}w\cdot a,\qquad
		G_w=\sum_{w\cdot a=m_w}c_a X^a .
	\end{flalign*}
	Newton nondegeneracy means that for every such $w$ the system
	$\partial_iG_w=0$ for $1\le i\le n$ has no solution in $(\mathbb{C}^*)^n$.
	This is the compact face convention. Euler's identity
	$\sum_iw_i X_i\partial_iG_w=m_w G_w$ gives the equivalent
	hypersurface formulation when $G(0)=0$.

	\begin{theorem}\label{sh:example}
		Let $n\ge4$, $l=n-3$, and
		\begin{flalign*}
			F=z(xz-y^2)^2+x^5+\sum_{i=1}^l u_i^5,
			\qquad \beta=n/5 .
		\end{flalign*}
		The projective hypersurface $H$ has a single singular point $P$,
		with weighted homogeneous angular germ of exponent $\beta_P=\beta$.
		No analytic coordinate change and multiplication by a holomorphic
		unit makes $F$ Newton nondegenerate. The orders at slope $\beta$
		and the Bernstein multiplicity at $-\beta$ are as follows.
		\begin{flalign*}
			\begin{array}{c|ccc|c}
				& Z^{\mathrm{top}}_{F,0} & Z^{\mathrm{mot}}_{F,0} & Z^{\widehat{\mu}}_{F,0}
				& \operatorname{ord}_{-\beta}b_{F,0}\\ \hline
				n=4   &1&2&2&2\\
				n=5   &3&3&3&3\\
				n\ge6 &2&2&2&2
			\end{array}
		\end{flalign*}
	\end{theorem}
	\begin{proof}
		Put $B=xz-y^2$. The partial derivatives in $x,y,z$ are
		$2z^2 B+5x^4,-4yzB,B(3xz-y^2)$. At a projective singular
		point all the $u_i$ vanish. If $z=0$ the first and last derivatives
		give $x=y=0$, an impossibility. If $B\ne0$ we get $y=0$ and
		$3xz=0$, again impossible. Thus $B=0$ and $x=y=0$, giving
		only $P=[0:0:1:0:\cdots:0]$.

		In the chart $z=1$ solve $2(x-y^2)+5x^4=0$ for $x=b(y)$.
		Then $b(y)=y^2+O(y^8)$. For $p(x,y)=(x-y^2)^2+x^5$,
		\begin{flalign*}
			p(x,y)-p(b(y),y)=(x-b(y))^2 A(x,y),\qquad
			A(0,0)=1,\qquad p(b(y),y)=y^{10}(1+O(y^6)).
		\end{flalign*}
		The substitutions
		\begin{flalign*}
			X=(x-b(y))A(x,y)^{1/2},\qquad
			Y=y\big(p(b(y),y)/y^{10}\big)^{1/10}
		\end{flalign*}
		have Jacobian one at the origin with the roots taking value one.
		In these coordinates the local polynomial is
		$h=X^2+Y^{10}+\sum_i u_i^5$. Thus
		\begin{flalign*}
			(w_i)=(5,1,2,\ldots,2),\qquad W_P=2n,\qquad D_P=10.
		\end{flalign*}
		The quadratic part has rank one. In particular the germ cannot
		be analytically equivalent to an ordinary homogeneous isolated
		singularity, since such a singularity of multiplicity two has
		nondegenerate quadratic part.

		We compute \eqref{mo:UP}. Write $a_i=10/w_i$.
		On exact coordinate support $J$, the fiber $h=1$ is a finite
		\'etale cover of degree $\prod_{i\in J} a_i$ of
		$\{\sum_{i\in J}v_i=1\}\subset(\mathbb{C}^*)^J$ by coordinate powers.
		The latter has Euler characteristic $(-1)^{|J|-1}$ by
		inclusion--exclusion, since
		$\sum_{j=0}^{|J|-1}(-1)^j\binom{|J|}j=(-1)^{|J|-1}$.
		The same fiber covers $Q_J$ with degree
		$10/e_J$ via the orbit coordinate. Therefore
		\begin{align*}
			10 U_P
			&=\sum_{J\ne\varnothing}(-1)^{|J|-1} e_J^2
			\prod_{i\in J}a_i\\
			&=1-9(-4)^l+(25-1)\cdot2+(4-1)(1-(-4)^l)\\
			&=52-12(-4)^l .
		\end{align*}
		Indeed $e_J$ differs from one only for the singleton $X$ and
		the nonempty supports using only the $u_i$.
		Thus $U_P=10$ exactly for $n=4$. For $n\ge5$ the summand
		$s c_P/(s+\beta)$ in \eqref{mo:topformula} has a nonzero residue.
		Since $n+5s=5(s+\beta)$, this proves the asserted topological
		orders, including the extra factor at $\beta=1$.

		If $n=4$, the Jacobian algebra and the Chern class of a smooth
		quintic surface $Y_5\subset\mathbb{P}^3$ give, with $H_0$ its hyperplane class,
		\begin{align*}
			\mu(h)&=\dim_{\mathbb{C}}\mathbb{C}[X,Y,u_1]/(X,Y^9,u_1^4)=36,\\
			c(TY_5)&=(1+H_0)^4(1+5H_0)^{-1}=1-H_0+11H_0^2,\\
			\chi_c(Y_5)&=\int_{Y_5}c_2(TY_5)=11\cdot 5=55 .
		\end{align*} In a smoothing the change
		in Euler characteristic at $P$ is $36$, since the local
		contractible piece is replaced by a bouquet of $36$ two-spheres
		by the Milnor fiber theorem \cite{ColMil}. One may take the
		pencil $F-\epsilon z^5$ for sufficiently small $\epsilon\ne0$.
		Its affine equation at $P$ is $h=\epsilon$ and on the compact
		exterior of a Milnor ball the family remains a submersion, also
		on the boundary. Thus that exterior is unchanged by smooth triviality. Hence
		$\chi_c(U)=4-(55-36)=-15$. Formula~\eqref{mo:topformula} becomes
		\begin{flalign*}
			Z^{\mathrm{top}}_{F,0}(s)=\frac{4-15s}{(1+s)(4+5s)} .
		\end{flalign*}

		For both motivic functions the order is
		$1+\mathbf{1}_{\beta=1}+\mathbf{1}_{\beta=r}=2+\mathbf{1}_{n=5}$ by
		Theorem~\ref{gen:order}. Theorem~\ref{main:cone}\textup{(iii)}
		gives $\operatorname{ord}_{-\beta} b_{F,0}=2+\mathbf{1}_{n=5}$ since $\beta=r$.
		It remains to establish Newton degeneracy in every system of
		analytic coordinates.
		Finally consider any analytic change fixing zero followed by
		multiplication by a unit. Its degree-five part is an invertible
		linear change of $F$ times a nonzero constant. Use coordinates
		after the linear change, let $I$ be the support of $P$, and
		write $\Lambda$ for the coordinate space on $I$. If the restriction
		of the degree-five form to $\Lambda$ is nonzero, weights $M$ on
		$I$ and $M+1$ elsewhere select it as a compact face. It is
		singular at a torus point obtained by filling the missing coordinates
		of $P$ by nonzero entries.

		Suppose the restriction is zero. In the original coordinates every
		$v\in\Lambda$ satisfies $x(v)=y(v)=0$, by taking first the coefficient
		of $t^2$ and then that of $t^4$ in $F(P+tv)=0$, with $z(P)=1$.
		Indeed $[t^2]F(P+tv)=x(v)^2$ and, after setting $x(v)=0$,
		$[t^4]F(P+tv)=y(v)^4$. If $|I|>1$, some terms linear in the transverse coordinates must
		occur, since otherwise the whole projectivization of $\Lambda$
		would be singular. They form a compact face for the same weights
		with $M>1$. Their transverse derivatives vanish over $P$ by
		singularity. Their remaining derivatives vanish there because
		the Hessian of $F$ at $P$ is $2\,dx\otimes dx$ and $dx$ kills
		$\Lambda$. Explicitly, writing the degree-five part as $G$
		and the transverse variables as $w_j$, this face is
		$\sum_j w_j\partial_{w_j}G|_\Lambda$. For $v\in\Lambda$,
		\begin{flalign*}
			\partial_{w_j}G(P)=0,\qquad
			\sum_j w_j\,\partial_v\partial_{w_j}G(P)
			=\operatorname{Hess}_P(G)(v,w)=0 .
		\end{flalign*}
		Any nonzero transverse entries give a singular torus point.

		If $|I|=1$, choose the nonzero coordinate first. In that chart
		write $x_L,y_L$ for the independent linear forms representing
		$x,y$, with the representative normalized by $z(P)=1$.
		The angular quadratic part is $x_L^2$. If $x_L$ has at least
		two nonzero terms, give every angular coordinate weight one.
		The initial form $x_L^2$ has vanishing gradient at a torus zero
		of $x_L$, obtained by choosing all but one of its arguments
		generically and solving for the last. Otherwise give its coordinate
		weight two and the remaining angular coordinates weight one.
		The initial angular form is $(x_L-y_0^2)^2$, where $y_0$ is
		the nonzero restriction of $y_L$ to the weight-one coordinates.
		Choosing nonzero entries with $y_0\ne0$ and solving $x_L=y_0^2$
		gives a singular torus point. In either case angular weights
		$u_j$ lift to ambient weights $(M,M+u_1,\ldots,M+u_{n-1})$
		for $M>4$. The selected face is the degree-five homogenization
		of the angular initial form, singular on the torus by Euler's
		identity. Indeed if $G_w=X_0^5 g_w(X'/X_0)$, then
		\begin{flalign*}
			\partial_{X_j}G_w(1,y)=\partial_j g_w(y)\ (j>0),\qquad
			\partial_{X_0}G_w(1,y)=5g_w(y)-\sum_{j>0}y_j\partial_jg_w(y).
		\end{flalign*}
		Higher terms have weight at least $6M>5M+4$ and do not
		enter any of these faces. This proves the last assertion.
	\end{proof}

	\section{Identical motivic series and different radial roots}
	\label{sec:radialexample}
	The symmetry in Theorem~\ref{mo:trace} is sufficient for removing
	the extra radial factor. Its converse fails in every dimension
	$n\ge3$. In fact the full equivariant series does not determine
	whether the Bernstein multiplicity increases at the vertex.
	For the distinction between a radial root and a pole see
	\cite[Example 2.13]{LinBV}. Up to sign, the ternary form $F_0$
	below is exactly the quintic in \cite[Example 5.8(2)]{LinBV}.
	Its missing root $-3/5$ is covered by \cite[Remark 4.10(d)]{LinBV},
	and its missing naive pole by \cite[Theorem F]{LinBV}.
	We compare it with $F_1$ and keep the cyclic actions under the
	addition of any number of fifth powers.

	\begin{theorem}\label{rex:pair}
		Let $n\ge3$, $l=n-3$ and
		\begin{flalign*}
			F_t=x(xz-t y^2)^2-y^5+\sum_{i=1}^{l}u_i^5
			\qquad (t=0,1).
		\end{flalign*}
		Both forms have isolated weighted homogeneous projective
		singularities. At the origin their monodromic motivic zeta
		functions agree, as do their naive motivic zeta functions.
		At slope $r=n/5$ the orders of these two series and of the
		topological function are all $\mathbf{1}_{n=5}$. The root multiplicities satisfy
		\begin{flalign*}
			\operatorname{ord}_{-r} b_{F_t,0}
			=\mathbf{1}_{n=5}+t .
		\end{flalign*}
	\end{theorem}
	\begin{proof}
		At a projective singular point all $u_i$ vanish. On $x=1$
		the shear $z\mapsto z-t y^2$ gives the angular polynomial
		$z^2-y^5+\sum u_i^5$ with its only singularity at
		$P=[1:0:0:0:\cdots:0]$. On $x=0$ the only possible point is
		$Q=[0:0:1:0:\cdots:0]$, which is singular. Thus the forms are
		reduced. In the chart $z=1$ at $Q$ the angular family is
		$g_t+\sum u_i^5$ with $g_t=x(x-t y^2)^2-y^5$.
		For $B=y^4(x-t y^2)$ direct differentiation gives
		\begin{align*}
			3\partial_t g_t&=-2y^2\partial_xg_t-2tB,\\
			(45-8t^3y)B&=-9(x-t y^2)\partial_yg_t
			-4ty(3x-2t y^2)\partial_xg_t .
		\end{align*}
		The multiplier of $B$ in the second equation is a unit near
		the origin uniformly for $0\le t\le1$. Thus
		$\partial_t g_t=A_t\partial_x g_t+C_t\partial_y g_t$, where
		\begin{flalign*}
			A_t=-\frac{2y^2}3+\frac{8t^2 y(3x-2t y^2)}{3(45-8t^3y)},
			\qquad C_t=\frac{6t(x-t y^2)}{45-8t^3y}.
		\end{flalign*}
		On a common small ball of radius $\delta$ the field
		$V_t=-A_t\partial_x-C_t\partial_y$ satisfies
		$\|V_t(p)\|\le K\|p\|$. Thus for $\|p\|<e^{-K}\delta$ the solution
		$\phi_t(p)$ with $\phi_0(p)=p$ satisfies
		$\|\phi_t(p)\|\le e^{Kt}\|p\|<\delta$ for $0\le t\le1$.
		Holomorphic dependence and the inverse flow give a family of
		biholomorphic germs fixing zero. The chain rule yields
		\begin{flalign*}
			\frac{d}{dt}(g_t\circ\phi_t)
			=(\partial_t g_t-A_t\partial_x g_t-C_t\partial_y g_t)
			\circ\phi_t=0 .
		\end{flalign*}
		Leaving the $u_i$ fixed gives the angular polynomial
		$x^3-y^5+\sum u_i^5$ at $Q$. The two weight systems and ratios are
		\begin{flalign*}
			\begin{array}{c|c|c|c}
				& (w_i) & D & \beta\\ \hline
				P &(5,2,2,\ldots,2)&10&r+1/10\\
				Q &(5,3,3,\ldots,3)&15&r-1/15 .
			\end{array}
		\end{flalign*}

		On $x\ne0$ the algebraic isomorphism
		$(x,y,z,u)\mapsto(x,y,z-y^2/x,u)$ commutes with simultaneous
		scalar multiplication and pulls $F_0$ back to $F_1$. On $x=0$
		the two forms coincide. By scissors $[M_{F_0}]=[M_{F_1}]$
		with their scalar $\mu_5$-actions, and the smooth projective loci
		have the same class. The angular germs at corresponding points
		are analytically equivalent. In particular, by Lemma~\ref{mo:change}
		and the two strata $x=0$ and $x\ne0$,
		\begin{align*}
			[H_0\setminus\{P,Q\}]&=[H_1\setminus\{P,Q\}],\\
			Z^{\widehat{\mu}}_{g_{R,0},0}(T)&=Z^{\widehat{\mu}}_{g_{R,1},0}(T)
			\qquad (R=P,Q),
		\end{align*}
		where $H_t=V_{\mathbb{P}}(F_t)$ and $g_{R,t}$ is its local equation at $R$.
		Formula~\eqref{mo:mon} and Lemma~\ref{mo:quot} give
		the two motivic equalities. The weights $(2,0,-3,0,\ldots,0)$
		annihilate $F_0$ and sum to $-1$. Theorem~\ref{mo:trace}
		therefore gives the bound $\mathbf{1}_{n=5}$ for all three orders.

		We compute the Euler specialization to check equality also for
		$n=5$. Set $a_*=(-4)^{n-2}$, $v=n+5s$ and
		$B_0=-y^5+\sum u_i^5$. In the chart $x=1$ the complement of
		$z^2+B_0=0$ has Euler characteristic zero. Indeed the fiber over
		$B_0=0$ is a punctured line, and the locus $B_0\ne0$ in affine
		space has Euler characteristic zero by scalar multiplication.
		On $x=0$ the complement is a line bundle over the projective
		complement of $B_0=0$, covered with degree five by $B_0=1$.
		For a sum of powers with exponents $a_i$ on a fixed nonempty
		support $J$, its fiber at one has Euler characteristic
		$(-1)^{|J|-1}\prod_{i\in J}a_i$ by the power map and
		inclusion--exclusion on a hyperplane. Summing gives
		$\chi_c(U)=(1-a_*)/5$. For the angular germ $X^p+B_0$,
		$p=2,3$, the same fiber on $J$ covers $Q_J$ from \eqref{mo:UP}
		with degree $5p/e_J$. Here $e_J=5$ on the singleton $X$,
		$p$ on supports excluding $X$ and $1$ otherwise. Thus the
		corresponding $U_P$ or $U_Q$, denoted by $U(p)$, satisfies
		\begin{flalign*}
			5p\,U(p)=1-(1-p)a_*+24p+(p^2-1)(1-a_*).
		\end{flalign*}
		Consequently $10U_P=52-2a_*$ and $15U_Q=81-6a_*$.
		Substitution into \eqref{mo:topformula} yields
		\begin{align*}
			(1+s) Z^{\mathrm{top}}_{F_t,0}(s)
			&= 1-\frac{(24+a_*)s}{5v}
			\left(1+\frac1{2v+1}+\frac2{3v-1}\right)\\
			&= 1-\frac{2(24+a_*)(3v+4)s}{5(2v+1)(3v-1)} .
		\end{align*}
		For $n=5$ one has $a_*=-64$ and $v=0$ at $s=-1$. Thus
		\begin{flalign*}
			\lim_{s\to-1}(1+s)Z^{\mathrm{top}}_{F_t,0}(s)
			=1-\frac{2(24-64)4(-1)}{5(1)(-1)}=65 .
		\end{flalign*}
		Lemmas~\ref{end:twist} and~\ref{mo:quot} now give the lower
		bound one for each motivic order.

		Finally the reduced projective Bernstein polynomials have no root
		at $-r$. Indeed the Milnor algebra formula in Proposition~\ref{glob:weighted}
		only uses factors $Ds+W+c$ for weights $c$ of monomials.
		The required weights satisfy
		\begin{flalign*}
			D_P r-W_P=-1\notin\mathbb{Z}_{\ge0},\qquad
			D_Q r-W_Q=1\notin 5\mathbb{Z}_{\ge0}+3\mathbb{Z}_{\ge0}.
		\end{flalign*}
		Thus the projective multiplicity is
		$\mathbf{1}_{n=5}$ and the upper bound at the vertex exceeds this
		by at most one by Proposition~\ref{glob:upper}. For $F_0$ the field
		$\delta=2x\partial_x-3z\partial_z$ satisfies $\delta F_0=0$ and
		$\operatorname{tr}\delta=-1$. The last assertion of Proposition~\ref{glob:upper}
		gives
		\begin{flalign*}
			\operatorname{ord}_{-r}b_{F_0}=\operatorname{ord}_{-r}b_{\mathrm{pr}}=\mathbf{1}_{n=5}.
		\end{flalign*}

		For $F_1$, the diagonal blocks of any annihilating linear field
		annihilate the two summands in the variable groups $(x,y,z)$
		and $(u_i)$ separately, by bidegree. The second block vanishes
		by comparing the coefficients of $u_i^4u_j$.
		The flow of the first block fixes the two singular points of the
		plane quintic individually and preserves their tangent lines
		$z=0$ and $x=0$. The first and third coordinate axes and these
		two planes force this block to be diagonal. In fact the two
		invariant axes make the first and last columns scalar multiples of
		the corresponding basis vectors. The two invariant planes give
		the same property for their intersection, the middle axis.
		The monomials $y^5,xy^4,x^3z^2$ give for its diagonal entries
		\begin{flalign*}
			5a_y=a_x+4a_y=3a_x+2a_z=0,
			\qquad (a_x,a_y,a_z)=(0,0,0).
		\end{flalign*}
		Hence every such field has trace
		zero. Proposition~\ref{lin:trace} gives $Q_{F_1}\ne0$ with
		$s=-r$. Since $J_{F_1}\subset\mathfrak{m}$,
		Lemma~\ref{glob:reduced} shows that even $\widetilde b_{F_1}$
		annihilates $Q_{F_1}$. This gives the extra root in all dimensions,
		including the second copy of $s+1$ for $n=5$.
	\end{proof}

	\section{First-order annihilators and the proof of Theorem B}\label{sec:obstruction}
	For the filtration of Definition~\ref{in:linear}, the first-order
	annihilators are precisely
	\begin{flalign*}
		\operatorname{Ann}_{\mathcal{D}[s]} h^s\cap F_1\mathcal{D}[s]
		=\{\theta-cs:\theta(h)=ch\}
	\end{flalign*}
	by \cite[Remark 3.26]{LinBV}. This formula holds in the analytic
	ring as well, by applying the operator to $h^s$ and comparing the
	coefficients of $1$ and $s$. The same left ideal is obtained
	if the differential order alone is bounded by one. Indeed, for
	$P=\sum_{j\ge0}s^j(\theta_j+b_j)$ with $P h^s=0$, comparison
	of powers of $s$ gives
	\begin{flalign*}
		b_0=0,\qquad \theta_j(h)=-b_{j+1}h,\qquad
		P=\sum_{j\ge0}s^j(\theta_j+s b_{j+1}).
	\end{flalign*}

	The converse uses the action of logarithmic derivations on a point mass in a transverse
	slice. We first prove the linear algebra assertion needed to evaluate this action.

	\begin{lemma}\label{obs:trace}
		Let $h\in\mathbb{C}\{y_1,\ldots,y_m\}$ be a reduced germ with an isolated singularity at
		zero, $m\ge2$. Suppose a holomorphic vector field $\theta$ satisfies $\theta(h)=c h$ with
		$c(0)=0$. Then $\theta(0)=0$ and $\operatorname{tr}(\mathrm{d}\theta_0)=0$. If $h$ has
		order at least three, $\mathrm{d}\theta_0$ is nilpotent.
	\end{lemma}
	\begin{proof}
		For the local flow $\phi_t$ of $\theta$ the chain rule gives
		\begin{flalign*}
			\frac{\mathrm{d}}{\mathrm{d}t}h(\phi_t(y))=c(\phi_t(y))h(\phi_t(y)),
			\qquad h(\phi_t(y))=\exp\!\left(\int_0^t c(\phi_v(y))\,\mathrm{d}v\right)h(y).
		\end{flalign*}
		Hence $\phi_t$ preserves the hypersurface and its unique singular
		point, so $\theta(0)=\left.\partial_t\phi_t(0)\right|_{t=0}=0$. Put
		$\mathfrak{m}=(y_1,\ldots,y_m)$, choose $a$ with $\mathfrak{m}^a\subset J_h=(h,\partial_1
		h,\ldots,\partial_m h)$ and take $N>\max(a+1,\operatorname{ord}_0 h)$.
		The derivation induced by $\theta$ on $B=\mathbb{C}\{y\}/\mathfrak{m}^N$ preserves the
		powers of $\mathfrak{m}$ and the ideals $(h)$ and $\mathfrak{m}(h)$ in $B$.
		Its semisimple part $S$ preserves these subspaces and is again a derivation. Indeed, on a
		finite-dimensional space the semisimple part is a polynomial in the operator. Products of
		generalized eigenvectors with eigenvalues $\lambda,\mu$ belong to the generalized
		eigenspace of $\lambda+\mu$ by the identity
		\begin{flalign*}
			(\theta-\lambda-\mu)^N(ab)=
			\sum_{j=0}^N \binom{N}{j}(\theta-\lambda)^j(a)(\theta-\mu)^{N-j}(b).
		\end{flalign*}
		Acting by the scalar eigenvalue on each generalized eigenspace therefore satisfies the Leibniz rule.

		Choose eigenvectors of $S$ in $\mathfrak{m} B$ lifting a basis of
		$\mathfrak{m}/\mathfrak{m}^2$, and lift them to analytic coordinates $z_1,\ldots,z_m$ by
		the inverse function theorem. In these coordinates $S$ acts modulo $\mathfrak{m}^N$ by
		$S_0=\sum_i\lambda_i z_i\partial_{z_i}$. The induced action on
		$(h)/\mathfrak{m}(h)$ is zero because $c(0)=0$. Semisimplicity gives an $S$-invariant lift
		in $(h)$ of the generator of this one-dimensional quotient. Represent that lift by its
		polynomial $p$ of degree less than $N$ in the $z_i$. Then
		\begin{flalign*}
			S_0p=0,\qquad p-u h\in\mathfrak{m}^N
			\quad\text{for some analytic unit }u .
		\end{flalign*}
		The first equality holds before truncation since $S_0$ preserves degree. For the second,
		$\partial_i(uh)=u\partial_i h+h\partial_i u$
		implies $J_{uh}=J_h$. Since the derivatives of $p-uh$ belong to
		$\mathfrak{m}^{N-1}$, we obtain
		\begin{flalign*}
			\mathfrak{m}^a\subset J_{uh}\subset J_p+\mathfrak{m}^{a+1},
			\qquad B'=(\mathfrak{m}^a+J_p)/J_p=\mathfrak{m} B'.
		\end{flalign*}
		Nakayama's lemma gives $B'=0$, hence $\mathfrak{m}^a\subset J_p$. Thus $p$ still has an
		isolated critical point at zero. Indeed any positive-dimensional germ of the critical
		locus through zero would lie in $p=0$, since $p$ is constant on its smooth connected
		strata accumulating at zero.

		Let $Q$ be the Hessian of $p$ at zero. The diagonal matrix $M$ with entries $\lambda_i$ satisfies $M^tQ+QM=0$.
		Its invariant subspace $\ker Q$ has an invariant complement since $M$ is semisimple. Write
		coordinates $(x,y)$ for the complement and radical in eigenbases. On the complement $Q_x$
		is invertible, so
		\begin{flalign*}
			M_x=-Q_x^{-1}M_x^t Q_x,\qquad
			\operatorname{tr} M_x=-\operatorname{tr} M_x^t=-\operatorname{tr} M_x,\qquad\operatorname{tr} M_x=0 .
		\end{flalign*}
		Solve $\partial_xp=0$ for $x=\phi(y)$ by the implicit function theorem. The linear term of
		$\phi$ is zero since the mixed Hessian is zero. The identities
		\begin{flalign*}
			\partial_x p(e^{tM_x}x,e^{tM_y}y)=e^{-tM_x^t}\partial_x p(x,y),
			\qquad \phi(e^{tM_y}y)=e^{tM_x}\phi(y)
		\end{flalign*}
		follow from invariance and uniqueness. Consequently $p_0(y)=p(\phi(y),y)$ is invariant
		under the restricted flow, has order at least three, and has an isolated critical point
		when the radical has positive dimension. The last assertion follows from
		$\partial_yp_0=(\partial_yp)(\phi(y),y)$.

		If a weight on the radical is nonzero, choose $\lambda_i$ of largest absolute value there.
		Isolation forces a monomial $y_i^j y_k$ in $p_0$, with $j\ge2$ and $k=i$ allowed, since
		otherwise the gradient vanishes on the $i$-th axis. Invariance forces
		\begin{flalign*}
			j\lambda_i+\lambda_k=0,\qquad
			|\lambda_k|=j|\lambda_i|\ge2|\lambda_i|>|\lambda_i|,
		\end{flalign*}
		contrary to maximality. Thus $M$ is zero on the radical and has total trace zero. Its
		eigenvalues are those of the linearization of $\theta$, as seen on
		$\mathfrak{m}/\mathfrak{m}^2$. When $h$ has order at least three, the entire space is the
		radical. This proves both assertions.
	\end{proof}

	\begin{proposition}\label{obs:local}
		Let $g=u\prod_j h_j^{b_j}$, where $u$ is a unit, the $h_j$ are pairwise nonassociated irreducible germs, $b_j>0$
		and $h=\prod_j h_j$ is reduced with an isolated singularity in $m\ge2$ variables. If $h$
		is not analytically weighted homogeneous, every first-order annihilator of $g^s$
		annihilates the point mass $\delta_0$ identically in $s$. In particular $g$ does not have
		differential linear type.
	\end{proposition}
	\begin{proof}
		For $\theta(g)=c_g g$ use the logarithmic factorization rule
		of \cite[Remark 3.7]{LinBV} in the analytic local ring. Thus $\theta(h_j)=c_j h_j$ with $c_j$ holomorphic. Thus
		\begin{flalign*}
			\theta(h)=c h,\quad c=\sum_j c_j,\qquad
			c_g=\theta(u)/u+\sum_j b_j c_j.
		\end{flalign*}
		If $c(0)\ne0$, then $h=c^{-1}\sum_i\theta(y_i)\partial_i h$
		belongs to its gradient ideal, contradicting K.~Saito's criterion for an isolated
		hypersurface singularity \cite{KSa}. Lemma~\ref{obs:trace} therefore gives $\theta(0)=0$
		and trace zero.

		When $m\ge3$, $h$ is irreducible, since two local components would meet in dimension at
		least $m-2>0$ inside the singular locus. In this case $c_g(0)=0$. If $m=2$, the order of
		$h$ is at least three. Indeed a nonzero quadratic part gives, by splitting off a
		nondegenerate square, an equation $x^2+v(y)$ with $v$ nonzero by isolation. Writing
		$v(y)=y^a u_0(y)$ with $u_0$ a unit gives
		\begin{flalign*}
			Y=y u_0(y)^{1/a},\qquad x^2+v(y)=x^2+Y^a.
		\end{flalign*}
		The weights $(a,2)$ give degree $2a$, contrary to the hypothesis. By
		Lemma~\ref{obs:trace}, the linearization of $\theta$ in the plane case is nilpotent. Its
		induced derivation on each homogeneous degree is nilpotent too, by putting the linear part
		in strictly triangular form. Write $H_j$ for the lowest homogeneous part of $h_j$ and
		$\theta_1$
		for the linear field induced on this degree. Thus
		\begin{flalign*}
			\theta_1(H_j)=c_j(0)H_j,\qquad
			0=\theta_1^N(H_j)=c_j(0)^N H_j\quad(N\gg0).
		\end{flalign*}
		Since $H_j\ne0$, every $c_j(0)=0$ and again $c_g(0)=0$.

		For $\theta=\sum_i a_i\partial_i$, the relations $y_i\delta_0=0$ give
		\begin{flalign*}
			(\theta-s c_g)\delta_0
			=-\left(\sum_i\partial_i a_i(0)+s c_g(0)\right)\delta_0=0 .
		\end{flalign*}
		On the other hand, a Bernstein equation gives the annihilator
		$b_g(s)-P(s)g$, whose value on $\delta_0$ is $b_g(s)\delta_0\ne0$.
		This proves the proposition.
	\end{proof}

	\begin{proof}[Proof of Theorem~\ref{obs:criterion}]
		For \textup{(i)}$\Rightarrow$\textup{(ii)}, \textup{(iii)}
		use the first-order presentation of
		\cite[proof of Theorem C]{LinBV} in the form of
		Proposition~\ref{lin:ann}.
		For either converse, express the Bernstein annihilator $b_F(s)-P(s)F$ as a finite sum of
		left multiples of first-order annihilators, using the respective polynomial or local
		equation. This is an identity on a neighborhood of the vertex. Suppose $H$ has a singular
		point to which Proposition~\ref{obs:local} applies. Choose a nonzero point on the
		corresponding line within this neighborhood. In coordinates $(t,y)$ near it one has $F=t^d
		g(y)$ with $t$ a unit and $g$ as in that proposition.

		Conjugation by the unit power $t^{ds}$ is given by
		\begin{flalign*}
			t^{-ds}\partial_t t^{ds}=\partial_t+ds/t,\qquad
			t^{-ds}\partial_{y_i}t^{ds}=\partial_{y_i},\qquad
			t^{-ds}a(t,y)t^{ds}=a(t,y).
		\end{flalign*}
		The resulting operators annihilate $g(y)^s$, and the transformed Bernstein annihilator has
		the form $b_F(s)-P'(s)t^d g(y)$. Every transformed first-order annihilator can be written
		\begin{flalign*}
			a(t,y)\partial_t+\theta_t(y)-s c_t(y),
			\qquad \theta_t(g)=c_t g .
		\end{flalign*}
		It kills the distribution $1_t\otimes\delta_{y=0}$, since its $t$-derivative vanishes and
		Proposition~\ref{obs:local} applies at each fixed $t$. Writing
		$\mathfrak{u}=1_t\otimes\delta_{y=0}$, that finite expression now gives
		\begin{flalign*}
			0=(b_F(s)-P'(s)t^d g(y))\mathfrak{u}=b_F(s)\mathfrak{u}\ne0 .
		\end{flalign*}
		This contradiction proves both converses.
	\end{proof}

	\begingroup
	\linespread{1.03}\selectfont
	
	\endgroup

\end{document}